\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amssymb,microtype,booktabs,array,xcolor,graphicx}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=refred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Seven lines of trinomial series for 1/pi and their Ramanujan-Sato evaluations},
 pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathbb H}
\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\bn}{\tbinom{2n}{n}}
\newcommand{\fD}{\mathfrak D}
\newcommand{\cL}{\mathcal L}
\newcommand{\Sy}{\operatorname{Sym}^2}
\newcommand{\sy}{\mathfrak s}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\sg}{\mathsf g}

\allowdisplaybreaks[1]
\title[Seven lines of trinomial series for $1/\pi$]{Seven lines of trinomial series for $1/\pi$\\ and their Ramanujan--Sato evaluations}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{26 December 2026}
\subjclass[2020]{Primary 11Y60; Secondary 11F03, 11F11, 33C45, 34M03, 11B65}
\keywords{Series for $1/\pi$, generalized central trinomial coefficients, Ramanujan--Sato series, modular equations, zero estimates, conjectures of Z.-W.~Sun}
\begin{document}
\begin{abstract}
Seven one-parameter families of series whose summands are products of three generalized central trinomial coefficients $T_n(b,c)$, one of which may be a central binomial coefficient, are identified with classical modular forms of weight two and levels $2$, $6$, $14$ and $34$, expanded in a Hauptmodul; on each family the first moment in $n$ is a combination of the generating function and its derivative. At points with complex multiplication this gives fifteen series for $1/\pi$ of the types VII, VIII and IX of Z.-W.~Sun that are not in his lists, and a modular proof of his series (VII7). The identities are proved with first-order differential systems of ranks $9$, $12$ and $18$ and a zero estimate that turns the vanishing of finitely many Taylor coefficients into an identity. The classical evaluations at the twelve points with complex multiplication are not quoted from tables: they are proved from the transformation law of the eta function, with thirteen modular equations that are verified beyond the bound given by the count of zeros and poles; one of the evaluations holds at a point outside the disc of convergence of the classical series. One of the seven families, of type IX, is a rational curve with four ordinary double points in the affine plane, and its two series for $1/\pi$ sit at two of them. A further series of type VIII, at a point that the method does not reach, is recorded as a numerical observation.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}\label{s:intro}
The series of Ramanujan and Sato for $1/\pi$ are values, at points with complex multiplication, of a modular form of weight two and of its derivative with respect to a Hauptmodul. The series conjectured by Z.-W.~Sun since 2011 look different: their summands contain generalized central trinomial coefficients, and their parameters do not occur in the classical tables. The following pages describe the mechanism that ties the series with three such coefficients to the classical ones. Seven one-parameter families of summands are exhibited on which the generating function is, up to an algebraic factor, a classical modular form of level $2$, $6$, $14$ or $34$, expanded in its Hauptmodul; the series for $1/\pi$ are the points of these families that lie over points with complex multiplication. To the best of our knowledge, the fifteen series \eqref{eq:N1}--\eqref{eq:N15} have not appeared before.

For numbers $b$ and $c$ the generalized central trinomial coefficient $T_n(b,c)$ is the coefficient of $y^n$ in $(y^2+by+c)^n$; one puts $T_{-1}(b,c)=0$. Thus
\begin{equation}\label{eq:Tdef}
T_n(b,c)=\sum_{k=0}^{\lfloor n/2\rfloor}\binom n{2k}\binom{2k}k\,b^{n-2k}c^k,\qquad T_n(\lambda b,\lambda^2c)=\lambda^n\,T_n(b,c),\qquad T_n(2,1)=\binom{2n}n .
\end{equation}
Among the series of Sun there are three families whose summands are products of three such coefficients,
\begin{equation}\label{eq:types}
\text{(VII)}\ \ \bn\,\frac{T_n(b,c)^2}{m^n},\qquad\text{(VIII)}\ \ \frac{T_n(b_1,c_1)\,T_n(b_2,c_2)^2}{m^n},\qquad\text{(IX)}\ \ \bn\,\frac{T_n(b_1,c_1)\,T_n(b_2,c_2)}{m^n},
\end{equation}
each multiplied by a weight $A+Bn$: seven series of type~VII \cite{Sun14}, four of type~VIII \cite{Sun20} and two of type~IX \cite{Sun23}.

\subsection{The theorems}\label{ss:results}
The statements involve two kinds of objects: lines of summands, and four classical series.

\smallskip\noindent\emph{Lines.} Let $x$ be a variable and $\theta=x\,\dd/\dd x$. A \emph{line} is a sequence of rational functions
\begin{equation}\label{eq:an}
a_n(x)=r(x)^n\,\bn^{\,e}\,\prod_{j}T_n\bigl(b_j(x),c_j(x)\bigr)^{m_j},\qquad e+\sum_jm_j=3,
\end{equation}
with $e\in\{0,1\}$, exponents $m_j\in\{1,2\}$ and $r,b_j,c_j\in\Q(x)$ subject to the following conditions: $r$, $b_j$ and $c_j$ are regular at $x=0$; $r(0)=0$ and $r\ne0$; $c_j\neq0$; and $b_j^2-4c_j$ does not vanish at $x=0$. Then $a_n(x)\in x^n\,\Q[[x]]$, and the series
\begin{equation}\label{eq:FJ}
F(x)=\sum_{n=0}^{\infty}a_n(x),\qquad J(x)=\sum_{n=0}^{\infty}n\,a_n(x)
\end{equation}
are elements of $\Q[[x]]$ with $F(0)=1$ and $J(0)=0$. We consider only the three types in \eqref{eq:types}. Up to permutation of the factors, the tuples $(e;m_1,\ldots,m_k)$ are $(1;2)$, $(0;1,2)$ and $(1;1,1)$, respectively. The seven lines of Table~\ref{tab:lines} are the subject of Theorems~\ref{t:A} and~\ref{t:B}; their names combine the type with the level of the modular form that appears. In the line IX-6,
\begin{equation}\label{eq:betas}
\begin{gathered}
\beta_1=\frac{2x^5+12x^4-2x^3+5x^2+1}{x\,(x^2-x+1)^2},\qquad\beta_2=-\frac{2x^4-4x^3-6x^2+8x-1}{(x^2-x+1)^2},\\
\beta_1+\beta_2=\frac{16x^4+4x^3-3x^2+x+1}{x\,(x^2-x+1)^2},
\end{gathered}
\end{equation}
and by the homogeneity in \eqref{eq:Tdef} the summand of this line is also $\bn\,T_n(\beta_1,1)\,T_n(\beta_2,1)\,(\beta_1+\beta_2)^{-2n}$.

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.5}
\caption{The seven lines. In the lines VII-14b, VII-2b and VII-34 the summand $\bn T_n(1,u)^2z^n$ equals $\bn T_n(b,c)^2/m^n$ with $u=c/b^2$ and $z=b^2/m$.}\label{tab:lines}
\begin{tabular}{@{}lp{13.2cm}@{}}\toprule
line & summand $a_n(x)$\\\midrule
VIII-6 & $T_n(1-x,1)\,T_n(B,9B)^2\,r^n$,\quad $B=(3-x)(9+x)$,\quad $r=\dfrac{x}{B\,(3+x)^4}$\\
VII-14a & $\bn\,T_n(1+x^2,x^2)^2\,r^n$,\quad $r=\dfrac{x}{(1+x)^3(1-3x+4x^2)}$\\
VII-14b & $\bn\,T_n(1,u)^2z^n$,\quad $u=\dfrac{x^2(2x-1)^2}{(x-1)^2(7x^2-2x-1)}$,\quad $z=\dfrac{-x(x-1)^2(7x^2-2x-1)}{(2x+1)(5x^2-1)^2}$\\
VII-2a & $\bn\,T_n(2-x,2)^2\,r^n$,\quad $r=\dfrac{x}{4(1+x)(2+x)^2}$\\
VII-2b & $\bn\,T_n(1,u)^2z^n$,\quad $u=\dfrac{-(3x-1)^4}{3(4x-1)(6x-1)^2}$,\quad $z=\dfrac{3x(4x-1)(6x-1)^2}{(3x+1)^2(12x^2-1)}$\\
VII-34 & $\bn\,T_n(1,u)^2z^n$,\quad $u=\dfrac{4x(x+2)}{(x^2+2x+4)^2}$,\quad $z=\dfrac{x^2(x^2+2x+4)^2}{4(x-2)^2(x^2-2)^2}$\\
IX-6 & $\bn\,T_n(1,u_1)\,T_n(1,u_2)\,z^n$,\quad $u_1=\beta_1^{-2}$,\quad $u_2=\beta_2^{-2}$,\quad $z=\dfrac{\beta_1\beta_2}{(\beta_1+\beta_2)^2}$,\quad with $\beta_1$, $\beta_2$ of \eqref{eq:betas}\\
\bottomrule
\end{tabular}
\end{table}

\smallskip\noindent\emph{Four classical series.} For polynomials $G(X)=1+\sum_{j\ge1}g_jX^j$ and $H(X)=\sum_{j\ge1}h_jX^j$ a sequence $T(n)$ is defined by $T(0)=1$ and
\begin{equation}\label{eq:rec}
(n+1)^3\,T(n+1)=\sum_{j\ge1}\Bigl(n+1-\tfrac j2\Bigr)\bigl(h_j-(n+1)(n+1-j)\,g_j\bigr)\,T(n+1-j)\qquad(n\ge0),
\end{equation}
where $T(k)=0$ for $k<0$. This recurrence is \cite[Theorem~2.2, equation~(2.8)]{CCY}. Four pairs $(G_\ell,H_\ell)$ are used, for $\ell\in\{2,6,14,34\}$; they are listed in \cite[Table~4]{CCY}. We take the explicit polynomials in Table~\ref{tab:GH} as definitions. The corresponding sequences are denoted by $T_\ell(n)$, and
\[
Z_\ell(X)=\sum_{n=0}^{\infty}T_\ell(n)\,X^n .
\]
For $\ell=2$ the recurrence \eqref{eq:rec} reads $(n+1)^3T(n+1)=8(2n+1)(4n+1)(4n+3)T(n)$, which is the quotient of consecutive terms of $\binom{4n}{2n}\binom{2n}n^2$; for $\ell=6$ it reads $(n+1)^3T(n+1)=2(2n+1)(7n^2+7n+2)T(n)+32n(4n^2-1)T(n-1)$, the recurrence of $\binom{2n}n\sum_k\binom nk^3$. These closed forms are not used below. The four sequences begin with
\[
\begin{aligned}
T_2(n)&:\ 1,\ 24,\ 2520,\ 369600,\ 63063000,\dots&\qquad T_{14}(n)&:\ 1,\ 5,\ 33,\ 269,\ 2545,\dots\\
T_6(n)&:\ 1,\ 4,\ 60,\ 1120,\ 24220,\dots&\qquad T_{34}(n)&:\ 1,\ \tfrac72,\ \tfrac{103}8,\ \tfrac{799}{16},\ \tfrac{27115}{128},\dots
\end{aligned}
\]

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.35}
\caption{The polynomials $G_\ell$ and $H_\ell$.}\label{tab:GH}
\begin{tabular}{@{}cll@{}}\toprule
$\ell$ & $G_\ell(X)$ & $H_\ell(X)$\\\midrule
$2$ & $1-256X$ & $48X$\\
$6$ & $(1+4X)(1-32X)$ & $8X+96X^2$\\
$14$ & $(1-4X)(1-18X+49X^2)$ & $10X-141X^2+392X^3$\\
$34$ & $(1-X)(1-X-4X^2)(1-9X+16X^2)$ & $\tfrac X4\,(28-197X-15X^2+1484X^3-1584X^4)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{mainthm}[Modular parametrisation of the seven lines]\label{t:A}
For each line of Table~\ref{tab:lines} one has, in $\Q[[x]]$,
\begin{equation}\label{eq:A}
F(x)=\rho(x)\,Z_\ell\bigl(X(x)\bigr)
\end{equation}
with the level $\ell$, the rational function $X(x)$ and the algebraic function $\rho(x)$ of Table~\ref{tab:A}. Here $\rho$ denotes the power series with $\rho(0)=1$ whose square is the rational function obtained by squaring the entry of the table.
\end{mainthm}

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.75}
\caption{The data of Theorem~\ref{t:A}.}\label{tab:A}
\begin{tabular}{@{}lccc@{}}\toprule
line & $\ell$ & $X(x)$ & $\rho(x)$\\\midrule
VIII-6 & $6$ & $\dfrac{x^2}{(x+9)(5x+9)}$ & $\dfrac{(x+3)^2}{\sqrt{(x+9)(5x+9)}}$\\
VII-14a & $14$ & $\dfrac{-x(1+x)}{1-7x}$ & $\dfrac{\sqrt{(1+x)^3(1-3x+4x^2)}}{1-7x}$\\
VII-14b & $14$ & $x^2$ & $(1-5x^2)\sqrt{\dfrac{1+2x}{1-2x}}$\\
VII-2a & $2$ & $\dfrac{x^4}{4096\,(1+x)^2}$ & $1+\dfrac x2$\\
VII-2b & $2$ & $\dfrac{x^6}{(1-12x^2)^2}$ & $\dfrac{1+3x}{1-3x}$\\
VII-34 & $34$ & $\dfrac{x}{x+2}$ & $\dfrac{\sqrt2\,(2-x)(2-x^2)}{(x+2)^{5/2}}$\\
IX-6 & $6$ & $\dfrac{x^3}{(1+8x^3)^2}$ & $\dfrac{16x^4+4x^3-3x^2+x+1}{(1+8x^3)(x^2-x+1)}$\\
\bottomrule
\end{tabular}
\end{table}

For instance, since $T_2(n)=\binom{4n}{2n}\binom{2n}n^2$, the statement for the line VII-2a is
\[
\sum_{n\ge0}\bn\,T_n(2-x,2)^2\Bigl(\frac{x}{4(1+x)(2+x)^2}\Bigr)^{\!n}=\Bigl(1+\frac x2\Bigr)\sum_{n\ge0}\binom{4n}{2n}\binom{2n}n^{2}\Bigl(\frac{x^4}{4096\,(1+x)^2}\Bigr)^{\!n} .
\]

\begin{mainthm}[Transfer of the first moment]\label{t:B}
For each line of Table~\ref{tab:lines} one has, in $\Q[[x]]$,
\begin{equation}\label{eq:B}
J=\alpha\,F+\beta\,\theta F
\end{equation}
with the rational functions $\alpha$ and $\beta$ of Table~\ref{tab:ab}; for the line IX-6 they are
\begin{equation}\label{eq:abIX}
\begin{aligned}
\alpha&=\frac{-2x\,a(x)}{D_0\,(x^2-x+1)^3},\\
D_0&=3\,(2x+1)(4x+1)(4x^2+2x+1)(8x^2+4x-1)(16x^2-4x+1),\\
\beta&=\frac{2(4x^3+1)(16x^4+4x^3-3x^2+x+1)(32x^5+40x^4-16x^3-7x^2-2x-1)}{D_0\,(x^2-x+1)^2},\\
a(x)&=1024x^{13}-8192x^{12}+7680x^{11}+4624x^{10}-4712x^9+2646x^8+2112x^7\\&\qquad{}-372x^6+288x^5+469x^4+37x^3-24x^2+13x+1.
\end{aligned}
\end{equation}
\end{mainthm}

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.9}
\caption{The functions $\alpha$ and $\beta$ of Theorem~\ref{t:B} for the first six lines.}\label{tab:ab}
\begin{tabular}{@{}lcc@{}}\toprule
line & $\alpha$ & $\beta$\\\midrule
VIII-6 & $\dfrac{-x^2(5x^3-3x^2+531x+891)}{27(x+3)(5x-3)(13x+9)}$ & $\dfrac{(x-3)(x+9)(5x^2+36x+27)}{27(5x-3)(13x+9)}$\\
VII-14a & $\dfrac{-8x(4x^2-3x+1)}{7(3x-1)(5x^2-2x+1)}$ & $\dfrac{(x-3)(x+1)(4x^2-3x+1)}{7(3x-1)(5x^2-2x+1)}$\\
VII-14b & $\dfrac{8x(2x+1)(3x-1)(x^2-2x-1)}{7(x+1)(3x+1)(19x^3-x^2-3x+1)}$ & $\dfrac{(2x+1)(5x+3)(5x^2-1)(7x^2-2x-1)}{7(x+1)(3x+1)(19x^3-x^2-3x+1)}$\\
VII-2a & $\dfrac{-4x^2(x+1)}{(3x+2)(7x^2+4x-4)}$ & $\dfrac{(x+1)(x+2)(x^2-4x-4)}{(3x+2)(7x^2+4x-4)}$\\
VII-2b & $\dfrac{-24x^2(12x^2-1)(36x^3-6x^2-4x+1)}{(2x+1)(3x-1)^3(6x+1)(72x^2+18x-1)}$ & $\dfrac{(3x+1)(4x-1)(12x^2-1)(6x^2-3x-1)}{(2x+1)(3x-1)^2(6x+1)(72x^2+18x-1)}$\\
VII-34 & $\dfrac{x^2(x+1)(x^4+4x^3-36x^2-16x+80)}{136(x-1)(x+2)(x^3-x-2)}$ & $\dfrac{-(x-2)(x^2-2)(x^3+2x^2+6x-12)}{68(x-1)(x^3-x-2)}$\\
\bottomrule
\end{tabular}
\end{table}

The two theorems hold in the ring of power series; Section~\ref{s:conv} shows that they also hold as identities between analytic functions on the real segments that are needed. The series $J$ is the derivative of $\sum_na_n\,t^n$ with respect to $\log t$ at $t=1$, that is, a derivative in the direction of the parameter $m$ of \eqref{eq:types}, which is transversal to the line; Theorem~\ref{t:B} says that this transversal derivative is determined by the restriction of the family to the line. Together with Theorem~\ref{t:A} it reduces every sum $\sum_n(A+Bn)\,a_n(x_0)$ to the values of $Z_\ell$ and $\theta_XZ_\ell$ at $X(x_0)$, where $\theta_X=X\,\dd/\dd X$.

\begin{mainthm}[Sixteen series]\label{t:C}
The following sixteen series converge absolutely and have the indicated values.
\begin{align}
\sum_{n=0}^{\infty}\frac{702n+191}{(-57344)^n}\bn\,T_n(82,81)^2&=\frac{56\sqrt{14}}{\pi},\tag{N1}\label{eq:N1}\\
\sum_{n=0}^{\infty}\frac{12n+1}{140^{2n}}\bn\,T_n(56,-63)^2&=\frac{875\sqrt3}{36\,\pi},\tag{N2}\label{eq:N2}\\
\sum_{n=0}^{\infty}\frac{364n+17}{243936^n}\bn\,T_n(168,-350)^2&=\frac{14157\sqrt{35}}{125\,\pi},\tag{N3}\label{eq:N3}\\
\sum_{n=0}^{\infty}\frac{21924n+7409}{(-67760)^n}\bn\,T_n(112,-567)^2&=\frac{968\sqrt{35}}{\pi},\tag{N4}\label{eq:N4}\\
\sum_{n=0}^{\infty}\frac{618800n+114337}{138^{2n}}\bn\,T_n(21,-100)^2&=\frac{1052181\sqrt5}{5\,\pi},\tag{N5}\label{eq:N5}\\
\sum_{n=0}^{\infty}\frac{756n+173}{8800^n}\bn\,T_n(16,162)^2&=\frac{350\sqrt{11}}{\pi},\tag{N6}\label{eq:N6}\\
\sum_{n=0}^{\infty}\frac{3813355n+783407}{2508^{2n}}\bn\,T_n(480,17^4)^2&=\frac{62900640\sqrt2}{17\,\pi},\tag{N7}\label{eq:N7}\\
\sum_{n=0}^{\infty}\frac{367575n+58603}{1316^{2n}}\bn\,T_n(112,65^2)^2&=\frac1\pi\Bigl(\frac{1190651\sqrt{26}}{104}+\frac{7468629\sqrt{10}}{160}\Bigr),\tag{N8}\label{eq:N8}\\
\sum_{n=0}^{\infty}\frac{270n+67}{140000^n}\,T_n(2,9)\,T_n(56,1134)^2&=\frac{2225\sqrt2}{6\,\pi},\tag{N9}\label{eq:N9}\\
\sum_{n=0}^{\infty}\frac{1716n+347}{2672672^n}\,T_n(10,121)\,T_n(80,2178)^2&=\frac{378590\sqrt6}{693\,\pi},\tag{N10}\label{eq:N10}\\
\sum_{n=0}^{\infty}\frac{287300n+52137}{56924208^n}\,T_n(62,65^2)\,T_n(112,65^2)^2&=\frac{6840372\sqrt3}{65\,\pi},\tag{N11}\label{eq:N11}\\
\sum_{n=0}^{\infty}\frac{8050n+1801}{(-104234208)^n}\,T_n(38,35^2)\,T_n(312,31850)^2&=\frac{141321\sqrt6}{70\,\pi},\tag{N12}\label{eq:N12}\\
\sum_{n=0}^{\infty}\frac{88172n+17169}{(-1935423072)^n}\,T_n(70,67^2)\,T_n(680,152626)^2&=\frac{1916035\sqrt3}{67\,\pi},\tag{N13}\label{eq:N13}\\
\sum_{n=0}^{\infty}\frac{9750n+1627}{448^{2n}}\bn\,T_n(434,625)\,T_n(14,625)&=\frac{392\,(105+34\sqrt3)}{5\,\pi},\tag{N14}\label{eq:N14}\\
\sum_{n=0}^{\infty}\frac{735n+131}{88^{2n}}\bn\,T_n(86,49)\,T_n(2,49)&=\frac{121\,(24\sqrt7+77\sqrt3)}{14\,\pi},\tag{N15}\label{eq:N15}\\
\sum_{n=0}^{\infty}\frac{2800512n+435257}{434^{2n}}\bn\,T_n(73,576)^2&=\frac{10406669\sqrt6}{12\,\pi}.\tag{VII7}\label{eq:VII7}
\end{align}
\end{mainthm}

The series \eqref{eq:N1}--\eqref{eq:N8} and \eqref{eq:VII7} are of type~VII, the series \eqref{eq:N9}--\eqref{eq:N13} of type~VIII, and \eqref{eq:N14} and \eqref{eq:N15} of type~IX. Sun proposed \eqref{eq:VII7} in \cite{Sun14}. The other fifteen series do not appear in his lists (Section~\ref{ss:earlier}). Each series is the value of one of the seven lines at a point $x_0$: Table~\ref{tab:sources} gives the line, the point, the value $X_0=X(x_0)$ of Table~\ref{tab:A} and the classical evaluation that enters. A further series of type~VIII, the identity \eqref{eq:N16} of Remark~\ref{r:wall}, is supported by numerical evidence only: its point lies beyond the reach of the method. For three of the sixteen series the point is a quadratic irrationality, although the summand is rational:
\begin{equation}\label{eq:irr}
\begin{gathered}
t_1=\frac{33-4\sqrt{65}}{294},\qquad X_{65}=\frac{1}{2^8\,3^4\,(323+40\sqrt{65})^4},\qquad\lambda_{65}=\frac{128531-10368\sqrt{65}}{1609790},\\
x_{14}=\frac{2-\sqrt3}4,\qquad X_{10}=\frac{1706-945\sqrt3}{481^2}=\frac{2}{(35+27\sqrt3)^2},\qquad\lambda_{10}=\frac{1072-164\sqrt3}{6435},\\
x_{15}=\frac{5-\sqrt{21}}4 .
\end{gathered}
\end{equation}

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.3}
\caption{The origin of the sixteen series: the line, the point $x_0$, the row $(\ell,N)$ of Table~\ref{tab:D}, the value $X_0=X(x_0)$ and the number $\lambda$ of Theorem~\ref{t:D}. The last column is an upper bound for the geometric rate of the summand on the segment from $0$ to $x_0$ (Lemma~\ref{l:conv}). The numbers $t_1$, $X_{65}$, $\lambda_{65}$, $x_{14}$, $X_{10}$, $\lambda_{10}$ and $x_{15}$ are those of \eqref{eq:irr}.}\label{tab:sources}
\begin{tabular}{@{}llccccc@{}}\toprule
series & line & $x_0$ & $(\ell,N)$ & $X_0$ & $\lambda$ & rate\\\midrule
\eqref{eq:N1} & VII-14a & $-\frac19$ & $(14,2)$ & $\frac1{18}$ & $\frac17$ & $0.698$\\
\eqref{eq:N2} & VII-14b & $\frac15$ & $(14,3)$ & $\frac1{25}$ & $\frac16$ & $0.694$\\
\eqref{eq:N3} & VII-14b & $\frac17$ & $(14,5)$ & $\frac1{49}$ & $\frac{11}{60}$ & $0.487$\\
\eqref{eq:N4} & VII-14b & $-\frac17$ & $(14,5)$ & $\frac1{49}$ & $\frac{11}{60}$ & $0.877$\\
\eqref{eq:N5} & VII-34 & $-\frac25$ & $(34,5)^-$ & $-\frac14$ & $\frac9{10}$ & $0.178$\\
\eqref{eq:N6} & VII-2a & $\frac29$ & $(2,11)$ & $\frac1{2^8\,99^2}$ & $\frac{19}{280}$ & $0.783$\\
\eqref{eq:N7} & VII-2b & $\frac1{54}$ & $(2,29)$ & $\frac1{396^4}$ & $\frac{1103}{26390}$ & $0.713$\\
\eqref{eq:N8} & VII-2b & $t_1$ & $(2,65)$ & $X_{65}$ & $\lambda_{65}$ & $0.136$\\
\eqref{eq:N9} & VIII-6 & $\frac13$ & $(6,7)$ & $\frac1{896}$ & $\frac{13}{90}$ & $0.871$\\
\eqref{eq:N10} & VIII-6 & $\frac1{11}$ & $(6,13)$ & $\frac1{10400}$ & $\frac{11}{102}$ & $0.360$\\
\eqref{eq:N11} & VIII-6 & $\frac3{65}$ & $(6,17)$ & $\frac1{39200}$ & $\frac{53}{561}$ & $0.198$\\
\eqref{eq:N12} & VIII-6 & $-\frac3{35}$ & $(6,13)$ & $\frac1{10400}$ & $\frac{11}{102}$ & $0.464$\\
\eqref{eq:N13} & VIII-6 & $-\frac3{67}$ & $(6,17)$ & $\frac1{39200}$ & $\frac{53}{561}$ & $0.226$\\
\eqref{eq:N14} & IX-6 & $x_{14}$ & $(6,10)$ & $X_{10}$ & $\lambda_{10}$ & $0.621$\\
\eqref{eq:N15} & IX-6 & $x_{15}$ & $(6,7)$ & $\frac1{896}$ & $\frac{13}{90}$ & $0.847$\\
\eqref{eq:VII7} & VII-34 & $\frac14$ & $(34,3)$ & $\frac19$ & $\frac1{16}$ & $0.312$\\
\bottomrule
\end{tabular}
\end{table}

\smallskip\noindent\emph{The classical evaluations.} The fourth theorem contains everything that the proof of Theorem~\ref{t:C} takes from the theory of the series of Ramanujan and Sato. For $\ell\in\{2,6,14,34\}$ let $I_\ell$ be the open real interval that contains $0$ and is bounded by the real zeros of $G_\ell$ nearest to $0$ on either side:
\begin{equation}\label{eq:Iell}
I_2=\bigl(-\infty,\tfrac1{256}\bigr),\qquad I_6=\bigl(-\tfrac14,\tfrac1{32}\bigr),\qquad I_{14}=\bigl(-\infty,\tfrac{9-4\sqrt2}{49}\bigr),\qquad I_{34}=\bigl(-\tfrac{1+\sqrt{17}}8,\tfrac{9-\sqrt{17}}{32}\bigr).
\end{equation}
Indeed the zeros of $G_2$, $G_6$, $G_{14}$ and $G_{34}$ are $\frac1{256}$; $-\frac14$ and $\frac1{32}$; $\frac14$ and $\frac{9\pm4\sqrt2}{49}$; $1$, $\frac{-1\pm\sqrt{17}}8$ and $\frac{9\pm\sqrt{17}}{32}$. Since $G_\ell(0)=1$, one has $G_\ell>0$ on $I_\ell$. The least absolute value of a zero of $G_\ell$ is
\begin{equation}\label{eq:radii}
R_2=\tfrac1{256},\qquad R_6=\tfrac1{32},\qquad R_{14}=\tfrac{9-4\sqrt2}{49}=0.0682\ldots,\qquad R_{34}=\tfrac{9-\sqrt{17}}{32}=0.1524\ldots
\end{equation}

\begin{mainthm}[Classical evaluations]\label{t:D}
Let $(\ell,N,X_0,\lambda,L)$ be a row of Table~\ref{tab:D}. Then $X_0\in I_\ell$, the power series $Z_\ell$ converges for $|X|<R_\ell$ and has an analytic continuation along the real segment from $0$ to $X_0$, which is again denoted by $Z_\ell$, and
\begin{equation}\label{eq:D}
\bigl[(\theta_X+\lambda)Z_\ell\bigr](X_0)=\frac1{2\pi}\sqrt{\frac{L}{N\,G_\ell(X_0)}} .
\end{equation}
In all rows except $(34,5)^-$ one has $|X_0|<R_\ell$, and the left side is the sum of the convergent series $\sum_{n\ge0}T_\ell(n)\,(n+\lambda)\,X_0^n$.
\end{mainthm}

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.4}
\caption{The rows of Theorem~\ref{t:D}. The point $\tau_*$ of the upper half-plane satisfies $X_\ell(\tau_*)=X_0$ for the Hauptmodul $X_\ell$ of Proposition~\ref{p:haupt}, and $\kappa_2$ is the number read off from a modular equation (Proposition~\ref{p:values}). The numbers $X_{65}$, $\lambda_{65}$, $X_{10}$, $\lambda_{10}$ are those of \eqref{eq:irr}.}\label{tab:D}
\begin{tabular}{@{}cccccc@{}}\toprule
$(\ell,N)$ & $\tau_*$ & $X_0$ & $\kappa_2$ & $\lambda$ & $L$\\\midrule
$(2,11)$ & $i\sqrt{11/2}$ & $\frac1{2^8\,99^2}$ & $\frac{2864871504}{1225}$ & $\frac{19}{280}$ & $2$\\
$(2,29)$ & $i\sqrt{29/2}$ & $\frac1{396^4}$ & $\frac{141468402991086072}{6003725}$ & $\frac{1103}{26390}$ & $2$\\
$(2,65)$ & $i\sqrt{65/2}$ & $X_{65}$ & (in $\Q(\sqrt{65})$) & $\lambda_{65}$ & $2$\\
$(6,7)$ & $i\sqrt{7/6}$ & $\frac1{896}$ & $\frac{507584}{675}$ & $\frac{13}{90}$ & $6$\\
$(6,13)$ & $i\sqrt{13/6}$ & $\frac1{10400}$ & $\frac{216869900}{23409}$ & $\frac{11}{102}$ & $6$\\
$(6,17)$ & $i\sqrt{17/6}$ & $\frac1{39200}$ & $\frac{5912004350}{166617}$ & $\frac{53}{561}$ & $6$\\
$(6,10)$ & $i\sqrt{10/6}$ & $X_{10}$ & (in $\Q(\sqrt3)$) & $\lambda_{10}$ & $6$\\
$(14,2)$ & $i\sqrt{2/14}$ & $\frac1{18}$ & $-\frac{1404}{49}$ & $\frac17$ & $14$\\
$(14,3)$ & $i\sqrt{3/14}$ & $\frac1{25}$ & $-\frac{25}{21}$ & $\frac16$ & $14$\\
$(14,5)$ & $i\sqrt{5/14}$ & $\frac1{49}$ & $\frac{2303}{90}$ & $\frac{11}{60}$ & $14$\\
$(34,3)$ & $i\sqrt{3/34}$ & $\frac19$ & $-\frac{225}{32}$ & $\frac1{16}$ & $34$\\
$(34,5)^-$ & $\frac12+i\sqrt{5/68}$ & $-\frac14$ & $-\frac{23}{10}$ & $\frac9{10}$ & $68$\\
\bottomrule
\end{tabular}
\end{table}

In the row $(34,5)^-$ the point $X_0=-\frac14$ lies in $I_{34}$ but outside the disc $|X|<R_{34}$, so that \eqref{eq:D} is a statement about the analytic continuation; it is the row behind the convergent series \eqref{eq:N5}.

\subsection{Earlier work}\label{ss:earlier}
We distinguish the trinomial identities from the classical modular evaluations on which they rely.

\smallskip\noindent\emph{The conjectures of Sun.} The seven series (VII1)--(VII7) of type~VII are Conjecture~VII of \cite{Sun14,SunList}, the four series of type~VIII are \cite[Conjecture~3.6]{Sun20}, and the two series (IX1) and (IX2) of type~IX are \cite[Conjecture~4.1]{Sun23}. All thirteen have been proved. Zudilin \cite{Zud14} proved (VII1) and (VII3)--(VII6). Proofs of (VII2) and (VII7), of the four series of type~VIII, and of (IX1) and (IX2) are given in \cite{MPVII}, \cite{MPVIII} and \cite{MPIX}, respectively, and, according to its notes, by means of double integrals over real domains, in the public repository \cite{Atlas}, where these notes were added between 20 and 23~December 2026; the three papers describe the notes, the further sources for (IX1), and what is taken from them. The fifteen series \eqref{eq:N1}--\eqref{eq:N15} were compared with these conjectures, with the series involving trinomial coefficients in the later lists \cite{Sun21,Sun26}, and with the register of series, the table of families and the note with five further series of type~VIII of \cite{Atlas}; none of the fifteen was found there. To the best of the authors' knowledge they have not been stated before.

\smallskip\noindent\emph{Lines.} Since $T_n(b,c)=(b^2-4c)^{n/2}P_n\bigl(b/\sqrt{b^2-4c}\bigr)$ with the Legendre polynomial $P_n$, a series of type~VII is a value of $\sum_n\binom{2n}nP_n(y)^2z^n$ and of its derivative in $z$. Zudilin \cite{Zud14} showed that on the curve $z=4(y^2-1)/(y^2+3)^2$ this function is the pull-back of a series with a modular parametrisation of level~$7$ due to Cooper \cite{Coo12}; this is the line that contains (VII1) and (VII3)--(VII6). For general $(y,z)$, van~Hoeij, van~Straten and Zudilin \cite{vHvSZ25} decompose the function as a product of two periods of curves of genus two; these periods satisfy differential equations of order two whose monodromy group is dense in $SL_2(\R)$. For series with one trinomial coefficient, Chan, Wan and Zudilin \cite{CWZ13} use generating functions of Legendre polynomials that factor into two elliptic integrals. For the product $T_n(b_1,c_1)\,T_n(b_2,c_2)^2$ a line of level~$30$ was found in \cite{MPVIII}: it contains the four series of Sun of type~VIII and three further ones, and the method of proof of \cite{MPVIII}, a differential system together with a zero estimate, is the one used here. Theorems~\ref{t:A} and~\ref{t:B} add seven lines: five curves in the plane of type~VII, of levels $2$, $2$, $14$, $14$ and $34$, on which the function of \cite{vHvSZ25} is modular; a second line of type~VIII, of level~$6$; and a line of type~IX, of level~$6$. The authors are not aware of an earlier modular parametrisation of a family of type~IX. Theorem~\ref{t:B} has no counterpart in \cite{Zud14}; for the line of level~$30$ it is the second identity of \cite[Theorem~A]{MPVIII}.

\smallskip\noindent\emph{The trinomial evaluations.} Theorem~\ref{t:C} gives the fifteen series \eqref{eq:N1}--\eqref{eq:N15} and a modular proof of Sun's \eqref{eq:VII7}. The proofs in \cite{Atlas,MPVII} use integrals of two-forms over a square and a torus. Here \eqref{eq:VII7} arises at $x_0=\frac14$ on the same line of level~$34$ as \eqref{eq:N5}. By \eqref{eq:value}, $\pi$ times each sum is $\rho B\beta/(2\kappa)$ times $\sqrt{L/(N\,G_\ell(X_0))}$. The three quadratic irrationalities in \eqref{eq:irr} account for the sums of two square roots in \eqref{eq:N8}, \eqref{eq:N14} and~\eqref{eq:N15}.

\smallskip\noindent\emph{Classical modular evaluations.} All twelve evaluations in Theorem~\ref{t:D} are known. Campbell, Cooper and Ye \cite[Tables~2--4]{CCY} tabulate the Hauptmoduls, the associated modular forms of weight two and the polynomials $G$ and $H$. Their Tables~7, 14, 23 and~43 give the pairs $(X_0,\lambda)$ in our Table~\ref{tab:D} for levels $2$, $6$, $14$ and~$34$, respectively. The rows $(2,11)$ and $(2,29)$ go back to Ramanujan. The rows $(6,7)$, $(6,13)$ and $(6,17)$ are due to Chan, Tanigawa, Yang and Zudilin \cite{CTYZ}, and those of level~$14$ to Cooper and Ye \cite{CY}. The general evaluation in \cite[Theorem~2.4]{CCY} is due to Chan, Chan and Liu \cite[Theorem~2.1]{CCL}.

The negative branch $(34,5)^-$ illustrates the distinction between the two kinds of series. In the second part of \cite[Table~43]{CCY}, the row $N=5$ gives $X_0=-1/4$ and $\lambda=9/10$ and marks the classical series as divergent. We use \eqref{eq:D} in the sense of analytic continuation, as in the level~$5$ example in \cite[Section~4.7, equation~(4.10)]{CCY}. The trinomial series \eqref{eq:N5} converges absolutely. Section~\ref{s:classical} proves all twelve evaluations directly from \textup{(M1)}--\textup{(M6)} by verifying the modular equations and certifying the CM values. Theorems~\ref{t:A} and~\ref{t:B} supply the seven parametrisations and the transfer of the linear weights used in Theorem~\ref{t:C}.

\subsection{Method of proof}\label{ss:method}
For each line the trinomial coefficients satisfy three-term recurrences in $n$ and first-order differential equations in $x$ that involve $T_{n-1}$. The products of the coefficients $T_n$ and $T_{n-1}$ that occur therefore form a vector $v_n$ of size $s\in\{3,4,6\}$ with $\theta v_n=(L_0+nL_1)v_n$ and $(n+1)^3v_{n+1}=r\,R(n)\,v_n$, where $R(n)$ is a cubic polynomial in $n$. Summation over $n$ gives a closed differential system $d\,\theta Y=PY$ of rank $3s$ for the moments $\sum_nn^kv_n$, $k=0,1,2$, with polynomial coefficients and nilpotent residue at $x=0$ (Section~\ref{s:system}). Each of the identities \eqref{eq:A} and \eqref{eq:B} says that an explicit row $\ell$ with polynomial entries annihilates the solution $Y$. A zero estimate (Lemma~\ref{l:zero}) bounds the order of vanishing of $\ell Y$ at $x=0$, if $\ell Y\ne0$; the Taylor coefficients of $\ell Y$ up to this bound are computed exactly and vanish (Sections~\ref{s:zero} and~\ref{s:ident}). Section~\ref{s:conv} proves the convergence on the segments. On the modular side (Section~\ref{s:classical}), the function $Z_\ell$ is identified with a modular form of weight two on $\Gamma_0(\ell)^+$ with a character of order dividing two using a Schwarzian identity. We verify this identity beyond the bound on the number of possible poles. The modular equations between $X_\ell(\tau)$ and $X_\ell(N\tau)$ are verified in the same way. At a fixed point $\tau_*$ of an involution that the modular equation describes, the equation gives the number $\lambda$ and the value \eqref{eq:D}. Finally \eqref{eq:A} and \eqref{eq:B} express $\sum_n(A+Bn)\,a_n(x_0)$ through $Z_\ell$ and $\theta_XZ_\ell$ at $X_0$ (Section~\ref{s:eval}). Figure~\ref{fig:dep} shows the dependencies.

\begin{figure}[ht]
\centering
\includegraphics[width=0.98\textwidth]{figures/dependencies.pdf}
\caption{Dependencies between the results. Shaded boxes are results taken from other sources, dashed boxes contain the steps verified by computation (Section~\ref{s:code}), and thick boxes are the main theorems.}\label{fig:dep}
\end{figure}

\subsection{Organisation and conventions}\label{ss:org}
Sections~\ref{s:system}--\ref{s:conv} prove Theorems~\ref{t:A} and~\ref{t:B}, Section~\ref{s:classical} proves Theorem~\ref{t:D}, Section~\ref{s:eval} proves Theorem~\ref{t:C}, Section~\ref{s:remarks} contains remarks and Section~\ref{s:code} describes the programs. Throughout, $\theta=x\,\dd/\dd x$ and $\theta_X=X\,\dd/\dd X$; vectors are columns unless they are called rows; $I_k$ is the unit matrix of size $k$; $\ord$ is the order of vanishing at $0$ of a power series. Square roots of positive numbers are positive. The letter $N$ denotes the second entry of a row $(\ell,N)$ in Sections~\ref{s:intro}, \ref{s:classical} and~\ref{s:eval}, and the rank of a differential system in Sections~\ref{s:system}--\ref{s:ident}; the letter $\ell$ denotes a level, and also a row of polynomials in Sections~\ref{s:zero} and~\ref{s:ident}, where no level varies. On the modular side $\tau$ is a point of the upper half-plane $\HH$, $q=e^{2\pi\ii\tau}$, $\theta_q=q\,\dd/\dd q=\frac1{2\pi\ii}\,\dd/\dd\tau$ and $\eta_\delta=\eta(\delta\tau)$.

\section{The differential system of a line}\label{s:system}
This section derives, for an arbitrary line \eqref{eq:an}, a first-order differential system from the recurrences of the trinomial coefficients. The construction is the one of \cite[Section~2]{MPVIII}, written for general parameters.

\subsection{Recurrences and derivatives}\label{ss:rec}
The following properties of the coefficients $T_n=T_n(b,c)$ are classical; the proofs are included for completeness. In this subsection $v$ is a variable and $\Delta_v=1-2bv+(b^2-4c)v^2$.

\begin{lemma}\label{l:T}
Let $b$ and $c$ be complex numbers and let $\sqrt c$ be either square root of $c$.
\begin{enumerate}
\item[\textup{(i)}] One has
\[
T_n(b,c)=\sum_{k=0}^{\lfloor n/2\rfloor}\binom n{2k}\binom{2k}k\,b^{n-2k}c^k=\frac1\pi\int_0^\pi\bigl(b+2\sqrt c\cos s\bigr)^n\dd s ,
\]
and $|T_n(b,c)|\le\mu(b,c)^n$ with $\mu(b,c)=\max_{0\le s\le\pi}\bigl|b+2\sqrt c\cos s\bigr|$. The number $\mu(b,c)$ does not depend on the choice of the square root, and $\mu$ is a continuous function on $\C^2$. For real $b$ and $c$,
\begin{equation}\label{eq:mu}
\mu(b,c)=|b|+2\sqrt c\quad\text{if }c\ge0,\qquad\mu(b,c)=\sqrt{b^2+4|c|}\quad\text{if }c\le0 .
\end{equation}
\item[\textup{(ii)}] $\sum_{n\ge0}T_n(b,c)\,v^n=\Delta_v^{-1/2}$ as power series in $v$.
\item[\textup{(iii)}] For $n\ge0$, with $T_{-1}=0$,
\begin{equation}\label{eq:rec3}
(n+1)\,T_{n+1}=(2n+1)\,b\,T_n-n\,(b^2-4c)\,T_{n-1} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) In the expansion of $(y^2+by+c)^n$ the monomial $y^n$ arises by taking $y^2$ from $k$ of the factors, $c$ from $k$ other factors and $by$ from the remaining $n-2k$ factors; there are $n!/(k!\,k!\,(n-2k)!)=\binom n{2k}\binom{2k}k$ such choices. This is the first formula. For the second one expand $(b+2\sqrt c\cos s)^n=\sum_j\binom njb^{n-j}(2\sqrt c)^j\cos^js$. The substitution $s\mapsto\pi-s$ gives $\int_0^\pi\cos^js\,\dd s=0$ for odd $j$, and $\frac1\pi\int_0^\pi\cos^{2k}s\,\dd s=4^{-k}\binom{2k}k$; hence the integral is $\sum_k\binom n{2k}b^{n-2k}(4c)^k\,4^{-k}\binom{2k}k$. The bound follows from the integral. The same substitution replaces $\sqrt c$ by $-\sqrt c$ in the maximum, so that $\mu$ does not depend on the square root. The function $(b,\sigma)\mapsto\max_{0\le s\le\pi}|b+2\sigma\cos s|$ is continuous on $\C^2$, as a maximum over a compact interval of a jointly continuous function, and it is even in $\sigma$; hence it is a continuous function of $(b,\sigma^2)$. If $b$ is real and $c\ge0$, then $|b+2\sqrt c\cos s|\le|b|+2\sqrt c$, with equality for $s=0$ or $s=\pi$. If $b$ is real and $c\le0$, then $\sqrt c=\ii\sqrt{|c|}$ and $|b+2\sqrt c\cos s|^2=b^2+4|c|\cos^2s\le b^2+4|c|$, with equality for $s=0$.

(ii) By (i), and by the expansions $\sum_{m\ge0}\binom{m+2k}{2k}t^m=(1-t)^{-2k-1}$ and $\sum_{k\ge0}\binom{2k}kt^k=(1-4t)^{-1/2}$,
\begin{align*}
\sum_{n\ge0}T_nv^n&=\sum_{k\ge0}\binom{2k}k(cv^2)^k\sum_{m\ge0}\binom{m+2k}{2k}(bv)^m=\sum_{k\ge0}\binom{2k}k\frac{(cv^2)^k}{(1-bv)^{2k+1}}\\
&=\frac1{1-bv}\Bigl(1-\frac{4cv^2}{(1-bv)^2}\Bigr)^{-1/2}=\bigl((1-bv)^2-4cv^2\bigr)^{-1/2}=\Delta_v^{-1/2}.
\end{align*}

(iii) Since $\frac{\dd}{\dd v}\Delta_v^{-1/2}=-\frac12\Delta_v'\Delta_v^{-3/2}$ and $-\frac12\Delta_v'=b-(b^2-4c)v$, part (ii) gives $\Delta_v\sum_nnT_nv^{n-1}=\bigl(b-(b^2-4c)v\bigr)\sum_nT_nv^n$. The coefficient of $v^n$ is
\[
(n+1)T_{n+1}-2bn\,T_n+(b^2-4c)(n-1)T_{n-1}=b\,T_n-(b^2-4c)\,T_{n-1},
\]
which is \eqref{eq:rec3}.
\end{proof}

From now on $b$ and $c$ are rational functions of $x$ with $c\ne0$ and $b^2-4c\ne0$, and
\begin{equation}\label{eq:kappamu}
\Delta=b^2-4c,\qquad\kappa_c=\frac{\theta c}{2c},\qquad\nu_{b,c}=\theta b-b\,\kappa_c .
\end{equation}

\begin{lemma}\label{l:deriv}
As polynomials in $b$ and $c$, for $n\ge0$, one has $\partial T_n/\partial b=n\,T_{n-1}$ and $2c\,\partial T_n/\partial c=n\,(T_n-b\,T_{n-1})$. Consequently
\begin{equation}\label{eq:thT}
\theta T_n=n\,\bigl(\kappa_c\,T_n+\nu_{b,c}\,T_{n-1}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Differentiating the generating function of Lemma~\ref{l:T}(ii) with respect to $c$ and to $v$, with $\partial\Delta_v/\partial c=-4v^2$ and $v\,\partial\Delta_v/\partial v=-2bv+2(b^2-4c)v^2$, gives
\[
\sum_n\frac{\partial T_n}{\partial c}\,v^n=2v^2\,\Delta_v^{-3/2},\qquad\sum_nn\,T_nv^n=\bigl(bv-(b^2-4c)v^2\bigr)\Delta_v^{-3/2} .
\]
Moreover $\sum_nn\,T_{n-1}v^n=v\sum_m(m+1)T_mv^m=v\bigl(v\frac{\dd}{\dd v}+1\bigr)\Delta_v^{-1/2}$, hence
\[
\sum_{n}n\,b\,T_{n-1}v^n=bv\bigl(bv-(b^2-4c)v^2+\Delta_v\bigr)\Delta_v^{-3/2}=bv\,(1-bv)\,\Delta_v^{-3/2} .
\]
Subtracting, $\sum_nn(T_n-bT_{n-1})v^n=\bigl(bv-(b^2-4c)v^2-bv+b^2v^2\bigr)\Delta_v^{-3/2}=4cv^2\Delta_v^{-3/2}$, which is $2c$ times the first series; this is the second formula. The homogeneity $T_n(\lambda b,\lambda^2c)=\lambda^nT_n(b,c)$, differentiated with respect to $\lambda$ at $\lambda=1$, gives $b\,\partial T_n/\partial b+2c\,\partial T_n/\partial c=nT_n$, so that $b\,\partial T_n/\partial b=nT_n-n(T_n-bT_{n-1})=nb\,T_{n-1}$; dividing this identity of polynomials by $b$ gives the first formula. By the chain rule,
\[
\theta T_n=\frac{\partial T_n}{\partial b}\,\theta b+\frac{\partial T_n}{\partial c}\,\theta c=n\,T_{n-1}\,\theta b+\frac{\theta c}{2c}\,n\,(T_n-b\,T_{n-1}),
\]
which is \eqref{eq:thT}.
\end{proof}

Put $t_n=(T_n,T_{n-1})$, a column, so that $t_0=(1,0)$, and
\begin{equation}\label{eq:KS}
\begin{gathered}
K_1=\begin{pmatrix}\kappa_c&\nu_{b,c}\\[3pt]-\dfrac{\nu_{b,c}}{\Delta}&\kappa_c+\dfrac{2b\,\nu_{b,c}}{\Delta}\end{pmatrix},\qquad K_0=\begin{pmatrix}0&0\\[3pt]0&-\dfrac{\theta\Delta}{2\Delta}\end{pmatrix},\\
S_0=\begin{pmatrix}b&0\\1&0\end{pmatrix},\qquad S_1=\begin{pmatrix}2b&-\Delta\\1&0\end{pmatrix}.
\end{gathered}
\end{equation}

\begin{lemma}\label{l:pairs}
For $n\ge0$,
\begin{equation}\label{eq:pairs}
\theta\,t_n=(K_0+nK_1)\,t_n,\qquad(n+1)\,t_{n+1}=(S_0+nS_1)\,t_n .
\end{equation}
\end{lemma}

\begin{proof}
The first row of the second statement is \eqref{eq:rec3}, written as $(n+1)T_{n+1}=(b+2nb)\,T_n-n\Delta\,T_{n-1}$, and its second row is the identity $(n+1)T_n=(1+n)T_n$. The first row of the first statement is \eqref{eq:thT}. For its second row let $n\ge1$. By \eqref{eq:thT} with $n-1$ in place of $n$, $\theta T_{n-1}=(n-1)\bigl(\kappa_cT_{n-1}+\nu_{b,c}T_{n-2}\bigr)$, and \eqref{eq:rec3} with $n-1$ in place of $n$ gives $(n-1)\,T_{n-2}=\bigl((2n-1)\,b\,T_{n-1}-n\,T_n\bigr)/\Delta$; hence
\[
\theta T_{n-1}=-\frac{n\,\nu_{b,c}}{\Delta}\,T_n+\Bigl((n-1)\,\kappa_c+\frac{(2n-1)\,b\,\nu_{b,c}}{\Delta}\Bigr)T_{n-1} .
\]
The coefficient of $T_n$ is $n$ times the entry $-\nu_{b,c}/\Delta$ of $K_1$. The coefficient of $T_{n-1}$ is $n\bigl(\kappa_c+2b\nu_{b,c}/\Delta\bigr)-\bigl(\kappa_c+b\nu_{b,c}/\Delta\bigr)$, and
\[
\kappa_c+\frac{b\,\nu_{b,c}}{\Delta}=\frac{\kappa_c(b^2-4c)+b\,\theta b-b^2\kappa_c}{\Delta}=\frac{b\,\theta b-2\,\theta c}{\Delta}=\frac{\theta\Delta}{2\Delta},
\]
because $4c\,\kappa_c=2\,\theta c$ and $\theta\Delta=2b\,\theta b-4\,\theta c$. This is the second row of $K_0+nK_1$. For $n=0$ the pair is $t_0=(1,0)$, one has $\theta t_0=0$, and the first column of $K_0$ vanishes.
\end{proof}

\subsection{The vectors and their moments}\label{ss:moments}
For a matrix $C=\bigl(\begin{smallmatrix}\alpha_1&\alpha_2\\\alpha_3&\alpha_4\end{smallmatrix}\bigr)$ let
\[
\Sy C=\begin{pmatrix}\alpha_1^2&2\alpha_1\alpha_2&\alpha_2^2\\\alpha_1\alpha_3&\alpha_1\alpha_4+\alpha_2\alpha_3&\alpha_2\alpha_4\\\alpha_3^2&2\alpha_3\alpha_4&\alpha_4^2\end{pmatrix},\qquad\sy(C)=\begin{pmatrix}2\alpha_1&2\alpha_2&0\\\alpha_3&\alpha_1+\alpha_4&\alpha_2\\0&2\alpha_3&2\alpha_4\end{pmatrix}.
\]
If a pair $(p,q)$ is transformed by $C$, then $(p^2,pq,q^2)$ is transformed by $\Sy C$: for $p'=\alpha_1p+\alpha_2q$ and $q'=\alpha_3p+\alpha_4q$,
\begin{gather*}
p'^2=\alpha_1^2p^2+2\alpha_1\alpha_2\,pq+\alpha_2^2q^2,\qquad q'^2=\alpha_3^2p^2+2\alpha_3\alpha_4\,pq+\alpha_4^2q^2,\\
p'q'=\alpha_1\alpha_3\,p^2+(\alpha_1\alpha_4+\alpha_2\alpha_3)\,pq+\alpha_2\alpha_4\,q^2 .
\end{gather*}
In particular $\Sy(\lambda C)=\lambda^2\,\Sy C$ for a scalar $\lambda$. If a derivation $\theta$ acts on $(p,q)$ by $C$, that is, $\theta p=\alpha_1p+\alpha_2q$ and $\theta q=\alpha_3p+\alpha_4q$, then it acts on $(p^2,pq,q^2)$ by $\sy(C)$:
\[
\theta(p^2)=2\alpha_1\,p^2+2\alpha_2\,pq,\qquad\theta(pq)=\alpha_3\,p^2+(\alpha_1+\alpha_4)\,pq+\alpha_2\,q^2,\qquad\theta(q^2)=2\alpha_3\,pq+2\alpha_4\,q^2 .
\]
For a pair $t_n=(T_n,T_{n-1})$ write $\Sy t_n=(T_n^2,\,T_nT_{n-1},\,T_{n-1}^2)$.

Let now a line \eqref{eq:an} be given. For its $j$-th factor let $t_n^{(j)}$, $K^{(j)}(n)=K_0^{(j)}+nK_1^{(j)}$ and $S^{(j)}(n)=S_0^{(j)}+nS_1^{(j)}$ be the pair and the matrices \eqref{eq:KS} formed with $(b_j,c_j)$; for a line with one factor the index is omitted. According to the three types put
\begin{equation}\label{eq:vn}
v_n=\begin{cases}
r^n\,\bn\,\Sy t_n&\text{(type VII, }s=3),\\[2pt]
r^n\,t_n^{(1)}\otimes\Sy t_n^{(2)}&\text{(type VIII, }s=6),\\[2pt]
r^n\,\bn\,t_n^{(1)}\otimes t_n^{(2)}&\text{(type IX, }s=4),
\end{cases}
\end{equation}
a column of size $s$ with entries in $\Q(x)$. Its first entry is $a_n$. Define matrices of size $s$ that are polynomials in $n$:
\begin{equation}\label{eq:LR}
\begin{aligned}
L(n)&=n\,\frac{\theta r}{r}\,I_s+\begin{cases}\sy\bigl(K(n)\bigr),\\[1pt]K^{(1)}(n)\otimes I_3+I_2\otimes\sy\bigl(K^{(2)}(n)\bigr),\\[1pt]K^{(1)}(n)\otimes I_2+I_2\otimes K^{(2)}(n),\end{cases}\\
R(n)&=\begin{cases}2(2n+1)\,\Sy S(n),\\[1pt]S^{(1)}(n)\otimes\Sy S^{(2)}(n),\\[1pt]2(2n+1)\,S^{(1)}(n)\otimes S^{(2)}(n),\end{cases}
\end{aligned}
\end{equation}
in the order of the three types.

\begin{lemma}\label{l:vn}
The entries of $L(n)$ have degree at most one in $n$ and those of $R(n)$ degree at most three, so that $L(n)=L_0+nL_1$ and $R(n)=R_0+nR_1+n^2R_2+n^3R_3$ with matrices $L_i,R_i$ over $\Q(x)$, and for all $n\ge0$
\begin{equation}\label{eq:termwise}
\theta v_n=L(n)\,v_n,\qquad(n+1)^3\,v_{n+1}=r\,R(n)\,v_n .
\end{equation}
\end{lemma}

\begin{proof}
The entries of $K(n)$ and $S(n)$ have degree at most one in $n$; hence so do those of $\sy(K(n))$, and those of $\Sy S(n)$ have degree at most two. This gives the statement on the degrees. By Lemma~\ref{l:pairs} and the two properties above, $\theta t_n=K(n)t_n$, $\theta\,\Sy t_n=\sy(K(n))\,\Sy t_n$, $(n+1)\,t_{n+1}=S(n)\,t_n$ and $(n+1)^2\,\Sy t_{n+1}=\Sy S(n)\,\Sy t_n$. Moreover $\theta(r^n)=n\,(\theta r/r)\,r^n$, the binomial coefficient does not depend on $x$, and
\begin{equation}\label{eq:binrec}
(n+1)\binom{2n+2}{n+1}=2(2n+1)\binom{2n}n .
\end{equation}
For type~VIII the product rule gives
\begin{align*}
\theta v_n&=n\,\frac{\theta r}r\,v_n+r^n\bigl(K^{(1)}(n)\,t_n^{(1)}\bigr)\otimes\Sy t_n^{(2)}+r^n\,t_n^{(1)}\otimes\bigl(\sy(K^{(2)}(n))\,\Sy t_n^{(2)}\bigr)\\&=L(n)\,v_n,\\
(n+1)^3v_{n+1}&=r^{n+1}\bigl((n+1)\,t_{n+1}^{(1)}\bigr)\otimes\bigl((n+1)^2\,\Sy t_{n+1}^{(2)}\bigr)=r\,\bigl(S^{(1)}(n)\otimes\Sy S^{(2)}(n)\bigr)v_n .
\end{align*}
For type~VII, $\theta v_n=n(\theta r/r)\,v_n+r^n\bn\,\sy(K(n))\,\Sy t_n=L(n)\,v_n$, and by \eqref{eq:binrec}
\[
(n+1)^3v_{n+1}=r^{n+1}\,(n+1)\tbinom{2n+2}{n+1}\,(n+1)^2\,\Sy t_{n+1}=r\cdot2(2n+1)\,\Sy S(n)\,v_n .
\]
For type~IX, in the same way, $\theta v_n=n(\theta r/r)v_n+r^n\bn\bigl((K^{(1)}(n)t_n^{(1)})\otimes t_n^{(2)}+t_n^{(1)}\otimes(K^{(2)}(n)t_n^{(2)})\bigr)=L(n)\,v_n$ and
\begin{align*}
(n+1)^3v_{n+1}&=r^{n+1}\,(n+1)\tbinom{2n+2}{n+1}\,\bigl((n+1)\,t_{n+1}^{(1)}\bigr)\otimes\bigl((n+1)\,t_{n+1}^{(2)}\bigr)\\&=r\cdot2(2n+1)\,\bigl(S^{(1)}(n)\otimes S^{(2)}(n)\bigr)v_n .\qedhere
\end{align*}
\end{proof}

By the conditions imposed on a line, $r\in x\,\Q[[x]]$ and $T_n(b_j,c_j)\in\Q[[x]]$, so that the entries of $v_n$ are power series divisible by $x^n$, and the moments
\[
Y_k=\sum_{n=0}^{\infty}n^k\,v_n\in\Q[[x]]^s\qquad(k\ge0)
\]
are well defined. Thus $F$ is the first entry of $Y_0$ and $J$ is the first entry of $Y_1$.

\begin{proposition}\label{p:system}
Let $M$ be the matrix of size $N=3s$ over $\Q(x)$
\begin{equation}\label{eq:M}
M=\begin{pmatrix}L_0&L_1&0\\0&L_0&L_1\\L_1\Xi_0&L_1\Xi_1&L_0+L_1\Xi_2\end{pmatrix},\qquad\Xi_j=(I_s-rR_3)^{-1}\,r\,R_j .
\end{equation}
\begin{enumerate}
\item[\textup{(a)}] The vector $Y=(Y_0,Y_1,Y_2)\in\Q[[x]]^N$ satisfies $\theta Y=MY$ and $Y(0)=(1,0,\dots,0)$.
\item[\textup{(b)}] The entries of $M$ are regular at $x=0$, and $M(0)^3=0$.
\item[\textup{(c)}] Let $d\in\Z[x]$ be a common denominator of the entries of $M$ with $d(0)\ne0$ such that $P=dM$ has entries in $\Z[x]$. Then
\begin{equation}\label{eq:system}
d\,\theta Y=P\,Y,\qquad P(0)^3=0 .
\end{equation}
For the seven lines of Table~\ref{tab:lines} one may take the polynomials $d$ of \eqref{eq:dpol}; the rank $N$, the degree of $d$ and the maximum $D$ of the degrees of $d$ and of the entries of $P$ are given in Table~\ref{tab:zero}.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Summing the first identity of \eqref{eq:termwise} multiplied by $n^k$ gives $\theta Y_k=L_0Y_k+L_1Y_{k+1}$. Summing the second one gives
\[
Y_3=\sum_{n\ge0}(n+1)^3v_{n+1}=r\,(R_0Y_0+R_1Y_1+R_2Y_2+R_3Y_3) .
\]
The functions $b_j$ and $c_j$ are regular at $0$, hence so are the entries of $S_0^{(j)}$ and $S_1^{(j)}$ and those of $R_0,\dots,R_3$; since $r(0)=0$, the matrix $I_s-rR_3$ is invertible over $\Q[[x]]$, so that $Y_3=\Xi_0Y_0+\Xi_1Y_1+\Xi_2Y_2$ and $\theta Y=MY$. The initial value is $v_0(0)=(1,0,\dots,0)$, and $Y_1(0)=Y_2(0)=0$ because $v_n(0)=0$ for $n\ge1$.

(b) For a rational function $f\ne0$ write $f=x^k g$ with $g$ regular at $0$ and $g(0)\ne0$; then $\theta f/f=k+\theta g/g$ is regular at $0$. Hence $\theta r/r$ and $\kappa_{c_j}=\theta c_j/(2c_j)$ are regular at $0$, and so is $\nu_{b_j,c_j}$. Since $\Delta_j=b_j^2-4c_j$ does not vanish at $0$, the entries of $K_1^{(j)}$ are regular at $0$, and $\theta\Delta_j/(2\Delta_j)$ is regular and vanishes at $0$, because $\theta g$ vanishes at $0$ for every $g$ regular at $0$. Thus $K_0^{(j)}(0)=0$. By \eqref{eq:LR}, $L_0$ is obtained from the matrices $K_0^{(j)}$ alone, so that $L_0(0)=0$, and $L_1$ is regular at $0$. By the proof of (a), $\Xi_j$ is regular at $0$ and $\Xi_j(0)=0$. Therefore $M$ is regular at $0$ and
\[
M(0)=\begin{pmatrix}0&L_1(0)&0\\0&0&L_1(0)\\0&0&0\end{pmatrix},
\]
a block matrix whose cube vanishes.

(c) By (b) the entries of $M$ have denominators that do not vanish at $0$, so that $d$ exists, and $P(0)^3=d(0)^3M(0)^3=0$. The polynomials \eqref{eq:dpol} and the numbers of Table~\ref{tab:zero} are obtained by computing the matrices $M$ of the seven lines in exact arithmetic from \eqref{eq:KS}, \eqref{eq:LR} and \eqref{eq:M} (Section~\ref{s:code}).
\end{proof}

The polynomials $d$ of the seven lines are
\begin{align}
\text{VIII-6:}\quad&9\,(x-3)^2(x+1)(x+3)^4(x+9)(5x-3)(5x+9)(13x+9),\notag\\
\text{VII-14a:}\quad&(x-1)(x+1)^4(3x-1)(7x-1)(4x^2-3x+1)(5x^2-2x+1),\notag\\
\text{VII-14b:}\quad&(x-1)^2(x+1)(2x-1)^2(2x+1)(3x+1)(3x^2-1)(5x^2-1)\notag\\&\quad{}\times(7x^2-2x-1)(7x^2+2x-1)(19x^3-x^2-3x+1),\notag\\
\text{VII-2a:}\quad&2\,(x+1)(x+2)(3x+2)(x^2-4x-4)(7x^2+4x-4),\notag\\
\text{VII-2b:}\quad&3\,(2x+1)(3x-1)^4(3x+1)(4x-1)(4x+1)(6x-1)^2(6x+1)\label{eq:dpol}\\&\quad{}\times(12x^2-1)(18x^2-1)(72x^2+18x-1),\notag\\
\text{VII-34:}\quad&16\,(x-2)(x-1)(x+2)^2(x^2-2)(x^2+2x-4)(x^2+2x+4)^2\notag\\&\quad{}\times(2x^2-x-2)(4x^2-7x+2)(x^3-x-2),\notag\\
\text{IX-6:}\quad&(x+1)(2x-1)(2x+1)(4x+1)(4x^3+1)(16x^3+1)(x^2-x+1)^4(2x^2-2x-1)\notag\\*&\quad{}\times(4x^2-x+1)(4x^2+2x+1)(8x^2+4x-1)(16x^2-4x+1)\notag\\*&\quad{}\times(2x^4-4x^3-6x^2+8x-1)(16x^4+4x^3-3x^2+x+1)\notag\\*&\quad{}\times(2x^5+12x^4-2x^3+5x^2+1).\notag
\end{align}
The number $N$ is the number of entries that are kept; no statement about the minimality of the systems is needed.

\section{A zero estimate}\label{s:zero}
The following lemma bounds the order of vanishing of a linear form with polynomial coefficients in a solution of a system such as \eqref{eq:system}. It involves no bound on the size of the coefficients. It is \cite[Lemma~3.1]{MPVIII}; since it is applied here to seven systems, the proof is repeated.

\begin{lemma}\label{l:zero}
Let $k$ be a field of characteristic zero, $\theta=x\,\dd/\dd x$, and let $d\in k[x]$ and $P\in M_N(k[x])$ have degrees at most $D$, with $d(0)\ne0$ and $P(0)$ nilpotent. Let $Y\in k[[x]]^N$ satisfy $d\,\theta Y=PY$, and let $\ell\in k[x]^N$ be a row with entries of degree at most $h$. If $\ell Y\ne0$, then
\begin{equation}\label{eq:zero}
\ord_{x=0}(\ell Y)\le Nh+D\,\frac{N(N-1)}{2} .
\end{equation}
\end{lemma}

\begin{proof}
For a row $v$ with entries in $K=k((x))$ put $\fD v=d\,\theta v+vP$. Then $\fD(fv)=d\,\theta(f)\,v+f\,\fD v$ for $f\in K$, and, since $PY=d\,\theta Y$,
\begin{equation}\label{eq:DvY}
(\fD v)\,Y=d\,(\theta v)\,Y+v\,PY=d\,(\theta v)\,Y+d\,v\,\theta Y=d\,\theta(vY) .
\end{equation}
Let $\ell_i=\fD^i\ell$. Since $\theta$ does not raise the degree of a polynomial and $d$, $P$ have degrees at most $D$, these are rows with polynomial entries of degree at most $h+iD$, and $\ell_iY=(d\theta)^i(\ell Y)$ by \eqref{eq:DvY}. Let $\sigma\le N$ be the dimension over $k(x)$ of the space $W$ spanned by all $\ell_i$. Then $\ell_0,\dots,\ell_{\sigma-1}$ are linearly independent: let $i$ be the smallest index with a dependence $\ell_i=\sum_{j<i}f_j\ell_j$, $f_j\in k(x)$, and let $W'$ be the span of $\ell_0,\dots,\ell_{i-1}$. Then
\[
\ell_{i+1}=\fD\ell_i=\sum_{j<i}\bigl(d\,\theta(f_j)\,\ell_j+f_j\,\ell_{j+1}\bigr)\in W',
\]
because $\ell_i\in W'$; more generally $\fD W'\subset W'$ by the same computation, so that all $\ell_m$ lie in $W'$. Hence $W=W'$ and $i=\sigma$. In particular $W$ is stable under $\fD$.

Let $O=k[[x]]$ and $E=W_K\cap O^N$, where $W_K=W\otimes K$. The ring $O$ is a discrete valuation ring, and $E$ is a submodule of $O^N$; hence $E$ is free of finite rank. Its rank is $\sigma$, because every element of $W_K$ becomes an element of $E$ after multiplication by a power of $x$, so that $E\otimes_OK=W_K$. The module $E$ is saturated in $O^N$, that is, $E\cap xO^N=xE$: if $xy\in W_K$ with $y\in O^N$, then $y\in W_K\cap O^N=E$. Finally $E$ is stable under $\fD$: the operator $\fD$ maps $O^N$ to itself because $d$ and $P$ are polynomials, and it maps $W_K$ to itself because $W$ is stable and $\fD(fv)=d\,\theta(f)v+f\,\fD v$ for $f\in K$.

By saturation the map $E/xE\to O^N/xO^N=k^N$ is injective. The operator $\fD$ maps $xO^N$ into itself, since $\fD(xv)=dx\,v+x\,\fD v$, and for $v\in O^N$ one has $\theta v\in xO^N$, so that $\fD v\equiv v(0)P(0)$ modulo $xO^N$. Thus $\fD$ induces on $O^N/xO^N=k^N$ the multiplication by $P(0)$ on the right, which is nilpotent; hence the endomorphism of the subspace $E/xE$ induced by $\fD$ is nilpotent.

Choose an $O$-basis of $E$ and let $S$ be the $\sigma\times N$ matrix whose rows are the elements of this basis. Let $\Lambda$ be the matrix with rows $\ell_0,\dots,\ell_{\sigma-1}$. These rows lie in $E$, so that $\Lambda=BS$ with $B\in M_\sigma(O)$, and $\det B\ne0$ because the rows of $\Lambda$ are independent. Since $\Lambda$ has rank $\sigma$, the determinant $\det\Lambda_I$ of the submatrix formed by some set $I$ of $\sigma$ columns is not zero; it is a polynomial of degree at most
\[
m_0=\sum_{i=0}^{\sigma-1}(h+iD)=\sigma h+D\,\frac{\sigma(\sigma-1)}2 .
\]
A nonzero polynomial of degree at most $m_0$ vanishes at $x=0$ to order at most $m_0$. From $\det\Lambda_I=\det B\cdot\det S_I$ and $\det S_I\in O$ one gets $\ord\det B\le\ord\det\Lambda_I\le m_0$, and the formula for the inverse by cofactors shows that the entries of $B^{-1}$ have poles of order at most $m_0$.

Suppose now that $\varrho=\ell Y$ is not zero and that $\ord\varrho>m_0$. The entries of $\Lambda Y$ are $\ell_iY=(d\theta)^i\varrho$, and they have order greater than $m_0$, because neither $\theta$ nor the multiplication by $d$ lowers the order of a power series. Hence $\zeta:=SY=B^{-1}\Lambda Y$ lies in $xO^\sigma$, and $\zeta\ne0$ because $B\zeta=\Lambda Y$ has the entry $\varrho$. As $E$ is stable under $\fD$, there is a matrix $C\in M_\sigma(O)$ with $\fD S=CS$ (the operator applied to each row), and $C(0)$ is nilpotent, because it is the matrix, in the basis of $E/xE$ given by the rows of $S$, of the endomorphism induced by $\fD$. By \eqref{eq:DvY}, $d\,\theta\zeta=(\fD S)Y=C\zeta$. Write $\zeta=x^m\zeta_0+O(x^{m+1})$ with $m\ge1$ and $\zeta_0\in k^\sigma$, $\zeta_0\ne0$. Comparing the coefficients of $x^m$ gives $d(0)\,m\,\zeta_0=C(0)\zeta_0$, so that $d(0)m\ne0$ is an eigenvalue of the nilpotent matrix $C(0)$. This contradiction shows $\ord\varrho\le m_0$, and $m_0\le Nh+DN(N-1)/2$ because $\sigma\le N$.
\end{proof}

In particular, if the Taylor coefficients of $\ell Y$ of all indices from $0$ to $Nh+DN(N-1)/2$ vanish, then $\ell Y=0$.

\subsection{Taylor coefficients}\label{ss:taylor}
The coefficients of the solution of \eqref{eq:system} are computed by a recurrence. Write $d=\sum_jd_jx^j$, $P=\sum_jP_jx^j$ and $Y=\sum_{k\ge0}y_kx^k$ with $y_k\in\Q^N$. The coefficient of $x^k$ in $d\,\theta Y=PY$ is $\sum_jd_j\,(k-j)\,y_{k-j}=\sum_jP_j\,y_{k-j}$, that is,
\begin{equation}\label{eq:yrec}
(d_0k-P_0)\,y_k=\sum_{j=1}^{\min(k,D)}\bigl(P_j-(k-j)\,d_j\bigr)\,y_{k-j}\qquad(k\ge1),
\end{equation}
and since $P_0^3=P(0)^3=0$ and $d_0=d(0)\ne0$,
\begin{equation}\label{eq:inv}
(d_0k-P_0)^{-1}=\frac1{d_0k}+\frac{P_0}{(d_0k)^2}+\frac{P_0^2}{(d_0k)^3}\qquad(k\ge1) :
\end{equation}
the product of the right side with $d_0k-P_0$ is $I_N-P_0^3/(d_0k)^3=I_N$. Hence \eqref{eq:yrec} determines $y_k$ for $k\ge1$ from $y_0=Y(0)=(1,0,\dots,0)$. For a row $\ell=\sum_j\ell^{(j)}x^j$ with $\ell^{(j)}\in\Q^N$ the coefficient of $x^k$ in $\ell Y$ is $\sum_j\ell^{(j)}y_{k-j}$.

\section{The two identities}\label{s:ident}
The statements of Theorems~\ref{t:A} and~\ref{t:B} are now written as linear relations for the solution $Y$ of \eqref{eq:system} and proved as identities between power series.

\subsection{The series \texorpdfstring{$Z_\ell$}{Z} and its differential operator}\label{ss:Z}
Let $G=1+\sum_{j\ge1}g_jX^j$ and $H=\sum_{j\ge1}h_jX^j$ be polynomials, put $g_0=1$ and $h_0=0$, and let
\begin{equation}\label{eq:LZ}
\cL_{G,H}=G\,\theta_X^3+\tfrac32\,\theta_X(G)\,\theta_X^2+\bigl(\tfrac12\,\theta_X^2(G)-H\bigr)\theta_X-\tfrac12\,\theta_X(H),
\end{equation}
where $\theta_X(G)=\sum_jj\,g_jX^j$, $\theta_X^2(G)=\sum_jj^2g_jX^j$ and $\theta_X(H)=\sum_jj\,h_jX^j$ are polynomials. For $(G,H)=(G_\ell,H_\ell)$ the operator is denoted by $\cL_\ell$.

\begin{lemma}\label{l:LZ}
A power series $\sum_{n\ge0}T(n)X^n$ is annihilated by $\cL_{G,H}$ if and only if the sequence $T(n)$ satisfies \eqref{eq:rec}. In particular $\cL_\ell Z_\ell=0$, and $Z_\ell$ is the only power series with constant term $1$ that is annihilated by $\cL_\ell$.
\end{lemma}

\begin{proof}
For an integer $m\ge0$ the four terms of \eqref{eq:LZ} contribute $g_jm^3$, $\frac32j\,g_jm^2$, $(\frac12j^2g_j-h_j)\,m$ and $-\frac12j\,h_j$ to the coefficient of $X^{m+j}$ in $\cL_{G,H}X^m$. Since $m^3+\frac32jm^2+\frac12j^2m=m\,(m+\frac j2)(m+j)$,
\begin{equation}\label{eq:LZs}
\cL_{G,H}\,X^m=\sum_{j\ge0}\bigl(m+\tfrac j2\bigr)\bigl(m\,(m+j)\,g_j-h_j\bigr)X^{m+j} .
\end{equation}
Hence the coefficient of $X^m$ in $\cL_{G,H}\sum_nT(n)X^n$ is $\sum_{j\ge0}\bigl(m-\frac j2\bigr)\bigl((m-j)\,m\,g_j-h_j\bigr)T(m-j)$; the term $j=0$ is $m^3\,T(m)$. The vanishing of this coefficient for $m=n+1\ge1$ is \eqref{eq:rec}, and for $m=0$ the coefficient is $0$. Since $(n+1)^3\ne0$, the recurrence determines the sequence from $T(0)$.
\end{proof}

\subsection{Two rows}\label{ss:rows}
Fix a line of Table~\ref{tab:lines} with its data $\ell$, $X$ and $\rho$ of Table~\ref{tab:A} and $\alpha$, $\beta$ of Theorem~\ref{t:B}. The function $X\in\Q(x)$ has a zero of some order $v\ge1$ at $x=0$, and $\rho^2\in\Q(x)$ is regular at $0$ with value $1$. Put
\begin{equation}\label{eq:kq}
\kappa=\frac{X}{\theta X},\qquad q_\rho=\frac{\theta\rho}{\rho}=\frac{\theta(\rho^2)}{2\rho^2} .
\end{equation}
These are rational functions; they are regular at $x=0$, with $\kappa(0)=1/v$ (proof of Proposition~\ref{p:system}(b)), and they are listed in Table~\ref{tab:kq}. If $\zeta\in\Q[[X]]$, then $\zeta(X(x))\in\Q[[x]]$ and, by the chain rule,
\begin{equation}\label{eq:chain}
\kappa\,\theta\bigl(\zeta(X(x))\bigr)=\frac{X}{\theta X}\cdot\zeta'(X)\,\theta X=(\theta_X\zeta)(X(x)) .
\end{equation}
Thus the operator $\kappa\theta$ on $\Q[[x]]$ corresponds to $\theta_X$, and we define
\begin{equation}\label{eq:Lx}
\cL^{x}=G_\ell(X)\,(\kappa\theta)^3+\tfrac32\,(\theta_XG_\ell)(X)\,(\kappa\theta)^2+\bigl(\tfrac12\,(\theta_X^2G_\ell)(X)-H_\ell(X)\bigr)(\kappa\theta)-\tfrac12\,(\theta_XH_\ell)(X),
\end{equation}
with $X=X(x)$, an operator on $\Q[[x]]$ with coefficients in $\Q(x)$ that are regular at $0$. By \eqref{eq:chain} and Lemma~\ref{l:LZ},
\begin{equation}\label{eq:LxZ}
\cL^{x}\bigl(Z_\ell(X(x))\bigr)=(\cL_\ell Z_\ell)(X(x))=0 .
\end{equation}

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{2.0}
\caption{The functions $\kappa=X/\theta X$ and $q_\rho=\theta\rho/\rho$ of the seven lines.}\label{tab:kq}
\begin{tabular}{@{}lcc@{}}\toprule
line & $\kappa$ & $q_\rho$\\\midrule
VIII-6 & $\dfrac{(x + 9) (5 x + 9)}{54 (x + 3)}$ & $\dfrac{x (5 x^{2} + 66 x + 81)}{(x + 3) (x + 9) (5 x + 9)}$\\
VII-14a & $\dfrac{(x + 1) (7 x - 1)}{7 x^{2} - 2 x - 1}$ & $\dfrac{x (42 x^{3} - 31 x^{2} + 16 x - 7)}{(x + 1) (7 x - 1) (4 x^{2} - 3 x + 1)}$\\
VII-14b & $\dfrac{1}{2}$ & $\dfrac{2 x (20 x^{3} - 5 x^{2} - 5 x + 1)}{(2 x - 1) (2 x + 1) (5 x^{2} - 1)}$\\
VII-2a & $\dfrac{x + 1}{2 (x + 2)}$ & $\dfrac{x}{x + 2}$\\
VII-2b & $\dfrac{12 x^{2} - 1}{6 (2 x - 1) (2 x + 1)}$ & $- \dfrac{6 x}{(3 x - 1) (3 x + 1)}$\\
VII-34 & $\dfrac{x + 2}{2}$ & $\dfrac{x (x^{3} + 14 x^{2} - 10 x - 28)}{2 (x - 2) (x + 2) (x^{2} - 2)}$\\
IX-6 & $- \dfrac{(2 x + 1) (4 x^{2} - 2 x + 1)}{3 (2 x - 1) (4 x^{2} + 2 x + 1)}$ & see \eqref{eq:qrhoIX}\\
\bottomrule
\end{tabular}
\end{table}

For the line IX-6,
\begin{equation}\label{eq:qrhoIX}
q_\rho=\frac{-2x\,(64x^8+32x^7-116x^6+24x^5+18x^4-36x^3+5x^2+4x-1)}{(2x+1)(x^2-x+1)(4x^2-2x+1)(16x^4+4x^3-3x^2+x+1)} .
\end{equation}
Let $e_i$ be the $i$-th unit row of length $N$, and define rows with entries in $\Q(x)$ by
\begin{equation}\label{eq:Rj}
\Theta_0=e_1,\qquad\Theta_{j+1}=\kappa\,\bigl(\theta\Theta_j+\Theta_jM-q_\rho\,\Theta_j\bigr)\qquad(j=0,1,2).
\end{equation}

\begin{lemma}\label{l:rows}
Let $g=F/\rho\in\Q[[x]]$. Then $\Theta_jY=\rho\,(\kappa\theta)^jg$ for $j=0,1,2,3$. Consequently the rows
\begin{align}
\ell_1'&=G_\ell(X)\,\Theta_3+\tfrac32\,(\theta_XG_\ell)(X)\,\Theta_2+\bigl(\tfrac12\,(\theta_X^2G_\ell)(X)-H_\ell(X)\bigr)\Theta_1-\tfrac12\,(\theta_XH_\ell)(X)\,\Theta_0,\label{eq:l1}\\
\ell_2'&=e_{s+1}-\alpha\,e_1-\beta\,e_1M\label{eq:l2}
\end{align}
satisfy
\begin{equation}\label{eq:lY}
\ell_1'\,Y=\rho\;\cL^{x}(g),\qquad\ell_2'\,Y=J-\alpha\,F-\beta\,\theta F .
\end{equation}
\end{lemma}

\begin{proof}
For $j=0$ the statement is $e_1Y=F=\rho g$. Suppose that $\Theta_jY=\rho\,(\kappa\theta)^jg$. By the product rule and $\theta Y=MY$,
\[
\theta(\Theta_jY)=(\theta\Theta_j)\,Y+\Theta_j\,\theta Y=(\theta\Theta_j+\Theta_jM)\,Y .
\]
On the other hand $\theta\bigl(\rho\,(\kappa\theta)^jg\bigr)=q_\rho\,\rho\,(\kappa\theta)^jg+\rho\,\theta(\kappa\theta)^jg=q_\rho\,\Theta_jY+\kappa^{-1}\rho\,(\kappa\theta)^{j+1}g$. Comparing the two expressions gives $\rho\,(\kappa\theta)^{j+1}g=\kappa\,(\theta\Theta_j+\Theta_jM-q_\rho\Theta_j)\,Y=\Theta_{j+1}Y$. The first formula of \eqref{eq:lY} follows from \eqref{eq:Lx}. For the second one, $e_{s+1}Y$ is the first entry of $Y_1$, which is $J$, and $e_1MY=e_1\theta Y=\theta F$.
\end{proof}

A row with entries in $\Q(x)$ that is not zero has a unique multiple by a rational function, up to sign, whose entries are polynomials with integer coefficients without a common factor of positive degree and without a common integer factor. Let $\ell_1$ and $\ell_2$ be these \emph{primitive} multiples of $\ell_1'$ and $\ell_2'$, so that $\ell_i=f_i\,\ell_i'$ with $f_i\in\Q(x)$, $f_i\ne0$.

\begin{proposition}\label{p:resid}
For each of the seven lines the rows $\ell_1$ and $\ell_2$ have entries of degrees at most $h_1$ and $h_2$, with the numbers $h_1$, $h_2$ of Table~\ref{tab:zero}, and the Taylor coefficients of $\ell_1Y$ and of $\ell_2Y$ of all indices from $0$ to
\[
B_i=N\,h_i+D\,\frac{N(N-1)}2\qquad(i=1,2)
\]
vanish.
\end{proposition}

\begin{proof}
This is a computation in exact arithmetic (Section~\ref{s:code}). The rows are formed from \eqref{eq:Rj}, \eqref{eq:l1} and \eqref{eq:l2} with the explicit matrices $M$. The vectors $y_k$ are computed from \eqref{eq:yrec} and \eqref{eq:inv} for $0\le k\le\max(B_1,B_2)+1$, and the coefficients $\sum_j\ell_i^{(j)}y_{k-j}$ are formed. To keep the numbers integral the computation is done in the variable $x/c$ with the integer $c$ of Table~\ref{tab:zero}: for this choice every division by $(d_0k)^3$ in \eqref{eq:inv} that occurs is exact, which the program verifies at each step.
\end{proof}

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.2}
\caption{The systems and the two rows: rank $N$, degree of $d$, bound $D$ for the degrees of $d$ and $P$, degrees $h_1$ and $h_2$ of the rows $\ell_1$ and $\ell_2$, the bounds $B_i=Nh_i+DN(N-1)/2$ of Lemma~\ref{l:zero}, and the integer $c$ of the proof of Proposition~\ref{p:resid}.}\label{tab:zero}
\begin{tabular}{@{}lcccccccc@{}}\toprule
line & $N$ & $\deg d$ & $D$ & $h_1$ & $h_2$ & $B_1$ & $B_2$ & $c$\\\midrule
VIII-6 & 18 & 11 & 16 & 12 & 6 & 2664 & 2556 & $3^7$\\
VII-14a & 9 & 11 & 16 & 14 & 4 & 702 & 612 & $1$\\
VII-14b & 9 & 18 & 18 & 18 & 5 & 810 & 693 & $1$\\
VII-2a & 9 & 7 & 10 & 11 & 3 & 459 & 387 & $2^3$\\
VII-2b & 9 & 17 & 17 & 18 & 5 & 774 & 657 & $3$\\
VII-34 & 9 & 19 & 21 & 21 & 8 & 945 & 828 & $2$\\
IX-6 & 12 & 41 & 43 & 41 & 23 & 3330 & 3114 & $1$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{t:B}]
By Proposition~\ref{p:system}(c) the hypotheses of Lemma~\ref{l:zero} hold for \eqref{eq:system} with $k=\Q$. By Proposition~\ref{p:resid} the Taylor coefficients of $\ell_2Y$ of indices $0,\dots,B_2$ vanish, so that $\ell_2Y=0$ by Lemma~\ref{l:zero}. Since $\ell_2Y=f_2\cdot(J-\alpha F-\beta\,\theta F)$ in the field $\Q((x))$ by \eqref{eq:lY}, and $f_2\ne0$, this is \eqref{eq:B}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:A}]
In the same way $\ell_1Y=0$, and $\ell_1Y=f_1\,\rho\,\cL^{x}(g)$ with $f_1\rho\ne0$; hence $\cL^{x}(g)=0$ for $g=F/\rho$. Both $g$ and $Z_\ell(X(x))$ are power series in $x$ with constant term $1$ that are annihilated by $\cL^{x}$, the second one by \eqref{eq:LxZ}. It remains to show that such a series is unique. Expanding the powers of $\kappa\theta$,
\[
(\kappa\theta)^2=\kappa^2\theta^2+\kappa\,(\theta\kappa)\,\theta,\qquad(\kappa\theta)^3=\kappa^3\theta^3+3\kappa^2(\theta\kappa)\,\theta^2+\bigl(\kappa\,(\theta\kappa)^2+\kappa^2\,\theta^2\kappa\bigr)\theta,
\]
one obtains $\cL^{x}=a_3\theta^3+a_2\theta^2+a_1\theta+a_0$ with
\begin{align*}
a_3&=G_\ell(X)\,\kappa^3,\qquad a_2=3\,G_\ell(X)\,\kappa^2\,\theta\kappa+\tfrac32\,(\theta_XG_\ell)(X)\,\kappa^2,\\
a_1&=G_\ell(X)\bigl(\kappa\,(\theta\kappa)^2+\kappa^2\,\theta^2\kappa\bigr)+\tfrac32\,(\theta_XG_\ell)(X)\,\kappa\,\theta\kappa+\bigl(\tfrac12\,(\theta_X^2G_\ell)(X)-H_\ell(X)\bigr)\kappa,\\
a_0&=-\tfrac12\,(\theta_XH_\ell)(X) .
\end{align*}
These are rational functions of $x$ that are regular at $0$. At $x=0$ one has $X=0$, hence $G_\ell(X)=1$, and the polynomials $\theta_XG_\ell$, $\theta_X^2G_\ell$, $H_\ell$ and $\theta_XH_\ell$ vanish at $X=0$; moreover $\theta\kappa$ and $\theta^2\kappa$ vanish at $x=0$. Therefore $a_3(0)=\kappa(0)^3=v^{-3}$ and $a_2(0)=a_1(0)=a_0(0)=0$. Write $a_i=\sum_{k\ge0}a_{i,k}x^k$ and $p_k(t)=\sum_{i=0}^3a_{i,k}t^i$, so that $p_0(t)=v^{-3}t^3$. For a series $\sum_mc_mx^m$ the coefficient of $x^m$ in $\cL^{x}\sum_mc_mx^m$ is $\sum_{k=0}^mp_k(m-k)\,c_{m-k}$, and its vanishing reads
\[
\frac{m^3}{v^3}\,c_m=-\sum_{k=1}^{m}p_k(m-k)\,c_{m-k}\qquad(m\ge1).
\]
Thus a solution in $\Q[[x]]$ is determined by $c_0$, and $g=Z_\ell(X(x))$, which is \eqref{eq:A}.
\end{proof}

\section{Convergence on the segments}\label{s:conv}
Theorem~\ref{t:C} needs the functions at real points. For a line \eqref{eq:an} and a complex number $x$ at which $r$, $b_j$ and $c_j$ are finite, put
\begin{equation}\label{eq:growth}
\varkappa(x)=4^{e}\,|r(x)|\,\prod_j\mu\bigl(b_j(x),c_j(x)\bigr)^{m_j},
\end{equation}
with the function $\mu$ of Lemma~\ref{l:T}.

\begin{lemma}\label{l:conv}
Let $\mathcal S$ be the closed real segment between $0$ and a real number $x_0$. Suppose that $r$, $b_j$ and $c_j$ have no pole on $\mathcal S$ and that $\varkappa<1$ on $\mathcal S$. Then there is a connected open neighbourhood $U$ of $\mathcal S$ in the complex plane on which the series $F=\sum_na_n$ and $J=\sum_nn\,a_n$ converge absolutely and uniformly. Their sums are analytic on $U$, the series $\sum_n\theta a_n$ converges to $\theta F$ uniformly on compact subsets of $U$, and the Taylor series of the sums at $x=0$ are the power series $F$ and $J$ of \eqref{eq:FJ}.
\end{lemma}

\begin{proof}
By Lemma~\ref{l:T}(i) and $\binom{2n}n\le4^n$ one has $|a_n(x)|\le\varkappa(x)^n$ wherever $\varkappa$ is defined. The function $\varkappa$ is continuous on the complement of the poles of $r$, $b_j$, $c_j$, because $\mu$ is continuous. Since $\mathcal S$ is compact and $\varkappa<1$ on it, there are a number $\vartheta<1$ and a connected open neighbourhood $U$ of $\mathcal S$ that contains no pole of $r$, $b_j$, $c_j$ and on which $\varkappa\le\vartheta$. On $U$ the terms are analytic and bounded by $\vartheta^n$ and $n\vartheta^n$; by the theorem of Weierstrass on uniformly convergent series of analytic functions the sums are analytic, and the series may be differentiated term by term, with uniform convergence on compact subsets. In a disc around $0$ contained in $U$ the $k$-th Taylor coefficient of the sum is the sum of the $k$-th Taylor coefficients of the terms; since $a_n$ vanishes at $0$ to order at least $n$, only the terms with $n\le k$ contribute, and the result is the coefficient of $x^k$ of the power series \eqref{eq:FJ}.
\end{proof}

\begin{proposition}\label{p:segments}
Let $x_0$ be one of the sixteen points of Table~\ref{tab:sources}, on its line, and let $\mathcal S$ be the closed segment between $0$ and $x_0$. Then:
\begin{enumerate}
\item[\textup{(a)}] the functions $r$, $b_j$, $c_j$, $\alpha$, $\beta$, $\kappa$, $q_\rho$, $X$ and $\rho^2$ have no pole on $\mathcal S$, and $\rho^2$ has no zero on $\mathcal S$;
\item[\textup{(b)}] $\varkappa\le\vartheta$ on $\mathcal S$, where $\vartheta<1$ is the number in the last column of Table~\ref{tab:sources};
\item[\textup{(c)}] the derivative of $X$ has no zero in the interior of $\mathcal S$, and $X(x_0)$ is the number $X_0$ of Table~\ref{tab:sources}.
\end{enumerate}
\end{proposition}

\begin{proof}
These statements are verified by computation (Section~\ref{s:code}). For (a) the real zeros of the denominators, and of the numerator of $\rho^2$, in the segment are counted with Sturm sequences; the count is $0$ in each case. For (b) the segment is divided into $400$ intervals and $\varkappa$ is evaluated on each of them in interval arithmetic, with the formulas \eqref{eq:mu} for $\mu$; when the interval of values of $c_j$ contains numbers of both signs, the bound $\mu(b,c)\le|b|+2\sqrt{|c|}$, valid for all real $b$ and $c$, is used. For (c) the zeros of the numerator of $\dd X/\dd x$ are counted in the same way, and $X(x_0)=X_0$ is an identity between rational numbers, or between elements of $\Q(\sqrt{65})$, $\Q(\sqrt3)$ and $\Q(\sqrt{21})$ for the points $t_1$, $x_{14}$ and $x_{15}$. For these three points the segment used in (a), (b) and (c) ends at a rational number slightly beyond the point.
\end{proof}

\begin{corollary}\label{c:analytic}
Let $x_0$ and $\mathcal S$ be as in Proposition~\ref{p:segments}, and let $(\ell,N)$ be the row of Table~\ref{tab:D} assigned to $x_0$ in Table~\ref{tab:sources}. The series $F$ and $J$ converge absolutely at every point of $\mathcal S$, and their sums are analytic on a neighbourhood of $\mathcal S$. The power series $\rho$ is the Taylor series of an analytic function on a neighbourhood of $\mathcal S$, which is positive on $\mathcal S$. The function $X$ maps $\mathcal S$ monotonically onto the segment between $0$ and $X_0$, and on $\mathcal S$
\begin{equation}\label{eq:ABan}
F=\rho\cdot Z_\ell(X),\qquad J=\alpha\,F+\beta\,\theta F,
\end{equation}
where $Z_\ell$ is the analytic continuation of Theorem~\ref{t:D} along the segment from $0$ to $X_0$.
\end{corollary}

\begin{proof}
By Proposition~\ref{p:segments}(a),(b) the hypotheses of Lemma~\ref{l:conv} hold; let $U$ be the neighbourhood of that lemma. After shrinking $U$ we may assume that it is simply connected and contains no pole of $\alpha$, $\beta$, $X$, $\rho^2$ and no zero of $\rho^2$. Then $\rho^2$ has a unique analytic square root on $U$ with value $1$ at $0$; its Taylor series at $0$ is the power series $\rho$, and it is real and without zeros on $\mathcal S$, hence positive there. The function $J-\alpha F-\beta\,\theta F$ is analytic on $U$, and its Taylor series at $0$ vanishes by Lemma~\ref{l:conv} and Theorem~\ref{t:B}; since $U$ is connected, the function vanishes on $U$. By Proposition~\ref{p:segments}(c) the continuous function $X$ is strictly monotone on $\mathcal S$ and takes the values $0$ and $X_0$ at its ends, so that it maps $\mathcal S$ onto the segment between $0$ and $X_0$. By Theorem~\ref{t:D} the function $Z_\ell$ is analytic on a neighbourhood of this segment; after shrinking $U$ once more, $Z_\ell(X(x))$ is analytic on $U$. Near $x=0$ it is the sum of the power series $Z_\ell(X(x))$, because $Z_\ell$ converges near $X=0$. Thus $F-\rho\,Z_\ell(X)$ is analytic on $U$ and its Taylor series at $0$ vanishes by Theorem~\ref{t:A}; hence it vanishes on $U$.
\end{proof}

\section{The classical evaluations}\label{s:classical}
The proof of Theorem~\ref{t:D} uses the standard facts \textup{(M1)}--\textup{(M6)} below, exact polynomial and power series computations, and interval arithmetic (Section~\ref{s:code}). References to earlier tables serve only for comparison.

\subsection{Standard facts}\label{ss:facts}
Let $\HH$ be the upper half-plane, $\HH^*=\HH\cup\Q\cup\{\infty\}$, $q=e^{2\pi\ii\tau}$ and $\eta_\delta(\tau)=\eta(\delta\tau)$. A matrix $\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)$ with real entries and positive determinant acts on $\HH$ by $\tau\mapsto(a\tau+b)/(c\tau+d)$; a matrix and its multiples by nonzero numbers give the same transformation. The group $\Gamma_0(M)$ consists of the matrices in $SL_2(\Z)$ with $c\equiv0\pmod M$.
\begin{itemize}
\item[\textup{(M1)}] The function $\eta(\tau)=q^{1/24}\prod_{n\ge1}(1-q^n)$ is holomorphic and without zeros on $\HH$, and satisfies $\eta(\tau+1)=e^{\pi\ii/12}\eta(\tau)$ and $\eta(-1/\tau)=(\tau/\ii)^{1/2}\eta(\tau)$, with the branch of the square root that is positive for $\tau\in\ii\,\R_{>0}$ \cite[Theorem~3.1]{Ap}. Consequently, for every $\gamma=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)\in SL_2(\Z)$ and every holomorphic branch of $(c\tau+d)^{1/2}$ on $\HH$ there is a constant $\varepsilon\ne0$ with $\eta(\gamma\tau)=\varepsilon\,(c\tau+d)^{1/2}\,\eta(\tau)$ \cite[Theorem~3.4]{Ap}.
\item[\textup{(M2)}] (Newman) Let $g=\prod_{\delta\mid M}\eta_\delta^{\,r_\delta}$ with integers $r_\delta$ such that $\sum_\delta r_\delta=0$, $\sum_\delta\delta\,r_\delta\equiv0$ and $\sum_\delta(M/\delta)\,r_\delta\equiv0\pmod{24}$, and such that $\prod_\delta\delta^{r_\delta}$ is the square of a rational number. Then $g(\gamma\tau)=g(\tau)$ for all $\gamma\in\Gamma_0(M)$ \cite[Theorem~1.64]{Ono}.
\item[\textup{(M3)}] Let $\Gamma$ be a group of transformations of $\HH$ that contains the group of transformations of some $\Gamma_0(M)$ as a subgroup of finite index. Then $\Gamma\backslash\HH^*$ is a compact Riemann surface. At the image of a point $P\in\HH$ whose stabiliser in $\Gamma$ has order $e$ a local coordinate is $\bigl((\tau-P)/(\tau-\overline P)\bigr)^e$, and at a cusp whose stabiliser is conjugate to the group generated by $\tau\mapsto\tau+h$ a local coordinate is the corresponding conjugate of $e^{2\pi\ii\tau/h}$ \cite[Sections~1.3--1.5]{Sh}. On a compact Riemann surface a holomorphic function is constant; a nonconstant meromorphic function $f$ has as many zeros as poles, counted with multiplicities, and this number is its degree $\deg f$; a function of degree $1$ is an isomorphism onto $\PP^1$; and $\deg(f\circ\pi)=\deg f\cdot\deg\pi$ for a nonconstant holomorphic map $\pi$ between compact Riemann surfaces \cite[Chapter~II, Section~4]{Mi}. If $\Gamma'\subset\Gamma$ is a subgroup of finite index, the natural map $\Gamma'\backslash\HH^*\to\Gamma\backslash\HH^*$ has degree $[\Gamma:\Gamma']$.
\item[\textup{(M4)}] The group of transformations of $\Gamma_0(M)$ has index $\psi(M)=M\prod_{p\mid M}(1+\frac1p)$ in that of $SL_2(\Z)$ \cite[Section~1.6]{Sh}.
\item[\textup{(M5)}] (Area formula) Let $\Gamma$ be as in \textup{(M3)}. If $\Gamma\backslash\HH^*$ has genus $\sg$ and $m$ cusps, and if $e_1,\dots,e_r$ are the orders of the stabilisers of the elliptic points of $\Gamma\backslash\HH$, then
\[
\frac1{2\pi}\int_{\Gamma\backslash\HH}\frac{\dd x\,\dd y}{y^2}=2\sg-2+m+\sum_{i=1}^r\Bigl(1-\frac1{e_i}\Bigr)
\]
\cite[Theorem~2.20]{Sh}. For $SL_2(\Z)$ the left side is $\frac16$, and for a subgroup of index $n$ it is multiplied by $n$.
\item[\textup{(M6)}] Let $\cL$ be a linear differential operator in $X$ with polynomial coefficients and leading coefficient $X^3G(X)$, $G(0)\ne0$, for which $X=0$ is a regular singular point. A formal power series solution of $\cL y=0$ converges in the largest disc around $0$ that contains no zero of $G$ \cite[Chapter~XVI]{Ince}.
\end{itemize}
The operator $\cL_\ell$ of \eqref{eq:LZ} is of the kind considered in \textup{(M6)}: written with $\dd/\dd X$ its coefficients are polynomials, the leading one is $X^3G_\ell(X)$, and $X=0$ is a regular singular point because the coefficient of $\theta_X^3$ does not vanish at $0$. Hence $Z_\ell$ converges for $|X|<R_\ell$, with the numbers \eqref{eq:radii}.

\subsection{The involutions of Atkin and Lehner}\label{ss:AL}
The groups $\Gamma_0(\ell)^+$ and their action on eta quotients are described in this subsection. The statements of the first lemma are due to Atkin and Lehner \cite{AL}; the proofs are short and are included.

\begin{lemma}\label{l:AL}
Let $\ell$ be a squarefree positive integer. For a positive divisor $e$ of $\ell$ let $\mathcal W_e$ be the set of matrices
\[
W=\begin{pmatrix}ea&b\\\ell c&ed\end{pmatrix}\qquad\text{with }a,b,c,d\in\Z\text{ and }\det W=e .
\]
\begin{enumerate}
\item[\textup{(a)}] $\mathcal W_e$ is not empty, $\mathcal W_1=\Gamma_0(\ell)$, and $\gamma W\in\mathcal W_e$, $W\gamma\in\mathcal W_e$ for $\gamma\in\Gamma_0(\ell)$ and $W\in\mathcal W_e$.
\item[\textup{(b)}] If $W,W'\in\mathcal W_e$, then $eW^{-1}\in\mathcal W_e$, $W'W^{-1}\in\Gamma_0(\ell)$ and $W^{-1}W'\in\Gamma_0(\ell)$. Hence $\mathcal W_e=\Gamma_0(\ell)\,W=W\,\Gamma_0(\ell)$.
\item[\textup{(c)}] If $W\in\mathcal W_e$ and $W'\in\mathcal W_{e'}$, and if $g=\gcd(e,e')$ and $e''=ee'/g^2$, then $g^{-1}WW'\in\mathcal W_{e''}$.
\item[\textup{(d)}] The transformations of $\HH$ given by the matrices of all $\mathcal W_e$, $e\mid\ell$, form a group $\Gamma_0(\ell)^+$. It contains the group of transformations of $\Gamma_0(\ell)$ as a normal subgroup of index $2^{\omega(\ell)}$, where $\omega(\ell)$ is the number of prime divisors of $\ell$, and the cosets are the sets $\mathcal W_e$.
\end{enumerate}
\end{lemma}

\begin{proof}
The condition $\det W=e$ reads $e\,ad-(\ell/e)\,bc=1$.

(a) Since $\ell$ is squarefree, $e$ and $\ell/e$ are coprime, and there are integers $d,b$ with $ed-(\ell/e)b=1$; with $a=c=1$ they give an element of $\mathcal W_e$. For $e=1$ the definition is that of $\Gamma_0(\ell)$. Let $\gamma=\bigl(\begin{smallmatrix}p&q\\\ell r&s\end{smallmatrix}\bigr)\in\Gamma_0(\ell)$. Then
\[
\gamma W=\begin{pmatrix}pea+q\ell c&pb+qed\\\ell rea+s\ell c&\ell rb+sed\end{pmatrix},\qquad W\gamma=\begin{pmatrix}eap+b\ell r&eaq+bs\\\ell cp+ed\ell r&\ell cq+eds\end{pmatrix} .
\]
In both matrices the two diagonal entries are divisible by $e$, because $e\mid\ell$, the lower left entry is divisible by $\ell$, and the determinant is $e$.

(b) The matrix $eW^{-1}=\bigl(\begin{smallmatrix}ed&-b\\-\ell c&ea\end{smallmatrix}\bigr)$ has determinant $e$ and lies in $\mathcal W_e$. Let $W'=\bigl(\begin{smallmatrix}ea'&b'\\\ell c'&ed'\end{smallmatrix}\bigr)$. Then
\begin{gather*}
W'\cdot eW^{-1}=e\begin{pmatrix}ea'd-\frac\ell e\,b'c&ab'-a'b\\[2pt]\ell\,(c'd-cd')&ead'-\frac\ell e\,bc'\end{pmatrix},\\
eW^{-1}\cdot W'=e\begin{pmatrix}ea'd-\frac\ell e\,bc'&db'-bd'\\[2pt]\ell\,(ac'-ca')&ead'-\frac\ell e\,b'c\end{pmatrix} .
\end{gather*}
The matrices on the right have integer entries, their lower left entries are divisible by $\ell$, and their determinants are $\det(W')\det(eW^{-1})/e^2=1$; thus $W'W^{-1}$ and $W^{-1}W'$ lie in $\Gamma_0(\ell)$. Together with (a) this gives $\mathcal W_e=\Gamma_0(\ell)W=W\Gamma_0(\ell)$.

(c) One has
\[
WW'=\begin{pmatrix}ee'aa'+\ell bc'&eab'+e'bd'\\\ell\,(e'ca'+edc')&\ell cb'+ee'dd'\end{pmatrix} .
\]
The integer $g$ divides $e$, $e'$ and $\ell$, so that $g^{-1}WW'$ has integer entries and its lower left entry is $\ell\,(e'ca'+edc')/g$, a multiple of $\ell$. The numbers $e/g$, $e'/g$ and $g$ are pairwise coprime divisors of the squarefree number $\ell$; hence $e''g=(e/g)(e'/g)\,g$ divides $\ell$. Since $ee'/g=e''g$ and $\ell/g$ are multiples of $e''$, so are the diagonal entries $(ee'aa'+\ell bc')/g$ and $(\ell cb'+ee'dd')/g$. The determinant is $ee'/g^2=e''$.

(d) By (c) the set of these transformations is closed under composition, and by (b) under inverses, because $W^{-1}$ is a multiple of $eW^{-1}\in\mathcal W_e$. By (a) and (b), $W\gamma W^{-1}\in\Gamma_0(\ell)$ for $\gamma\in\Gamma_0(\ell)$ and $W\in\mathcal W_e$, so that the subgroup is normal, and each $\mathcal W_e$ is one coset. If matrices $W\in\mathcal W_e$ and $W'\in\mathcal W_{e'}$ give the same transformation, then $W'=\lambda W$ with a rational number $\lambda$, hence $e'=\lambda^2e$; as $e$ and $e'$ are squarefree, $e=e'$. The number of divisors of $\ell$ is $2^{\omega(\ell)}$.
\end{proof}

\begin{lemma}\label{l:cusp}
Let $\ell$ be squarefree. For a point $a/c$ of $\Q\cup\{\infty\}$, written in lowest terms with $\infty=1/0$, put $\delta(a/c)=\gcd(c,\ell)$.
\begin{enumerate}
\item[\textup{(a)}] $\delta(\gamma\xi)=\delta(\xi)$ for $\gamma\in\Gamma_0(\ell)$, and every $\xi$ is equivalent under $\Gamma_0(\ell)$ to $1/\delta(\xi)$.
\item[\textup{(b)}] $\delta(W\infty)=\ell/e$ for $W\in\mathcal W_e$. Consequently $\Gamma_0(\ell)^+$ acts transitively on $\Q\cup\{\infty\}$.
\item[\textup{(c)}] The stabiliser of $\infty$ in $\Gamma_0(\ell)^+$ is generated by $\tau\mapsto\tau+1$.
\end{enumerate}
Thus $\Gamma_0(\ell)^+\backslash\HH^*$ has exactly one cusp, and $q$ is a local coordinate at it.
\end{lemma}

\begin{proof}
(a) Let $\gamma=\bigl(\begin{smallmatrix}p&q\\\ell r&s\end{smallmatrix}\bigr)\in\Gamma_0(\ell)$ and $\xi=a/c$. Then $\gamma\xi=(pa+qc)/(\ell ra+sc)$, and this fraction is in lowest terms because $\gamma$ is invertible over $\Z$. Since $ps-\ell qr=1$, the number $s$ is prime to $\ell$, and $\gcd(\ell ra+sc,\ell)=\gcd(sc,\ell)=\gcd(c,\ell)$. For the second statement let $\delta=\gcd(c,\ell)$. Since $\gcd(a,c)=1$ there are integers $s_0,q_0$ with $as_0-q_0c=1$, and for every integer $t$ the numbers $s=s_0+tc$, $q'=q_0+ta$ satisfy $as-q'c=1$. A prime that divides $c$ and $\ell/\delta$ divides $\delta$ and $\ell/\delta$, which is impossible for squarefree $\ell$; hence $c$ is prime to $\ell/\delta$, and $t$ can be chosen with $s_0+tc\equiv c/\delta\pmod{\ell/\delta}$, that is, $s\delta\equiv c\pmod\ell$. The matrix $\gamma=\bigl(\begin{smallmatrix}a-q'\delta&q'\\c-s\delta&s\end{smallmatrix}\bigr)$ has determinant $(a-q'\delta)s-q'(c-s\delta)=as-q'c=1$, its lower left entry is divisible by $\ell$, and $\gamma(1/\delta)=(a-q'\delta+q'\delta)/(c-s\delta+s\delta)=a/c$.

(b) For $W=\bigl(\begin{smallmatrix}ea&b\\\ell c&ed\end{smallmatrix}\bigr)$ one has $W\infty=ea/(\ell c)=a/\bigl((\ell/e)\,c\bigr)$. The relation $e\,ad-(\ell/e)\,bc=1$ shows that $a$ is prime to $(\ell/e)c$ and that $c$ is prime to $e$; hence the fraction is in lowest terms and $\gcd\bigl((\ell/e)c,\ell\bigr)=(\ell/e)\gcd(c,e)=\ell/e$. Let $\xi\in\Q\cup\{\infty\}$ and $e=\ell/\delta(\xi)$, and choose $W\in\mathcal W_e$. By (a) both $\xi$ and $W\infty$ are equivalent to $1/\delta(\xi)$ under $\Gamma_0(\ell)$, so that $\xi$ lies in the orbit of $\infty$ under $\Gamma_0(\ell)^+$.

(c) If $W\in\mathcal W_e$ fixes $\infty$, then $c=0$ and $e\,ad=1$, so that $e=1$ and $W=\pm\bigl(\begin{smallmatrix}1&b\\0&1\end{smallmatrix}\bigr)$.

The last statement follows from (b), (c) and \textup{(M3)}.
\end{proof}

\begin{lemma}\label{l:etaAL}
Let $\ell$ be squarefree, $e\mid\ell$ and $W=\bigl(\begin{smallmatrix}ea&b\\\ell c&ed\end{smallmatrix}\bigr)\in\mathcal W_e$. For $\delta\mid\ell$ put $\delta_1=\gcd(\delta,e)$, $\delta_2=\delta/\delta_1$ and $\delta^*=(e/\delta_1)\,\delta_2$. Then $\delta\mapsto\delta^*$ is an involution of the set of divisors of $\ell$, and for a fixed holomorphic branch of $(\ell c\tau+ed)^{1/2}$ on $\HH$ there are constants $\varepsilon_\delta\ne0$ with
\begin{equation}\label{eq:etaW}
\eta(\delta\cdot W\tau)=\varepsilon_\delta\,(\ell c\tau+ed)^{1/2}\,\eta(\delta^*\tau)\qquad(\tau\in\HH).
\end{equation}
Consequently, if $g=\prod_{\delta\mid\ell}\eta_\delta^{\,r_\delta}$ with $\sum_\delta r_\delta=0$, there is a constant $c_W\ne0$ with
\begin{equation}\label{eq:gW}
g\circ W=c_W\prod_{\delta\mid\ell}\eta_{\delta^*}^{\,r_\delta} .
\end{equation}
\end{lemma}

\begin{proof}
The divisor $\delta^*$ has $\gcd(\delta^*,e)=e/\delta_1$ and $\delta^*/\gcd(\delta^*,e)=\delta_2$, so that $(\delta^*)^*=\delta_1\delta_2=\delta$. Let
\[
\gamma_\delta=\begin{pmatrix}\delta_1a&\delta_2b\\[2pt]\dfrac{\ell}{e\,\delta_2}\,c&\dfrac e{\delta_1}\,d\end{pmatrix} .
\]
Its entries are integers, because $\delta_1\mid e$ and $\delta_2\mid\ell/e$, and $\det\gamma_\delta=e\,ad-(\ell/e)\,bc=1$. Moreover
\[
\gamma_\delta(\delta^*\tau)=\frac{\delta_1a\cdot\frac e{\delta_1}\delta_2\,\tau+\delta_2b}{\frac{\ell}{e\delta_2}\,c\cdot\frac e{\delta_1}\delta_2\,\tau+\frac e{\delta_1}\,d}=\frac{\delta_2\,(ea\tau+b)}{\delta_1^{-1}(\ell c\tau+ed)}=\delta\cdot W\tau ,
\]
and the denominator of $\gamma_\delta$ at the point $\delta^*\tau$ is $\delta_1^{-1}(\ell c\tau+ed)$. By \textup{(M1)}, applied to $\gamma_\delta$ at the point $\delta^*\tau$ with the branch $\delta_1^{-1/2}(\ell c\tau+ed)^{1/2}$, one obtains \eqref{eq:etaW}. In the product $\prod_\delta\eta(\delta W\tau)^{r_\delta}$ the factor $\bigl((\ell c\tau+ed)^{1/2}\bigr)^{\sum r_\delta}$ is $1$, which gives \eqref{eq:gW} with $c_W=\prod_\delta\varepsilon_\delta^{\,r_\delta}$.
\end{proof}

\begin{lemma}\label{l:const}
Let $\ell$ be squarefree and $g=\prod_{\delta\mid\ell}\eta_\delta^{\,r_\delta}$ with $\sum_\delta r_\delta=0$.
\begin{enumerate}
\item[\textup{(a)}] For $W_\ell\colon\tau\mapsto-1/(\ell\tau)$, the transformation of the matrix $\bigl(\begin{smallmatrix}0&-1\\\ell&0\end{smallmatrix}\bigr)\in\mathcal W_\ell$, one has
\[
g\circ W_\ell=\prod_{\delta\mid\ell}\Bigl(\frac\ell\delta\Bigr)^{r_\delta/2}\cdot\prod_{\delta\mid\ell}\eta_{\ell/\delta}^{\,r_\delta} .
\]
\item[\textup{(b)}] Let $W\in\mathcal W_e$. If $r_{\delta^*}=r_\delta$ for all $\delta\mid\ell$ and if $W$ has a fixed point in $\HH$, then $g\circ W=g$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \textup{(M1)} with $z=(\ell/\delta)\tau$,
\[
\eta(\delta\cdot W_\ell\tau)=\eta(-1/z)=(z/\ii)^{1/2}\,\eta(z)=(\ell/\delta)^{1/2}\,(\tau/\ii)^{1/2}\,\eta_{\ell/\delta}(\tau),
\]
and $\bigl((\tau/\ii)^{1/2}\bigr)^{\sum r_\delta}=1$.

(b) By \eqref{eq:gW} and the hypothesis, $g\circ W=c_W\prod_\delta\eta_{\delta^*}^{\,r_{\delta^*}}=c_W\,g$, because $\delta\mapsto\delta^*$ is a bijection. At the fixed point $\tau_0$ this gives $g(\tau_0)=c_W\,g(\tau_0)$, and $g(\tau_0)$ is neither $0$ nor $\infty$ by \textup{(M1)}; hence $c_W=1$.
\end{proof}

\subsection{The four Hauptmoduls}\label{ss:haupt}
We use the Hauptmoduls $X_\ell$ of Campbell, Cooper and Ye \cite[Table~2]{CCY}, with $X_\ell=q+O(q^2)$. Our expressions at levels $6$ and $34$ differ in form from those in that table. We construct all four functions from the five eta quotients in Table~\ref{tab:eta} and compare the normalisations at the end of Section~\ref{ss:schwarz}.

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.3}
\caption{The eta quotients. The three middle columns are the quantities of \textup{(M2)}; the last column is the beginning of the expansion in $q$, which has integer coefficients.}\label{tab:eta}
\begin{tabular}{@{}llcccl@{}}\toprule
$\ell$ & function & $\sum\delta\,r_\delta$ & $\sum\frac\ell\delta\,r_\delta$ & $\prod\delta^{r_\delta}$ & expansion\\\midrule
$2$ & $w=(\eta_2/\eta_1)^{24}$ & $24$ & $-24$ & $2^{24}$ & $q\,(1+24q+\cdots)$\\
$6$ & $a=\bigl(\eta_1\eta_2/(\eta_3\eta_6)\bigr)^4$ & $-24$ & $24$ & $9^{-4}$ & $q^{-1}(1-4q-\cdots)$\\
$14$ & $h=\bigl(\eta_2\eta_{14}/(\eta_1\eta_7)\bigr)^3$ & $24$ & $-24$ & $4^{3}$ & $q\,(1+3q+\cdots)$\\
$34$ & $f=\eta_1\eta_2/(\eta_{17}\eta_{34})$ & $-48$ & $48$ & $17^{-2}$ & $q^{-2}(1-q-\cdots)$\\
$34$ & $k=\bigl(\eta_1\eta_{17}/(\eta_2\eta_{34})\bigr)^4$ & $-72$ & $72$ & $4^{-4}$ & $q^{-3}(1-4q+\cdots)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{p:haupt}
With the functions of Table~\ref{tab:eta} let $F_1=f+17f^{-1}$, $K_3=k+16k^{-1}$ and
\begin{equation}\label{eq:Aell}
\begin{gathered}A_2=w^{-1}+128+4096\,w,\qquad A_6=a+81\,a^{-1}+14,\\ A_{14}=h^{-1}+9+8\,h,\qquad A_{34}=\frac{K_3+5F_1+18}{F_1+2}.\end{gathered}
\end{equation}
For $\ell\in\{2,6,14,34\}$:
\begin{enumerate}
\item[\textup{(i)}] $A_\ell$ is invariant under $\Gamma_0(\ell)^+$;
\item[\textup{(ii)}] $A_\ell$ is holomorphic on $\HH$;
\item[\textup{(iii)}] $qA_\ell\in1+q\,\Z[[q]]$;
\item[\textup{(iv)}] $A_\ell$ induces an isomorphism of $\Gamma_0(\ell)^+\backslash\HH^*$ onto $\PP^1$, and $A_\ell$ has degree $2^{\omega(\ell)}$ as a function on $\Gamma_0(\ell)\backslash\HH^*$.
\end{enumerate}
The functions $X_\ell=1/A_\ell$ have the expansions
\begin{equation}\label{eq:Xq}
\begin{gathered}X_2=q-104q^2+6444q^3-\cdots,\qquad X_6=q-10q^2+21q^3+\cdots,\\ X_{14}=q-6q^2+25q^3-\cdots,\qquad X_{34}=q-2q^2+q^3+2q^4-\cdots.\end{gathered}
\end{equation}
\end{proposition}

\begin{proof}
\emph{Invariance under $\Gamma_0(\ell)$.} The exponents of the five functions have sum $0$, and the three middle columns of Table~\ref{tab:eta} show that the conditions of \textup{(M2)} hold; for instance, for $h$ one has $\sum\delta r_\delta=-3+6-21+42$, $\sum(14/\delta)r_\delta=-42+21-6+3$ and $\prod\delta^{r_\delta}=(2\cdot14/7)^3=8^2$. Hence the five functions are invariant under $\Gamma_0(\ell)$, and by \textup{(M1)} they are holomorphic and without zeros on $\HH$.

\emph{Involutions.} By Lemma~\ref{l:const}(a),
\begin{equation}\label{eq:fricke}
w\circ W_2=\frac1{4096\,w},\qquad a\circ W_6=\frac{81}a,\qquad h\circ W_{14}=\frac1{8h},\qquad f\circ W_{34}=\frac{17}f,\qquad k\circ W_{34}=\frac{16}k .
\end{equation}
Indeed the constants are $2^{-12}$; $6^2\cdot3^2\cdot2^{-2}=81$; $7^{3/2}\cdot14^{-3/2}\cdot2^{-3/2}=\frac18$; $34^{1/2}\cdot17^{1/2}\cdot2^{-1/2}=17$; and $34^2\cdot2^2\cdot17^{-2}=16$; and the products of eta functions are $w^{-1}$, $a^{-1}$, $h^{-1}$, $f^{-1}$ and $k^{-1}$, because $\delta\mapsto\ell/\delta$ exchanges the divisors in the numerator with those in the denominator. Next, Lemma~\ref{l:const}(b) is applied to the following matrices $W\in\mathcal W_e$, with their fixed points $\tau_0$ and the involutions $\delta\mapsto\delta^*$ of Lemma~\ref{l:etaAL}:
\begin{equation}\label{eq:fixedW}
\begin{array}{lllll}
\ell=6,&e=2:&W=\bigl(\begin{smallmatrix}2&-1\\6&-2\end{smallmatrix}\bigr),&\tau_0=\frac{2+\ii\sqrt2}6,&1\leftrightarrow2,\ 3\leftrightarrow6;\\[3pt]
\ell=14,&e=7:&W=\bigl(\begin{smallmatrix}7&-4\\14&-7\end{smallmatrix}\bigr),&\tau_0=\frac{7+\ii\sqrt7}{14},&1\leftrightarrow7,\ 2\leftrightarrow14;\\[3pt]
\ell=34,&e=2:&W=\bigl(\begin{smallmatrix}10&-3\\34&-10\end{smallmatrix}\bigr),&\tau_0=\frac{10+\ii\sqrt2}{34},&1\leftrightarrow2,\ 17\leftrightarrow34;\\[3pt]
\ell=34,&e=17:&W=\bigl(\begin{smallmatrix}17&-9\\34&-17\end{smallmatrix}\bigr),&\tau_0=\frac{17+\ii\sqrt{17}}{34},&1\leftrightarrow17,\ 2\leftrightarrow34.
\end{array}
\end{equation}
The determinants are $-4+6=2$, $-49+56=7$, $-100+102=2$ and $-289+306=17$, and the fixed points are the roots in $\HH$ of $6\tau^2-4\tau+1$, $7\tau^2-7\tau+2$, $34\tau^2-20\tau+3$ and $34\tau^2-34\tau+9$. In the first case the exponents of $a$ satisfy $r_1=r_2$ and $r_3=r_6$; in the second those of $h$ satisfy $r_1=r_7$ and $r_2=r_{14}$; in the third those of $f$ satisfy $r_1=r_2$ and $r_{17}=r_{34}$; in the fourth those of $k$ satisfy $r_1=r_{17}$ and $r_2=r_{34}$. Hence
\begin{equation}\label{eq:invW}
\begin{gathered}a\circ W=a\ \ (W\in\mathcal W_2,\ \ell=6),\qquad h\circ W=h\ \ (W\in\mathcal W_7,\ \ell=14),\\ f\circ W=f\ \ (W\in\mathcal W_2,\ \ell=34),\qquad k\circ W=k\ \ (W\in\mathcal W_{17},\ \ell=34),\end{gathered}
\end{equation}
first for the matrices \eqref{eq:fixedW} and then for all elements of their cosets, by Lemma~\ref{l:AL}(b) and the invariance under $\Gamma_0(\ell)$. At level $34$ two relations are missing. By Lemma~\ref{l:AL}(c), the composition of $W_{34}$ with an element of $\mathcal W_2$ is the transformation of an element of $\mathcal W_{17}$, and its composition with an element of $\mathcal W_{17}$ is the transformation of an element of $\mathcal W_2$. With \eqref{eq:fricke} and \eqref{eq:invW} this gives, for $W'\in\mathcal W_{17}$ and $W''\in\mathcal W_2$ suitably chosen and then for all elements of these cosets,
\begin{equation}\label{eq:missing}
f\circ W'=(f\circ W_{34})\circ W=\frac{17}{f\circ W}=\frac{17}f,\qquad k\circ W''=(k\circ W_{34})\circ W=\frac{16}{k\circ W}=\frac{16}k ,
\end{equation}
where $W\in\mathcal W_2$ in the first chain and $W\in\mathcal W_{17}$ in the second one.

\emph{Proof of \textup{(i)} for $\ell=2,6,14$ and of the invariance of $F_1$ and $K_3$.} By \eqref{eq:fricke}, $A_2$ is invariant under $W_2$, since $w^{-1}$ and $4096\,w$ are exchanged. The function $A_6$ is invariant under $W_6$, which exchanges $a$ and $81a^{-1}$, and under $\mathcal W_2$ by \eqref{eq:invW}. The function $A_{14}$ is invariant under $W_{14}$, which exchanges $h^{-1}$ and $8h$, and under $\mathcal W_7$. The function $F_1$ is invariant under $\mathcal W_2$ by \eqref{eq:invW} and under $\mathcal W_{17}$ and $\mathcal W_{34}$, which exchange $f$ and $17f^{-1}$ by \eqref{eq:missing} and \eqref{eq:fricke}; the function $K_3$ is invariant under $\mathcal W_{17}$ and under $\mathcal W_2$ and $\mathcal W_{34}$, which exchange $k$ and $16k^{-1}$. For $\ell=6$ and $\ell=14$ the two cosets used and their product exhaust the three nontrivial cosets of Lemma~\ref{l:AL}(d). Statement (ii) for $\ell=2,6,14$ holds because $w$, $a$, $h$ have neither zeros nor poles in $\HH$, and for the same reason $F_1$ and $K_3$ are holomorphic on $\HH$.

\emph{Expansions.} Since $\eta_\delta=q^{\delta/24}\prod_n(1-q^{\delta n})$, each function of Table~\ref{tab:eta} is $q^{\sum\delta r_\delta/24}$ times a power series with integer coefficients and constant term $1$; the exponents are $1$, $-1$, $1$, $-2$ and $-3$. Therefore $qA_2=q\,w^{-1}+128q+4096\,qw$, $qA_6=qa+81\,q\,a^{-1}+14q$ and $qA_{14}=q\,h^{-1}+9q+8qh$ lie in $1+q\,\Z[[q]]$, and $q^2F_1\in1+q\,\Z[[q]]$, $q^3K_3\in1+q\,\Z[[q]]$. Hence $q^3(K_3+5F_1+18)$ and $q^2(F_1+2)$ lie in $1+q\,\Z[[q]]$, and so does their quotient $qA_{34}$. This is (iii). The first coefficients \eqref{eq:Xq} are obtained by expanding the products; for example $w=q(1+24q+300q^2+\cdots)$ gives $A_2=q^{-1}+104+4372q+\cdots$ and $X_2=q-104q^2+(104^2-4372)q^3-\cdots$.

\emph{Level $34$.} The function
\[
\Pi=(K_3+5F_1+18)^2-5\,(K_3+5F_1+18)(F_1+2)-2\,(F_1+2)^2-F_1\,(F_1+2)^2
\]
is a polynomial in $F_1$ and $K_3$; it is invariant under $\Gamma_0(34)^+$ and holomorphic on $\HH$, and by the expansions its pole at the cusp has order at most $6$ in $q$. The computation (Section~\ref{s:code}) shows that the coefficients of $q^{-6},\dots,q^{0}$ of $\Pi$ vanish. By Lemma~\ref{l:cusp}, $\Pi$ is then a holomorphic function on the compact Riemann surface $\Gamma_0(34)^+\backslash\HH^*$ that vanishes at the cusp; by \textup{(M3)} it is constant, hence $\Pi=0$. Dividing by $(F_1+2)^2$, which is not identically zero,
\begin{equation}\label{eq:A34}
A_{34}^2-5A_{34}-2=F_1 .
\end{equation}
The function $A_{34}$ is meromorphic on $\HH$ and invariant under $\Gamma_0(34)^+$. If it had a pole at a point of $\HH$, the left side of \eqref{eq:A34} would have a pole there, whereas $F_1$ is holomorphic on $\HH$. This proves (i) and (ii) for $\ell=34$.

\emph{Proof of \textup{(iv)}.} By (i), (ii), (iii) and Lemma~\ref{l:cusp}, $A_\ell$ is a meromorphic function on $\Gamma_0(\ell)^+\backslash\HH^*$ whose only pole is a simple pole at the cusp. By \textup{(M3)} it has degree $1$ and is an isomorphism onto $\PP^1$; composed with the natural map from $\Gamma_0(\ell)\backslash\HH^*$, which has degree $2^{\omega(\ell)}$ by Lemma~\ref{l:AL}(d), it has degree $2^{\omega(\ell)}$.
\end{proof}

\subsection{The series \texorpdfstring{$Z_\ell$}{Z} as a modular form}\label{ss:schwarz}
The definition \eqref{eq:EZ} and the identity \eqref{eq:schw} are the specialisations of \cite[Theorem~2.1 and its proof, (2.3)--(2.5)]{CCY} to the four levels considered here. Campbell, Cooper and Ye trace this result to Huber, Schultz and Ye \cite[Theorem~2.2]{HSY}. The associated forms of weight two are listed in \cite[Table~3]{CCY}. We give a direct proof for our eta quotients.

\begin{proposition}\label{p:schwarz}
Let $\ell\in\{2,6,14,34\}$, $X=X_\ell$, $G=G_\ell$, $H=H_\ell$, and let
\begin{equation}\label{eq:EZ}
E=\theta_q\log X=\frac{\theta_qX}{X},\qquad\mathcal Z=\frac{E}{\sqrt{G(X)}},
\end{equation}
power series in $q$ with constant term $1$, the square root being the one with constant term $1$. Then
\begin{equation}\label{eq:schw}
2\,\mathcal Z\,\theta_q^2\mathcal Z-3\,(\theta_q\mathcal Z)^2=H(X)\,\mathcal Z^4 ,
\end{equation}
and $\mathcal Z=\sum_{n\ge0}T_\ell(n)\,X^n$ as power series in $q$.
\end{proposition}

\begin{proof}
Derivatives with respect to $\tau$ are denoted by a prime, so that $\theta_q=\frac1{2\pi\ii}\,\frac{\dd}{\dd\tau}$.

\emph{Step 1: an invariant function.} Let $\phi$ be meromorphic on $\HH$ with $\phi(\gamma\tau)=(c\tau+d)^2\phi(\tau)$ for a matrix $\gamma=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)$ of determinant $1$, and put $j=c\tau+d$, so that $\dd(\gamma\tau)/\dd\tau=j^{-2}$. Differentiating $\phi(\gamma\tau)=j^2\phi(\tau)$ twice gives
\[
\phi'(\gamma\tau)=2c\,j^3\phi+j^4\phi',\qquad\phi''(\gamma\tau)=6c^2j^4\phi+6c\,j^5\phi'+j^6\phi'' ,
\]
with $\phi,\phi',\phi''$ taken at $\tau$ on the right; hence
\[
\bigl(2\phi\phi''-3\phi'^2\bigr)(\gamma\tau)=2j^2\phi\,\bigl(6c^2j^4\phi+6cj^5\phi'+j^6\phi''\bigr)-3\,\bigl(2cj^3\phi+j^4\phi'\bigr)^2=j^8\,\bigl(2\phi\phi''-3\phi'^2\bigr)(\tau).
\]
Every element of $\Gamma_0(\ell)^+$ is given by a matrix $\gamma$ of determinant $1$, a multiple of an element of some $\mathcal W_e$. Since $X\circ\gamma=X$, one has $X'(\gamma\tau)\,j^{-2}=X'(\tau)$, so that $\phi=E=\frac1{2\pi\ii}X'/X$ satisfies the hypothesis, and
\begin{equation}\label{eq:S}
S=\frac{2E\,\theta_q^2E-3\,(\theta_qE)^2}{E^4}
\end{equation}
is invariant under $\Gamma_0(\ell)^+$. It is meromorphic on $\HH$ and has an expansion in $q$; thus it is a meromorphic function on $\Gamma_0(\ell)^+\backslash\HH^*$, which by Proposition~\ref{p:haupt}(iv) is $\PP^1$ with the coordinate $A_\ell=1/X$.

\emph{Step 2: the poles of $S$.} Let $P\in\HH$ and let $e$ be the order of its stabiliser in $\Gamma_0(\ell)^+$. Since $A_\ell$ is holomorphic at $P$ and is a coordinate on the quotient, $A_\ell-A_\ell(P)$ has a simple zero at the image of $P$; by \textup{(M3)} it vanishes at $P$ to order exactly $e$ as a function of $\tau$. If $A_\ell(P)\ne0$, then $X=1/A_\ell$ is holomorphic and nonzero at $P$, and $X-X(P)$ vanishes there to order exactly $e$; hence $E$ vanishes to order exactly $e-1$. For $e=1$ this means $E(P)\ne0$, and $S$ is holomorphic at $P$. For $e\ge2$ write $E=c_0(\tau-P)^{e-1}(1+\cdots)$ with $c_0\ne0$; then
\begin{align*}
2EE''-3E'^2&=c_0^2\bigl(2(e-1)(e-2)-3(e-1)^2\bigr)(\tau-P)^{2e-4}(1+\cdots)\\&=-c_0^2\,(e^2-1)\,(\tau-P)^{2e-4}(1+\cdots),
\end{align*}
and $E^4=c_0^4(\tau-P)^{4e-4}(1+\cdots)$, so that $S$ has a pole of order $2e$ in $\tau$, that is, of order $2$ in the local coordinate of \textup{(M3)}. If $A_\ell(P)=0$, then $A_\ell$ vanishes at $P$ to order $e$, and $E=-\frac1{2\pi\ii}A_\ell'/A_\ell$ has a simple pole, $E=c_0(\tau-P)^{-1}+\cdots$ with $c_0\ne0$; then $2EE''-3E'^2=c_0^2(\tau-P)^{-4}+\cdots$ and $E^4=c_0^4(\tau-P)^{-4}+\cdots$, so that $S$ is holomorphic at $P$. At the cusp, $E=1+O(q)$, hence $\theta_qE=O(q)$, $\theta_q^2E=O(q)$ and $S=O(q)$. Thus the poles of $S$ lie at the elliptic points, each of them has order $2$, and $S$ vanishes at the cusp. If $r$ is the number of elliptic points, the number of poles of $S$, counted with multiplicities, is at most $2r$.

The number $r$ is bounded by \textup{(M5)}. The surface has genus $0$ by Proposition~\ref{p:haupt}(iv) and one cusp by Lemma~\ref{l:cusp}. By \textup{(M4)}, \textup{(M5)} and Lemma~\ref{l:AL}(d) the left side of the area formula for $\Gamma_0(\ell)^+$ is $\psi(\ell)/(6\cdot2^{\omega(\ell)})$. Hence $\sum_{i=1}^r(1-\frac1{e_i})=1+\psi(\ell)/(6\cdot2^{\omega(\ell)})$, and since every term on the left is at least $\frac12$,
\begin{equation}\label{eq:rbound}
r\le2+\frac{\psi(\ell)}{3\cdot2^{\omega(\ell)}},\qquad\text{that is,}\quad r\le2,\ 3,\ 4,\ 6\quad\text{for }\ell=2,\ 6,\ 14,\ 34,
\end{equation}
because $\psi(\ell)=3,12,24,54$ and $2^{\omega(\ell)}=2,4,4,4$.

\emph{Step 3: the function $S$.} Let
\begin{equation}\label{eq:RX}
R(X)=\frac{4GH+4X\,GG'+4X^2\,GG''-3X^2\,G'^2}{4\,G^2},
\end{equation}
where $G'$ and $G''$ are derivatives with respect to $X$. Since $\deg H\le\deg G$, the numerator has degree at most $2\deg G$, and $R$ has no pole at $X=\infty$; its poles lie at the zeros of $G$, and their number, with multiplicities, is at most $2\deg G$. Moreover $R(0)=H(0)=0$. Therefore $S-R(X_\ell)$ is a meromorphic function on $\PP^1$ with at most $2r+2\deg G$ poles, that is, at most $6$, $10$, $14$ and $22$ poles for $\ell=2,6,14,34$, and it vanishes at the cusp. The computation (Section~\ref{s:code}) shows that
\[
4\,G(X)^2\bigl(2E\,\theta_q^2E-3(\theta_qE)^2\bigr)-E^4\cdot\bigl(4GH+4XGG'+4X^2GG''-3X^2G'^2\bigr)(X)\equiv0\pmod{q^{64}}
\]
as power series in $q$. The left side is $4G(X)^2E^4\,(S-R(X))$, and $G(X)$ and $E$ have constant term $1$; hence $S-R(X_\ell)$ vanishes at the cusp to order at least $64$, which exceeds the number of its poles. By \textup{(M3)}, $S=R(X_\ell)$.

\emph{Step 4: from $E$ to $\mathcal Z$.} Write $\mathsf h=G^{-1/2}$, a power series in $X$, and $\mathsf h_1=X\mathsf h'$, $\mathsf h_2=X(X\mathsf h')'=X\mathsf h'+X^2\mathsf h''$. For a power series $\varphi$ in $X$ one has $\theta_q\bigl(\varphi(X)\bigr)=X\varphi'(X)\,E$, because $\theta_qX=XE$. Thus $\mathcal Z=E\,\mathsf h$ and
\begin{align*}
\theta_q\mathcal Z&=\mathsf h\,\theta_qE+\mathsf h_1E^2,\\
\theta_q^2\mathcal Z&=\mathsf h\,\theta_q^2E+\mathsf h_1E\,\theta_qE+\mathsf h_2E^3+2\,\mathsf h_1E\,\theta_qE=\mathsf h\,\theta_q^2E+3\,\mathsf h_1E\,\theta_qE+\mathsf h_2E^3,
\end{align*}
so that
\begin{align*}
2\,\mathcal Z\,\theta_q^2\mathcal Z-3\,(\theta_q\mathcal Z)^2&=2\mathsf h^2E\,\theta_q^2E+6\,\mathsf h\mathsf h_1E^2\theta_qE+2\,\mathsf h\mathsf h_2E^4\\&\qquad{}-3\mathsf h^2(\theta_qE)^2-6\,\mathsf h\mathsf h_1E^2\theta_qE-3\,\mathsf h_1^2E^4\\
&=\mathsf h^2E^4\,S+\bigl(2\,\mathsf h\mathsf h_2-3\,\mathsf h_1^2\bigr)E^4 .
\end{align*}
From $\mathsf h'/\mathsf h=-G'/(2G)$ and $\mathsf h''/\mathsf h=(\mathsf h'/\mathsf h)'+(\mathsf h'/\mathsf h)^2=-G''/(2G)+3G'^2/(4G^2)$ one gets
\[
\frac{2\,\mathsf h_2}{\mathsf h}-\frac{3\,\mathsf h_1^2}{\mathsf h^2}=-\frac{XG'}{G}-\frac{X^2G''}{G}+\frac{3X^2G'^2}{2G^2}-\frac{3X^2G'^2}{4G^2}=\frac HG-R(X) ,
\]
and since $H\,\mathcal Z^4=H\,\mathsf h^4E^4=\mathsf h^2E^4\cdot H/G$,
\[
2\,\mathcal Z\,\theta_q^2\mathcal Z-3\,(\theta_q\mathcal Z)^2-H\,\mathcal Z^4=\mathsf h^2E^4\,\bigl(S-R(X)\bigr)=0
\]
by Step~3. This is \eqref{eq:schw}.

\emph{Step 5: the differential equation.} By \eqref{eq:Xq}, $X=q+\cdots$, so that every power series in $q$ is a power series in $X$, and $\theta_q=(\theta_qX)\,\frac{\dd}{\dd X}=E\,\theta_X=\mathcal Z\sqrt G\,\theta_X$. Let $\delta=\sqrt G\,\theta_X$, a derivation of $\Q[[X]]$, and let $u=\sqrt{\mathcal Z}$ be the power series with constant term $1$; then $\theta_q=u^2\delta$ and
\[
\theta_q\mathcal Z=u^2\delta(u^2)=2u^3\,\delta u,\qquad\theta_q^2\mathcal Z=u^2\,\delta\bigl(2u^3\delta u\bigr)=6u^4(\delta u)^2+2u^5\,\delta^2u,
\]
hence $2\mathcal Z\,\theta_q^2\mathcal Z-3(\theta_q\mathcal Z)^2=12u^6(\delta u)^2+4u^7\delta^2u-12u^6(\delta u)^2=4u^7\,\delta^2u$. By \eqref{eq:schw} this equals $H\,u^8$, so that
\[
\delta^2u=\tfrac14\,H\,u .
\]
For $\mathcal Z=u^2$ it follows that $\delta\mathcal Z=2u\,\delta u$, $\delta^2\mathcal Z=2(\delta u)^2+2u\,\delta^2u=2(\delta u)^2+\frac12Hu^2$ and
\[
\delta^3\mathcal Z=4\,\delta u\,\delta^2u+\tfrac12\,\delta(H)\,u^2+H\,u\,\delta u=2H\,u\,\delta u+\tfrac12\,\delta(H)\,u^2=H\,\delta\mathcal Z+\tfrac12\,\delta(H)\,\mathcal Z .
\]
On the other hand $\sqrt G\,\theta_X(\sqrt G)=\frac12\theta_X(G)$ gives $\delta^2=G\,\theta_X^2+\frac12\theta_X(G)\,\theta_X$ and
\begin{align*}
\delta^3&=\sqrt G\,\Bigl(G\,\theta_X^3+\theta_X(G)\,\theta_X^2+\tfrac12\,\theta_X(G)\,\theta_X^2+\tfrac12\,\theta_X^2(G)\,\theta_X\Bigr)\\&=\sqrt G\,\Bigl(G\,\theta_X^3+\tfrac32\,\theta_X(G)\,\theta_X^2+\tfrac12\,\theta_X^2(G)\,\theta_X\Bigr) .
\end{align*}
Therefore $0=\delta^3\mathcal Z-H\,\delta\mathcal Z-\frac12\delta(H)\,\mathcal Z=\sqrt G\cdot\cL_\ell\mathcal Z$, with the operator \eqref{eq:LZ}. Since $\mathcal Z$ is a power series in $X$ with constant term $1$, Lemma~\ref{l:LZ} gives $\mathcal Z=\sum_nT_\ell(n)X^n$.
\end{proof}

\smallskip\noindent\emph{Comparison of normalisations.} To see why the expressions in Section~\ref{ss:haupt} give precisely the Hauptmoduls of \cite[Table~2]{CCY}, note that the common polynomials $G,H$ determine $Z_\ell(X)$ by \eqref{eq:rec} and $T_\ell(0)=1$. By \eqref{eq:EZ} both constructions satisfy
\[
  \theta_q X=X\sqrt{G(X)}\,Z_\ell(X),\qquad X=q+O(q^2).
\]
The right hand side is $X+O(X^2)$. For $n\ge2$ the coefficient of $q^n$ in $X$ is therefore determined by the lower coefficients after division by $n-1$. This proves equality of the expansions, hence of the modular functions. This comparison is independent of the proof of Theorem~\ref{t:D}.

\smallskip\noindent\emph{The character on the full group.} Let $m=\deg G$. At a point $P$ with $X(P)=a\ne0,\infty$ and stabiliser order $e$, substitution of $X-a=c(\tau-P)^e+\cdots$ in \eqref{eq:S} gives the coefficient $-(1-e^{-2})a^2$ of $(X-a)^{-2}$. By \eqref{eq:RX} and $S=R(X)$ this is $-3a^2/4$ at each of the $m$ simple roots of $G$ and zero elsewhere. Thus the roots have $e=2$, and the only remaining possible elliptic value is $X=\infty$. By \textup{(M5)} its stabiliser order $e_\infty$ satisfies $m/2+1-1/e_\infty=1+\psi(\ell)/(6\cdot2^{\omega(\ell)})$, giving $4,2,2,4$ for $\ell=2,6,14,34$, respectively. The divisor of $G(X(\tau))$ on $\HH$ is even, so it admits a meromorphic square root on the simply connected domain $\HH$. Its transforms differ by a constant sign. Hence $\mathcal Z$ has weight two with a character of order dividing two. At a root of $G$, the numerator and denominator in \eqref{eq:EZ} have simple zeros. At a pole of $X$ the order of $\mathcal Z$ is $me_\infty/2-1\ge0$, and the expansion at the unique cusp gives holomorphy there.

\subsection{A lemma on fixed points}\label{ss:fixed}
The evaluation \eqref{eq:D} comes from the following computation at a fixed point of an involution.

\begin{lemma}\label{l:fixed}
Let $\tau_*=x_*+\ii y_*\in\HH$, and let $X$ be a holomorphic function in a neighbourhood of $\tau_*$ with $X_0=X(\tau_*)\ne0$ and $X'(\tau_*)\ne0$. Let $G$ be a polynomial with $G(X_0)\ne0$, let $\sqrt{G}$ be a branch of the square root that is holomorphic near $X_0$, and let
\begin{equation}\label{eq:Ztau}
\mathcal Z=\frac{X'}{2\pi\ii\,X\,\sqrt{G(X)}},
\end{equation}
regarded as a function of $X$ near $X_0$. Let $\gamma$ be a real matrix with positive determinant and trace $0$ such that $\gamma\tau_*=\tau_*$, and suppose that $X\circ\gamma=\sg\circ X$ near $\tau_*$ for a function $\sg$ that is analytic at $X_0$. Then $\sg(X_0)=X_0$, $\sg'(X_0)=-1$, and with $\kappa_2=\frac12\,\sg''(X_0)$
\begin{equation}\label{eq:fixed}
\bigl[(\theta_X+\lambda)\mathcal Z\bigr](X_0)=\frac1{2\pi\,y_*\sqrt{G(X_0)}}\qquad\text{for}\qquad\lambda=1+\frac{X_0\,G'(X_0)}{2\,G(X_0)}-X_0\,\kappa_2 .
\end{equation}
\end{lemma}

\begin{proof}
Let $\zeta=(\tau-\tau_*)/(\tau-\overline{\tau_*})$, a coordinate near $\tau_*$ that vanishes at $\tau_*$. By the theorem of Cayley and Hamilton, $\gamma^2=-\det(\gamma)\,I_2$, so that the transformation $\gamma$ is an involution; it is not the identity, because a multiple of $I_2$ with positive determinant has nonzero trace. It fixes $\tau_*$ and $\overline{\tau_*}$. In the coordinate $\zeta$, which maps these two points to $0$ and $\infty$, it is therefore $\zeta\mapsto c\,\zeta$ with $c^2=1$ and $c\ne1$, that is, $\zeta\mapsto-\zeta$. Write $X=X_0+a_1\zeta+a_2\zeta^2+\cdots$; then $a_1\ne0$ because $X'(\tau_*)\ne0$. With $u=X-X_0=a_1\zeta+a_2\zeta^2+\cdots$ one has $\zeta=u/a_1-(a_2/a_1^3)\,u^2+O(u^3)$ and
\[
X\circ\gamma-X_0=-a_1\zeta+a_2\zeta^2+O(\zeta^3)=-u+\frac{a_2}{a_1^2}\,u^2+\frac{a_2}{a_1^2}\,u^2+O(u^3)=-u+\frac{2a_2}{a_1^2}\,u^2+O(u^3) .
\]
Since $X\circ\gamma=\sg(X_0+u)$, this gives $\sg(X_0)=X_0$, $\sg'(X_0)=-1$ and $\kappa_2=2a_2/a_1^2$.

At the point $\tau_*$ one has $\zeta=0$,
\[
\zeta'=\frac{\tau_*-\overline{\tau_*}}{(\tau-\overline{\tau_*})^2}\Big|_{\tau_*}=\frac1{2\ii\,y_*},\qquad\zeta''=\frac{-2\,(\tau_*-\overline{\tau_*})}{(\tau-\overline{\tau_*})^3}\Big|_{\tau_*}=\frac{-2}{(2\ii\,y_*)^2}=\frac1{2\,y_*^2},
\]
hence $X'=a_1\zeta'=\dfrac{a_1}{2\ii\,y_*}$, $X''=a_1\zeta''+2a_2\zeta'^2=\dfrac{a_1-a_2}{2\,y_*^2}$, and
\begin{equation}\label{eq:iy}
\frac{X''}{X'}-\kappa_2\,X'=\frac{\ii}{y_*}\Bigl(1-\frac{a_2}{a_1}\Bigr)-\frac{2a_2}{a_1^2}\cdot\frac{a_1}{2\ii\,y_*}=\frac{\ii}{y_*}\Bigl(1-\frac{a_2}{a_1}\Bigr)+\frac{\ii\,a_2}{a_1\,y_*}=\frac{\ii}{y_*} .
\end{equation}
On the other hand, since $X'(\tau_*)\ne0$, $X$ is a coordinate near $\tau_*$ and $\theta_X\mathcal Z=X\,\mathcal Z'/X'$. The logarithmic derivative of \eqref{eq:Ztau} is $\mathcal Z'/\mathcal Z=X''/X'-X'/X-G'(X)\,X'/(2G(X))$, so that
\[
(\theta_X+\lambda)\,\mathcal Z=\mathcal Z\cdot\Bigl(\frac{X\,X''}{X'^2}-1-\frac{X\,G'(X)}{2\,G(X)}+\lambda\Bigr)=\frac1{2\pi\ii\,\sqrt{G(X)}}\,\Bigl(\frac{X''}{X'}+\Bigl(\lambda-1-\frac{X\,G'(X)}{2\,G(X)}\Bigr)\frac{X'}{X}\Bigr) .
\]
At $\tau_*$ the inner bracket is $-X_0\kappa_2$ by the choice of $\lambda$, and the outer bracket is $X''/X'-\kappa_2X'=\ii/y_*$ by \eqref{eq:iy}. This gives \eqref{eq:fixed}.
\end{proof}

\subsection{Modular equations}\label{ss:modeq}
The function $\sg$ of Lemma~\ref{l:fixed} is obtained from a modular equation. For a polynomial $\Phi=\sum_{i,j}c_{ij}\,x^iy^j$ that is symmetric, $c_{ij}=c_{ji}$, write $\Phi=\sum_{i\le j}c_{ij}\,m_{ij}$ with $m_{ij}=x^iy^j+x^jy^i$ for $i<j$ and $m_{ii}=x^iy^i$.

\begin{proposition}\label{p:modeq}
For each pair $(\ell,N)$ of Table~\ref{tab:modeq} there is a symmetric polynomial $\Phi_{\ell,N}\in\Z[x,y]$, not zero, of degree $d$ in each variable, such that
\begin{equation}\label{eq:modeq}
\Phi_{\ell,N}\bigl(X_\ell(\tau),X_\ell(N\tau)\bigr)=0\qquad\text{for all }\tau\in\HH\text{ that are not poles of the two functions.}
\end{equation}
The thirteen polynomials are contained in the file \texttt{data/modular\_equations.json} of the code. Four of them are
\begin{align*}
\Phi_{14,2}&=m_{04} - m_{12} + 13\,m_{13} - 44\,m_{14} + 36\,m_{22} - 281\,m_{23} + 628\,m_{24}\\
&+ 1708\,m_{33} - 3168\,m_{34} + 5184\,m_{44},\\
\Phi_{14,3}&=m_{04} - m_{11} + 18\,m_{12} - 75\,m_{13} + 54\,m_{14} - 153\,m_{22} + 234\,m_{23}\\
&+ 579\,m_{24} + 1007\,m_{33} - 4050\,m_{34} + 5625\,m_{44},\\
\Phi_{34,3}&=m_{04} - m_{11} + 6\,m_{12} - 3\,m_{13} - 12\,m_{14} - 21\,m_{22} - 6\,m_{23}\\
&+ 54\,m_{24} + 77\,m_{33} - 108\,m_{34} + 81\,m_{44},\\
\Phi_{34,5}&=m_{06} - m_{11} + 10\,m_{12} - 25\,m_{13} + 40\,m_{15} - 20\,m_{16} - 40\,m_{22}\\
&- 30\,m_{23} + 340\,m_{24} - 440\,m_{25} + 150\,m_{26} + 605\,m_{33} - 1460\,m_{34} + 1350\,m_{35}\\
&- 500\,m_{36} + 2260\,m_{44} - 1780\,m_{45} + 625\,m_{46} + 1054\,m_{55}.
\end{align*}
\end{proposition}

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.15}
\caption{The modular equations: degree $d$ in each variable, number of nonzero coefficients $c_{ij}$ with $i\le j$, number of decimal digits of the largest coefficient, the bound $\varPi$ of \eqref{eq:polebound} for the number of poles, and the number $d(N+1)+\varPi+1$ of coefficients verified.}\label{tab:modeq}
\begin{tabular}{@{}crrrrr@{\qquad\qquad}crrrrr@{}}\toprule
$(\ell,N)$ & $d$ & terms & digits & $\varPi$ & coeff. & $(\ell,N)$ & $d$ & terms & digits & $\varPi$ & coeff.\\\midrule
$(2,5)$ & 6 & 20 & 28 & 144 & 181 & $(6,17)$ & 18 & 170 & 68 & 2592 & 2917\\
$(2,11)$ & 12 & 79 & 84 & 576 & 721 & $(14,2)$ & 4 & 10 & 4 & 64 & 77\\
$(2,13)$ & 14 & 104 & 100 & 784 & 981 & $(14,3)$ & 4 & 11 & 4 & 128 & 145\\
$(2,29)$ & 30 & 464 & 266 & 3600 & 4501 & $(14,5)$ & 6 & 22 & 7 & 288 & 325\\
$(6,7)$ & 8 & 37 & 24 & 512 & 577 & $(34,3)$ & 4 & 11 & 3 & 128 & 145\\
$(6,10)$ & 24 & 275 & 64 & 2304 & 2569 & $(34,5)$ & 6 & 19 & 4 & 288 & 325\\
$(6,13)$ & 14 & 106 & 48 & 1568 & 1765 & & & & & &\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Let $A=A_\ell$, $\Phi=\sum_{i,j}c_{ij}x^iy^j$ one of the polynomials, and
\[
\Psi(\tau)=\sum_{i,j}c_{ij}\,A(\tau)^{d-i}A(N\tau)^{d-j}=A(\tau)^d\,A(N\tau)^d\;\Phi\bigl(X_\ell(\tau),X_\ell(N\tau)\bigr) .
\]
By Proposition~\ref{p:haupt}(ii), $\Psi$ is holomorphic on $\HH$. The function $A(\tau)$ is invariant under $\Gamma_0(\ell N)\subset\Gamma_0(\ell)$. So is $A(N\tau)$: for $\gamma=\bigl(\begin{smallmatrix}a&b\\\ell Nc&d\end{smallmatrix}\bigr)\in\Gamma_0(\ell N)$ one has $N\cdot\gamma\tau=\gamma'(N\tau)$ with $\gamma'=\bigl(\begin{smallmatrix}a&bN\\\ell c&d\end{smallmatrix}\bigr)\in\Gamma_0(\ell)$. Thus $\Psi$ is a meromorphic function on the compact Riemann surface $\Gamma_0(\ell N)\backslash\HH^*$ whose poles lie at the cusps.

The number of poles of $\Psi$ is bounded as follows. By Proposition~\ref{p:haupt}(iv), $A$ has degree $2^{\omega(\ell)}$ on $\Gamma_0(\ell)\backslash\HH^*$; by \textup{(M3)} and \textup{(M4)} the natural map from $\Gamma_0(\ell N)\backslash\HH^*$ has degree $\psi(\ell N)/\psi(\ell)$, so that the function $\tau\mapsto A(\tau)$ has $2^{\omega(\ell)}\psi(\ell N)/\psi(\ell)$ poles on $\Gamma_0(\ell N)\backslash\HH^*$, counted with multiplicities. The transformation $\varpi\colon\tau\mapsto-1/(\ell N\tau)$ normalises $\Gamma_0(\ell N)$, because
\[
\begin{pmatrix}0&-1\\\ell N&0\end{pmatrix}\begin{pmatrix}a&b\\\ell Nc&d\end{pmatrix}\begin{pmatrix}0&-1\\\ell N&0\end{pmatrix}^{-1}=\begin{pmatrix}d&-c\\-\ell N\,b&a\end{pmatrix},
\]
and therefore induces an automorphism of $\Gamma_0(\ell N)\backslash\HH^*$. Since $A$ is invariant under $W_\ell\colon z\mapsto-1/(\ell z)$, one has $A(N\tau)=A\bigl(-1/(\ell N\tau)\bigr)=A(\varpi\tau)$; thus $\tau\mapsto A(N\tau)$ is the composition of the function $\tau\mapsto A(\tau)$ with an automorphism, and has the same number of poles. Consequently the number of poles of $\Psi$ is at most
\begin{equation}\label{eq:polebound}
\varPi=2d\cdot2^{\omega(\ell)}\,\frac{\psi(\ell N)}{\psi(\ell)} .
\end{equation}
By Proposition~\ref{p:haupt}(iii), $q^{d(N+1)}\Psi$ is a power series in $q$ with integer coefficients, and the computation (Section~\ref{s:code}) shows that
\[
q^{d(N+1)}\,\Psi\equiv0\pmod{q^{\,d(N+1)+\varPi+1}} .
\]
The stabiliser of $\infty$ in $\Gamma_0(\ell N)$ is generated by $\tau\mapsto\tau+1$, so that $q$ is a local coordinate at this cusp, and $\Psi$ vanishes there to order greater than $\varPi$. If $\Psi$ were not zero, it would have more zeros than poles, in contradiction to \textup{(M3)}. Hence $\Psi=0$, which is \eqref{eq:modeq}. The polynomials were found by linear algebra modulo primes; this plays no role in the proof.
\end{proof}

For example, for $(\ell,N)=(34,5)$ one has $2^{\omega(\ell)}=4$, $\psi(170)/\psi(34)=324/54=6$ and $d=6$, hence $\varPi=288$, and $325$ coefficients of $q^{36}\Psi$ are verified to vanish.

\subsection{The points}\label{ss:points}
Let $V=q\,A_\ell=q/X_\ell$. By Proposition~\ref{p:haupt}(ii),(iii) this is a holomorphic function of $q$ in the unit disc with $V(0)=1$, and
\begin{equation}\label{eq:VE}
X_\ell=\frac qV,\qquad E=\theta_q\log X_\ell=1-\frac{\theta_qV}{V},\qquad\frac{\dd X_\ell}{\dd q}=\frac{X_\ell\,E}{q}=\frac EV .
\end{equation}
For a row of Table~\ref{tab:D} the number $q_*=e^{2\pi\ii\tau_*}$ is real: $q_*=e^{-2\pi\sqrt{N/\ell}}$, and $q_*=-e^{-2\pi\sqrt{5/68}}$ in the row $(34,5)^-$.

\begin{proposition}\label{p:values}
For each row $(\ell,N,X_0,\lambda,L)$ of Table~\ref{tab:D}, with its point $\tau_*$ and its number $\kappa_2$, and with $X=X_\ell$:
\begin{enumerate}
\item[\textup{(a)}] $V>0$ and $E>0$ on the closed real segment $\mathcal J$ between $0$ and $q_*$, and $X(\tau_*)=X_0$; in particular $X'(\tau_*)\ne0$;
\item[\textup{(b)}] there are a rational matrix $\gamma$ with positive determinant and trace $0$ such that $\gamma\tau_*=\tau_*$, and a function $\sg$ that is analytic at $X_0$, such that $X\circ\gamma=\sg\circ X$ near $\tau_*$ and $\frac12\,\sg''(X_0)=\kappa_2$;
\item[\textup{(c)}] $\lambda=1+\dfrac{X_0\,G_\ell'(X_0)}{2\,G_\ell(X_0)}-X_0\,\kappa_2$.
\end{enumerate}
In the rows other than $(2,65)$, with $\Phi=\Phi_{\ell,N}$ and the partial derivatives taken at the point $(X_0,X_0)$,
\begin{equation}\label{eq:kappa2}
\Phi(X_0,X_0)=0,\qquad\Phi_x=\Phi_y\ne0,\qquad\kappa_2=-\frac{\Phi_{xx}-2\Phi_{xy}+\Phi_{yy}}{2\,\Phi_x} .
\end{equation}
\end{proposition}

\begin{proof}
\emph{The curve.} In the rows with $\tau_*=\ii\sqrt{N/\ell}$ let $\gamma=\bigl(\begin{smallmatrix}0&-N\\\ell&0\end{smallmatrix}\bigr)$, so that $\gamma s=-N/(\ell s)=W_\ell(s/N)$; it has trace $0$ and determinant $\ell N$ and fixes $\tau_*$. Since $X$ is invariant under $W_\ell$, $X(\gamma s)=X(s/N)$, and \eqref{eq:modeq} with $\tau=s/N$ gives
\begin{equation}\label{eq:curve}
\Phi\bigl(X(\gamma s),X(s)\bigr)=0
\end{equation}
for $s$ near $\tau_*$. In the row $(34,5)^-$ let
\[
\gamma=\begin{pmatrix}17&-11\\34&-17\end{pmatrix}=\begin{pmatrix}17&-9\\34&-17\end{pmatrix}\begin{pmatrix}1&2\\0&5\end{pmatrix} ,
\]
where the first factor is the element of $\mathcal W_{17}$ of \eqref{eq:fixedW}. The matrix $\gamma$ has trace $0$ and determinant $-289+374=85$, and its fixed point in $\HH$ is the root $\tau_*=\frac12+\ii\sqrt{5/68}$ of $34\tau^2-34\tau+11$. Since $X$ is invariant under $\mathcal W_{17}$, $X(\gamma s)=X\bigl(\frac{s+2}5\bigr)$; with $\tau=\frac{s+2}5$ one has $X(5\tau)=X(s+2)=X(s)$, and \eqref{eq:modeq} for $(\ell,N)=(34,5)$ gives \eqref{eq:curve} again. In both cases, at $s=\tau_*$ the number $X(\tau_*)$ is a zero of the polynomial $p(x)=\Phi(x,x)$.

\emph{Proof of \textup{(a)} in the rows with rational $X_0$.} The values of $V$ and $E$ at real points $q$ are enclosed by interval arithmetic: by \eqref{eq:Aell} they are rational expressions in $q$, in the products $\prod_n(1-q^{\delta n})$ and in the sums $\sum_n\delta n\,q^{\delta n}/(1-q^{\delta n})$, the logarithmic derivatives of the products, and the tails of the products and sums are bounded explicitly. The computation (Section~\ref{s:code}) gives the following. On each of $400$ intervals that cover $\mathcal J$ the enclosures of $V$ and $E$ are positive; the least lower bounds are in Table~\ref{tab:cert}. At $q_*$ the enclosure of $X=q_*/V$ and the number $X_0$ lie in an interval of length $\epsilon$, with the bound for $\epsilon$ of Table~\ref{tab:cert}. In exact arithmetic, $p(X_0)=0$ and, for a rational number $\varrho\ge\epsilon$,
\begin{equation}\label{eq:unique}
\varrho\cdot\sup_{|x-X_0|\le\varrho}|p''(x)|<2\,|p'(X_0)| ,
\end{equation}
the supremum being bounded by the sum of the absolute values of the terms of $p''$ at $|X_0|+\varrho$. If $x_1\ne X_0$ were another real zero of $p$ with $|x_1-X_0|\le\varrho$, Taylor's formula $0=p(x_1)=p'(X_0)(x_1-X_0)+\frac12p''(\xi)(x_1-X_0)^2$ would give $2\,|p'(X_0)|=|p''(\xi)|\,|x_1-X_0|\le\varrho\,\sup|p''|$, against \eqref{eq:unique}. The number $X(\tau_*)=q_*/V(q_*)$ is real, it is a zero of $p$, and its distance from $X_0$ is at most $\epsilon\le\varrho$; hence it equals $X_0$. Finally $X'(\tau_*)=2\pi\ii\,X_0\,E(q_*)\ne0$.

\emph{Proof of \textup{(b)} and \textup{(c)} in these rows.} In exact arithmetic, $\Phi_x(X_0,X_0)\ne0$; by the symmetry of $\Phi$, $\Phi_y=\Phi_x$ at this point. By the implicit function theorem there is a unique function $\sg$, analytic at $X_0$, with $\sg(X_0)=X_0$ and $\Phi(\sg(y),y)=0$, and the zeros of $\Phi$ near $(X_0,X_0)$ form its graph. By \eqref{eq:curve} and the continuity of $X\circ\gamma$, $X(\gamma s)=\sg(X(s))$ for $s$ near $\tau_*$. Differentiating $\Phi(\sg(y),y)=0$ twice,
\[
\Phi_x\,\sg'+\Phi_y=0,\qquad\Phi_{xx}\,\sg'^2+2\,\Phi_{xy}\,\sg'+\Phi_{yy}+\Phi_x\,\sg''=0 .
\]
At $y=X_0$ the first equation gives $\sg'(X_0)=-1$, in accordance with Lemma~\ref{l:fixed}, and the second one gives $\sg''(X_0)=-(\Phi_{xx}-2\Phi_{xy}+\Phi_{yy})/\Phi_x$. This is \eqref{eq:kappa2} and (b). The values of $\kappa_2$ in Table~\ref{tab:D} and the identity (c) are computed in exact arithmetic from the polynomials $\Phi_{\ell,N}$ and $G_\ell$.

\emph{The row $(6,10)$.} Here $X_0=X_{10}=\frac{1706-945\sqrt3}{481^2}$, and all the exact computations above are carried out in $\Q(\sqrt3)$; they give \eqref{eq:kappa2} with
\[
\kappa_2=\frac{4066491664+2305141127\sqrt3}{2760615},
\]
and (c) with $\lambda=\lambda_{10}$. For (a), $V\ge0.999$ and $E\ge0.996$ on $\mathcal J$, and the enclosure of $X(q_*)$ and the number $X_0$ lie in an interval $\mathcal B$ of relative length less than $10^{-390}$. The enclosure of $p'(x)=\Phi_x(x,x)+\Phi_y(x,x)$ on $\mathcal B$, computed with interval arithmetic, does not contain $0$; hence $p$ is strictly monotone on $\mathcal B$ and has only one zero there, so that $X(\tau_*)=X_0$.

\emph{The row $(2,65)$.} Here $\gamma s=-65/(2s)$ and $X(\gamma s)=X(s/65)$. Let $X_a=X_{65}$, let $X_b$ be its conjugate in $\Q(\sqrt{65})$, and let $(\xi_a,\xi_b)=\bigl(X(\tau_*),X(\tau_*/5)\bigr)$. Proposition~\ref{p:modeq} for $(\ell,N)=(2,5)$ with $\tau=\tau_*/5$, and for $(\ell,N)=(2,13)$ with $\tau=\tau_*/65$, together with $X(\tau_*/65)=X(\gamma\tau_*)=\xi_a$, gives
\[
\Phi_{2,5}(\xi_b,\xi_a)=0,\qquad\Phi_{2,13}(\xi_a,\xi_b)=0 .
\]
In exact arithmetic in $\Q(\sqrt{65})$ the point $(X_a,X_b)$ satisfies the same two equations. The enclosures of $X$ at $q_*$ and at $e^{-2\pi\sqrt{13/10}}=e^{2\pi\ii\tau_*/5}$ and the numbers $X_a$, $X_b$ lie in a rectangle $\mathcal B_a\times\mathcal B_b$ whose sides have relative length less than $10^{-380}$, and the Jacobian determinant of the two equations with respect to the two unknowns, evaluated on this rectangle with interval arithmetic, does not contain $0$. If $(\xi_a,\xi_b)\ne(X_a,X_b)$, the mean value theorem, applied to each of the two equations on the segment that joins the two points, would give a singular matrix whose entries are values of the partial derivatives in the rectangle, which is excluded. Hence $(\xi_a,\xi_b)=(X_a,X_b)$; in particular $X(\tau_*)=X_{65}$. Moreover $V\ge0.999$ and $E\ge0.999$ on $\mathcal J$. The points $(X_b,X_a)$ of $\Phi_{2,5}=0$ and $(X_a,X_b)$ of $\Phi_{2,13}=0$ are smooth, with nonvanishing derivative in the first variable, and as before, for $s$ near $\tau_*$,
\begin{align*}
X\bigl(\tfrac s5\bigr)-X_b&=p_1u+p_2u^2+\cdots,&u&=X(s)-X_a,\\
X\bigl(\tfrac s{65}\bigr)-X_a&=r_1v+r_2v^2+\cdots,&v&=X\bigl(\tfrac s5\bigr)-X_b,
\end{align*}
with numbers $p_1,p_2,r_1,r_2\in\Q(\sqrt{65})$ computed from the two equations by implicit differentiation; the second expansion uses \eqref{eq:modeq} for $(2,13)$ with $\tau=s/65$. Substituting, $X(\gamma s)-X_a=r_1p_1\,u+(r_1p_2+r_2p_1^2)\,u^2+\cdots$, which defines $\sg$. The computation gives $r_1p_1=-1$ and, with $\kappa_2=r_1p_2+r_2p_1^2$, the value $\lambda=\lambda_{65}$ in (c).
\end{proof}

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.15}
\caption{Certificates for the rows with rational $X_0$: the point $q_*$, the bound for the length $\epsilon$ of an interval that contains $X_\ell(q_*)$ and $X_0$, and lower bounds for $V$ and $E$ on the segment between $0$ and $q_*$.}\label{tab:cert}
\begin{tabular}{@{}ccccc@{}}\toprule
row & $q_*$ & $\epsilon\le$ & $V\ge$ & $E\ge$\\\midrule
$(2,11)$ & $3.986\cdot10^{-7}$ & $2\cdot10^{-65}$ & $0.999$ & $0.999$\\
$(2,29)$ & $4.066\cdot10^{-11}$ & $10^{-69}$ & $0.999$ & $0.999$\\
$(6,7)$ & $1.129\cdot10^{-3}$ & $2\cdot10^{-62}$ & $0.999$ & $0.988$\\
$(6,13)$ & $9.625\cdot10^{-5}$ & $2\cdot10^{-63}$ & $0.999$ & $0.999$\\
$(6,17)$ & $2.552\cdot10^{-5}$ & $3\cdot10^{-64}$ & $0.999$ & $0.999$\\
$(14,2)$ & $9.303\cdot10^{-2}$ & $3\cdot10^{-60}$ & $0.999$ & $0.510$\\
$(14,3)$ & $5.455\cdot10^{-2}$ & $2\cdot10^{-60}$ & $0.999$ & $0.702$\\
$(14,5)$ & $2.340\cdot10^{-2}$ & $5\cdot10^{-61}$ & $0.999$ & $0.866$\\
$(34,3)$ & $1.547\cdot10^{-1}$ & $4\cdot10^{-60}$ & $0.998$ & $0.643$\\
$(34,5)^-$ & $-1.820\cdot10^{-1}$ & $5\cdot10^{-59}$ & $0.723$ & $0.998$\\
\bottomrule
\end{tabular}
\end{table}

As an illustration, for the row $(34,5)^-$ the polynomial $\Phi_{34,5}$ of Proposition~\ref{p:modeq} gives, at the point $(-\frac14,-\frac14)$,
\[
\Phi=0,\qquad\Phi_x=\Phi_y=-\frac{37485}{8192},\qquad\Phi_{xx}-2\Phi_{xy}+\Phi_{yy}=-\frac{172431}{8192},
\]
hence $\kappa_2=-\frac{172431}{2\cdot37485}=-\frac{23}{10}$, because $172431=3^2\cdot7^2\cdot17\cdot23$ and $37485=3^2\cdot5\cdot7^2\cdot17$. Moreover $G_{34}(-\frac14)=\frac{85}{16}$ and $G_{34}'(-\frac14)=-\frac{323}{16}$, so that
\[
\lambda=1+\frac{(-\frac14)(-\frac{323}{16})}{2\cdot\frac{85}{16}}-\Bigl(-\frac14\Bigr)\Bigl(-\frac{23}{10}\Bigr)=1+\frac{19}{40}-\frac{23}{40}=\frac9{10},
\]
and the right side of \eqref{eq:D} is $\frac1{2\pi}\sqrt{\frac{68\cdot16}{5\cdot85}}=\frac1{2\pi}\cdot\frac85=\frac4{5\pi}$.

\subsection{Proof of Theorem~\ref{t:D}}\label{ss:proofD}
Fix a row of Table~\ref{tab:D}, and let $\mathcal J$ be the closed real segment between $0$ and $q_*$. By Proposition~\ref{p:values}(a) and \eqref{eq:VE}, $\dd X_\ell/\dd q=E/V>0$ on $\mathcal J$, the function $X_\ell$ has no pole on $\mathcal J$, and $X_\ell(0)=0$, $X_\ell(q_*)=X_0$. Hence $X_\ell$ maps $\mathcal J$ bijectively onto the segment $\mathcal I_0$ between $0$ and $X_0$, and it has an analytic inverse on a neighbourhood of $\mathcal I_0$.

The polynomial $G_\ell$ has no zero on $\mathcal I_0$, that is, $X_0\in I_\ell$. For $\ell=2$ the numbers $X_0$ are positive and at most $2^{-8}\cdot99^{-2}<\frac1{256}$. For $\ell=6$ they are positive and at most $\frac1{896}<\frac1{32}$; note that $0<X_{10}=2/(35+27\sqrt3)^2<\frac1{896}$. For $\ell=14$ they are positive and at most $\frac1{18}$, and $\frac1{18}<\frac{9-4\sqrt2}{49}$ because $72\sqrt2<113$, that is, $10368<12769$. For $\ell=34$ they are $\frac19$ and $-\frac14$, and $\frac19<\frac{9-\sqrt{17}}{32}$ because $9\sqrt{17}<49$, that is, $1377<2401$, while $-\frac{1+\sqrt{17}}8<-\frac14$. The same inequalities show that $|X_0|<R_\ell$ in all rows except $(34,5)^-$, where $|X_0|=\frac14>R_{34}$.

Let $\mathcal Z=E/\sqrt{G_\ell(X_\ell)}$ on a neighbourhood of $\mathcal J$ in the unit disc of the variable $q$, with the square root that is positive on $\mathcal J$; this is possible because $G_\ell>0$ on $\mathcal I_0$. Near $q=0$ this function is the sum of the power series $\mathcal Z$ of Proposition~\ref{p:schwarz}. The composition of $\mathcal Z$ with the inverse of $X_\ell$ is therefore analytic on a neighbourhood of $\mathcal I_0$ and coincides near $X=0$ with $\sum_nT_\ell(n)X^n=Z_\ell(X)$, by Proposition~\ref{p:schwarz}. This is the analytic continuation of $Z_\ell$ along $\mathcal I_0$. In the variable $\tau$, with $q=e^{2\pi\ii\tau}$, one has $E=\frac1{2\pi\ii}X_\ell'/X_\ell$, so that near $\tau_*$ the function $\mathcal Z$ is the function \eqref{eq:Ztau}. By Proposition~\ref{p:values} the hypotheses of Lemma~\ref{l:fixed} hold with $G=G_\ell$, and \eqref{eq:fixed} gives
\[
\bigl[(\theta_X+\lambda)Z_\ell\bigr](X_0)=\frac1{2\pi\,y_*\sqrt{G_\ell(X_0)}} .
\]
Here $y_*^2=N/\ell$, and $y_*^2=\frac5{68}$ in the row $(34,5)^-$; in both cases $1/y_*=\sqrt{L/N}$, which is \eqref{eq:D}. The convergence of $Z_\ell$ for $|X|<R_\ell$ was noted after \textup{(M6)}; for $|X_0|<R_\ell$ the analytic continuation along $\mathcal I_0$ is the sum of the series, and the series may be differentiated term by term.\qed

\section{The evaluations}\label{s:eval}
Theorem~\ref{t:C} is now deduced from Theorems~\ref{t:A}, \ref{t:B} and~\ref{t:D}.

\subsection{Transfer of a linear weight}\label{ss:transfer}
The first step expresses a sum with a linear weight through the classical function.

\begin{lemma}\label{l:transfer}
Let $x_0$ and $\mathcal S$ be as in Proposition~\ref{p:segments}, and let $x\in\mathcal S$ be a point with $\beta(x)\ne0$ and $\kappa(x)\ne0$. For numbers $A$ and $B\ne0$,
\begin{equation}\label{eq:transfer}
\sum_{n\ge0}(A+Bn)\,a_n(x)=\frac{\rho\,B\,\beta}{\kappa}\,\bigl[(\theta_X+\lambda')\,Z_\ell\bigr]\bigl(X(x)\bigr),\qquad\lambda'=\frac{\kappa\,(A+B\alpha+B\beta\,q_\rho)}{B\,\beta},
\end{equation}
where $\rho$, $\alpha$, $\beta$, $\kappa$ and $q_\rho$ are evaluated at $x$.
\end{lemma}

\begin{proof}
By Corollary~\ref{c:analytic} the series converge and $\sum_n(A+Bn)a_n=AF+BJ=(A+B\alpha)F+B\beta\,\theta F$. Moreover $F=\rho\,Z_\ell(X)$, and by the product rule and the chain rule, as in \eqref{eq:chain},
\[
\theta F=(\theta\rho)\,Z_\ell(X)+\rho\,\theta\bigl(Z_\ell(X)\bigr)=\rho\,\bigl(q_\rho\,Z_\ell(X)+\kappa^{-1}(\theta_XZ_\ell)(X)\bigr) .
\]
Hence $AF+BJ=\rho\,\bigl((A+B\alpha+B\beta q_\rho)\,Z_\ell(X)+B\beta\,\kappa^{-1}(\theta_XZ_\ell)(X)\bigr)$, which is \eqref{eq:transfer}.
\end{proof}

\subsection{The summands at the points}\label{ss:points15}
Each of the sixteen series is of the form $\sum_n(A+Bn)\,a_n(x_0)$. By the homogeneity in \eqref{eq:Tdef}, $T_n(b,c)=\lambda^{-n}\,T_n(\lambda b,\lambda^2c)$ for $\lambda\ne0$. Table~\ref{tab:ident} gives, for each series, the values at $x_0$ of the pairs $(b_j,c_j)$ and of $r$ of the line (for the lines written with $T_n(1,u)$ the pair is $(1,u)$ and $r=z$), and the factors $\lambda_j$ for which $(\lambda_jb_j,\lambda_j^2c_j)$ are the integers of Theorem~\ref{t:C}. Then
\[
a_n(x_0)=\Bigl(r(x_0)\prod_j\lambda_j^{-m_j}\Bigr)^{n}\,\bn^{\,e}\,\prod_jT_n\bigl(\lambda_jb_j,\lambda_j^2c_j\bigr)^{m_j},
\]
and in each case $r(x_0)\prod_j\lambda_j^{-m_j}$ is the reciprocal of the base of the power in the denominator of the series. For instance, for \eqref{eq:N9} one has $x_0=\frac13$, $(b_1,c_1)=(\frac23,1)$, $B=\frac83\cdot\frac{28}3=\frac{224}9$, $(b_2,c_2)=(\frac{224}9,224)$ and $r=\frac13\cdot\frac9{224}\cdot(\frac3{10})^4=\frac{243}{2240000}$; with $\lambda_1=3$ and $\lambda_2=\frac94$ the pairs become $(2,9)$ and $(56,1134)$, and $\frac{243}{2240000}\cdot\frac13\cdot\frac{16}{81}=\frac1{140000}$. For \eqref{eq:N14} the functions \eqref{eq:betas} take the values $\beta_1(x_{14})=\frac{434}{25}$ and $\beta_2(x_{14})=\frac{14}{25}$, so that $(1,u_1)=(1,\frac{625}{434^2})$, $(1,u_2)=(1,\frac{625}{196})$ and $z=\frac{434\cdot14}{448^2}=\frac{31}{1024}$; with $\lambda_1=434$ and $\lambda_2=14$ the summand is $\bn T_n(434,625)\,T_n(14,625)/448^{2n}$. The entries of Table~\ref{tab:ident} are values of rational functions; for the points $t_1$, $x_{14}$ and $x_{15}$ they are computed in $\Q(\sqrt{65})$, $\Q(\sqrt3)$ and $\Q(\sqrt{21})$ and turn out to be rational.

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.35}
\caption{The summands at the points $x_0$ of Table~\ref{tab:sources}: values of the pairs and of $r$, and the factors $\lambda_j$.}\label{tab:ident}
\begin{tabular}{@{}lccccc@{}}\toprule
series & $(b_1,c_1)$ & $(b_2,c_2)$ & $r$ & $\lambda_1$ & $\lambda_2$\\\midrule
\eqref{eq:N1} & $(\frac{82}{81},\,\frac{1}{81})$ & & $- \frac{6561}{57344}$ & $81$ &\\
\eqref{eq:N2} & $(1,\,- \frac{9}{448})$ & & $\frac{4}{25}$ & $56$ &\\
\eqref{eq:N3} & $(1,\,- \frac{25}{2016})$ & & $\frac{14}{121}$ & $168$ &\\
\eqref{eq:N4} & $(1,\,- \frac{81}{1792})$ & & $- \frac{112}{605}$ & $112$ &\\
\eqref{eq:N5} & $(1,\,- \frac{100}{441})$ & & $\frac{49}{2116}$ & $21$ &\\
\eqref{eq:N6} & $(\frac{16}{9},\,2)$ & & $\frac{81}{8800}$ & $9$ &\\
\eqref{eq:N7} & $(1,\,\frac{83521}{230400})$ & & $\frac{1600}{43681}$ & $480$ &\\
\eqref{eq:N8} & $(1,\,\frac{4225}{12544})$ & & $\frac{16}{2209}$ & $112$ &\\
\eqref{eq:N9} & $(\frac{2}{3},\,1)$ & $(\frac{224}{9},\,224)$ & $\frac{243}{2240000}$ & $3$ & $\frac{9}{4}$\\
\eqref{eq:N10} & $(\frac{10}{11},\,1)$ & $(\frac{3200}{121},\,\frac{28800}{121})$ & $\frac{161051}{4276275200}$ & $11$ & $\frac{121}{40}$\\
\eqref{eq:N11} & $(\frac{62}{65},\,1)$ & $(\frac{112896}{4225},\,\frac{1016064}{4225})$ & $\frac{1160290625}{57838638477312}$ & $65$ & $\frac{4225}{1008}$\\
\eqref{eq:N12} & $(\frac{38}{35},\,1)$ & $(\frac{33696}{1225},\,\frac{303264}{1225})$ & $- \frac{52521875}{1215787802112}$ & $35$ & $\frac{1225}{108}$\\
\eqref{eq:N13} & $(\frac{70}{67},\,1)$ & $(\frac{122400}{4489},\,\frac{1101600}{4489})$ & $- \frac{1350125107}{62707707532800}$ & $67$ & $\frac{4489}{180}$\\
\eqref{eq:N14} & $(1,\,\frac{625}{188356})$ & $(1,\,\frac{625}{196})$ & $\frac{31}{1024}$ & $434$ & $14$\\
\eqref{eq:N15} & $(1,\,\frac{49}{7396})$ & $(1,\,\frac{49}{4})$ & $\frac{43}{1936}$ & $86$ & $2$\\
\eqref{eq:VII7} & $(1,\,\frac{576}{5329})$ & & $\frac{5329}{188356}$ & $73$ &\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of Theorem~\ref{t:C}}\label{ss:proofC}
Let $x_0$ be one of the sixteen points, with its line and its row $(\ell,N,X_0,\lambda,L)$ of Table~\ref{tab:D}. The series converges absolutely by Corollary~\ref{c:analytic}; the geometric rate of its terms is at most the number $\vartheta$ of Table~\ref{tab:sources}. By Proposition~\ref{p:segments}(c), $X(x_0)=X_0$. Choose $A$ and $B\ne0$ with
\begin{equation}\label{eq:AB}
\frac AB=\frac{\beta\,\lambda}{\kappa}-\alpha-\beta\,q_\rho ,
\end{equation}
the functions being evaluated at $x_0$; then the number $\lambda'$ of \eqref{eq:transfer} is $\lambda$, and Lemma~\ref{l:transfer} and \eqref{eq:D} give
\begin{equation}\label{eq:value}
\pi\sum_{n\ge0}(A+Bn)\,a_n(x_0)=\frac{\rho\,B\,\beta}{2\,\kappa}\,\sqrt{\frac{L}{N\,G_\ell(X_0)}} .
\end{equation}
It remains to evaluate \eqref{eq:AB} and \eqref{eq:value}.

\smallskip\noindent\emph{The thirteen rational points.} The values of $\alpha$, $\beta$, $\kappa$, $q_\rho$, $\rho$ and $G_\ell(X_0)$ are given in Table~\ref{tab:points}; they are obtained by substitution in Tables~\ref{tab:A}, \ref{tab:ab}, \ref{tab:kq} and~\ref{tab:GH}, and $\beta$ and $\kappa$ do not vanish. With these values \eqref{eq:AB} gives the ratio $A/B$ of the weight of Theorem~\ref{t:C}, and \eqref{eq:value} gives its value. For \eqref{eq:N9},
\[
\frac{\beta\lambda}{\kappa}-\alpha-\beta q_\rho=\frac{2492}{1215}\cdot\frac{405}{224}\cdot\frac{13}{90}-\frac{901}{12150}-\frac{2492}{1215}\cdot\frac{233}{2240}=\frac{1157}{2160}-\frac{901}{12150}-\frac{20737}{97200}=\frac{24120}{97200}=\frac{67}{270},
\]
and with $B=270$
\[
\frac{\rho B\beta}{2\kappa}\sqrt{\frac{L}{N\,G_6(X_0)}}=\frac{25\sqrt{14}}{84}\cdot\frac{270}2\cdot\frac{89}{24}\cdot\sqrt{\frac67\cdot\frac{6272}{6075}}=\frac{100125\sqrt{14}}{672}\cdot\frac{16\sqrt7}{45}=\frac{2225\sqrt2}{6} .
\]
For \eqref{eq:N5},
\[
\frac{\beta\lambda}{\kappa}-\alpha-\beta q_\rho=\frac{69}{175}\cdot\frac54\cdot\frac9{10}-\frac{9423}{618800}-\frac{69}{175}\cdot\frac{341}{552}=\frac{621}{1400}-\frac{341}{1400}-\frac{9423}{618800}=\frac{114337}{618800},
\]
and with $B=618800$
\[
\frac{\rho B\beta}{2\kappa}\sqrt{\frac{L}{N\,G_{34}(X_0)}}=\frac{69\sqrt5}{80}\cdot\frac{618800}{2}\cdot\frac{69}{140}\cdot\sqrt{\frac{68}5\cdot\frac{16}{85}}=\frac{1052181\sqrt5}{8}\cdot\frac85=\frac{1052181\sqrt5}{5} .
\]
The other eleven cases are the same arithmetic with the entries of Table~\ref{tab:points}; all thirteen are also evaluated in exact arithmetic by the program of Section~\ref{s:code}.

\begin{table}[ht]
\centering\footnotesize\renewcommand{\arraystretch}{1.55}
\caption{The values at the rational points: $\alpha$, $\beta$, $\kappa$, $q_\rho$ and $\rho$ at $x_0$, the number $G_\ell(X_0)$ and the quotient $L/N$ of the row of Table~\ref{tab:D}.}\label{tab:points}
\begin{tabular}{@{}lcccccccc@{}}\toprule
series & $x_0$ & $\alpha$ & $\beta$ & $\kappa$ & $q_\rho$ & $\rho$ & $G_\ell(X_0)$ & $L/N$\\\midrule
\eqref{eq:N1} & $- \frac{1}{9}$ & $- \frac{4}{39}$ & $\frac{112}{351}$ & $\frac{16}{7}$ & $- \frac{15}{32}$ & $\frac{4 \sqrt{14}}{27}$ & $\frac{343}{2916}$ & $7$\\
\eqref{eq:N2} & $\frac{1}{5}$ & $\frac{17}{96}$ & $\frac{35}{48}$ & $\frac{1}{2}$ & $- \frac{1}{42}$ & $\frac{4 \sqrt{21}}{15}$ & $\frac{4704}{15625}$ & $\frac{14}{3}$\\
\eqref{eq:N3} & $\frac{1}{7}$ & $\frac{279}{1820}$ & $\frac{99}{140}$ & $\frac{1}{2}$ & $\frac{83}{990}$ & $\frac{132 \sqrt{5}}{245}$ & $\frac{1440}{2401}$ & $\frac{14}{5}$\\
\eqref{eq:N4} & $- \frac{1}{7}$ & $- \frac{425}{2436}$ & $\frac{110}{609}$ & $\frac{1}{2}$ & $- \frac{533}{990}$ & $\frac{44 \sqrt{5}}{147}$ & $\frac{1440}{2401}$ & $\frac{14}{5}$\\
\eqref{eq:N5} & $- \frac{2}{5}$ & $\frac{9423}{618800}$ & $\frac{69}{175}$ & $\frac{4}{5}$ & $\frac{341}{552}$ & $\frac{69 \sqrt{5}}{80}$ & $\frac{85}{16}$ & $\frac{68}{5}$\\
\eqref{eq:N6} & $\frac{2}{9}$ & $\frac{11}{336}$ & $\frac{385}{216}$ & $\frac{11}{40}$ & $\frac{1}{10}$ & $\frac{10}{9}$ & $\frac{9800}{9801}$ & $\frac{2}{11}$\\
\eqref{eq:N7} & $\frac{1}{54}$ & $\frac{244541}{20118735}$ & $\frac{367840}{236691}$ & $\frac{121}{728}$ & $\frac{36}{323}$ & $\frac{19}{17}$ & $\frac{96059600}{96059601}$ & $\frac{2}{29}$\\
\eqref{eq:N9} & $\frac{1}{3}$ & $\frac{901}{12150}$ & $\frac{2492}{1215}$ & $\frac{224}{405}$ & $\frac{233}{2240}$ & $\frac{25 \sqrt{14}}{84}$ & $\frac{6075}{6272}$ & $\frac{6}{7}$\\
\eqref{eq:N10} & $\frac{1}{11}$ & $\frac{5581}{1555092}$ & $\frac{26200}{22869}$ & $\frac{2600}{5049}$ & $\frac{2633}{88400}$ & $\frac{289 \sqrt{26}}{1430}$ & $\frac{210681}{211250}$ & $\frac{6}{13}$\\
\eqref{eq:N11} & $\frac{3}{65}$ & $\frac{58199}{65250900}$ & $\frac{527632}{494325}$ & $\frac{1960}{3861}$ & $\frac{1973}{129360}$ & $\frac{3267 \sqrt{2}}{4550}$ & $\frac{1499553}{1500625}$ & $\frac{6}{17}$\\
\eqref{eq:N12} & $- \frac{3}{35}$ & $\frac{2797}{957950}$ & $\frac{25428}{28175}$ & $\frac{520}{1071}$ & $- \frac{513}{17680}$ & $\frac{867 \sqrt{26}}{4550}$ & $\frac{210681}{211250}$ & $\frac{6}{13}$\\
\eqref{eq:N13} & $- \frac{3}{67}$ & $\frac{301883}{375971706}$ & $\frac{5383900}{5696541}$ & $\frac{9800}{19899}$ & $- \frac{9733}{646800}$ & $\frac{3267 \sqrt{2}}{4690}$ & $\frac{1499553}{1500625}$ & $\frac{6}{17}$\\
\eqref{eq:VII7} & $\frac{1}{4}$ & $\frac{31495}{2800512}$ & $\frac{217}{704}$ & $\frac{9}{8}$ & $- \frac{1895}{3906}$ & $\frac{217 \sqrt{2}}{486}$ & $\frac{8704}{59049}$ & $\frac{34}{3}$\\
\bottomrule
\end{tabular}
\end{table}

\smallskip\noindent\emph{The point $t_1$ and the series \eqref{eq:N8}.} The numbers $t_1$ and its conjugate are the roots of $1764x^2-396x+1$; at both of them the functions $u$ and $z$ of the line VII-2b take the rational values $\frac{65^2}{112^2}$ and $\frac{112^2}{1316^2}$ of Table~\ref{tab:ident}, so that the plane curve $x\mapsto(u,z)$ passes twice through this point. On the branch through $t_1=0.00255\ldots$ one finds, in $\Q(\sqrt{65})$, $X(t_1)=X_{65}$ and
\begin{gather*}
\alpha=-\frac{408559}{6616350}+\frac{203237\sqrt{65}}{26465400},\qquad\beta=\frac{819257}{1628640}+\frac{597041\sqrt{65}}{8821800},\\
\kappa=\frac{491}{3904}+\frac{99\sqrt{65}}{19520},\qquad q_\rho=\frac{396}{329}-\frac{3152\sqrt{65}}{21385},\qquad\rho=\frac{195-16\sqrt{65}}{65},\\
G_2(X_{65})=\frac{862203404320}{949005240561}+\frac{3588814240\sqrt{65}}{316335080187} .
\end{gather*}
With $\lambda=\lambda_{65}$ the right side of \eqref{eq:AB} is the rational number $\frac{58603}{367575}$, and with $B=367575$ and $L/N=\frac2{65}$ the square of the right side of \eqref{eq:value} is
\[
\frac{838557433119413}{33280}+\frac{8892530587479\sqrt{65}}{4160}=\Bigl(\frac{1190651\sqrt{26}}{104}+\frac{7468629\sqrt{10}}{160}\Bigr)^2 ;
\]
the last equality holds because $(a\sqrt{26}+b\sqrt{10})^2=26a^2+10b^2+4ab\sqrt{65}$. Since $\rho$, $\beta$ and $\kappa$ are positive at $t_1$, the right side of \eqref{eq:value} is the positive square root, which is \eqref{eq:N8}.

\smallskip\noindent\emph{The point $x_{14}$ and the series \eqref{eq:N14}.} At $x_{14}=\frac{2-\sqrt3}4=0.0669\ldots$ one finds, in $\Q(\sqrt3)$, $X(x_{14})=X_{10}$ and
\begin{gather*}
\alpha=-\frac{2461}{29250}+\frac{4774\sqrt3}{43875},\qquad\beta=\frac{1708+721\sqrt3}{2925},\qquad\kappa=-\frac7{117}+\frac{80\sqrt3}{351},\\
q_\rho=\frac{2586}{16835}-\frac{1642\sqrt3}{50505},\qquad\rho=\frac{3864-672\sqrt3}{2405},\\
G_6(X_{10})=\frac{41760802665+6534527580\sqrt3}{53527912321} .
\end{gather*}
With $\lambda=\lambda_{10}$ the right side of \eqref{eq:AB} is the rational number $\frac{1627}{9750}$, and with $B=9750$ and $L/N=\frac6{10}$ the square of the right side of \eqref{eq:value} is
\[
\frac{2227052352}{25}+\frac{219432192\sqrt3}{5}=\Bigl(\frac{392}5\Bigr)^2\bigl(14493+7140\sqrt3\bigr)=\Bigl(\frac{392\,(105+34\sqrt3)}{5}\Bigr)^2 .
\]
Again $\rho$, $\beta$ and $\kappa$ are positive at the point, and \eqref{eq:N14} follows.

\smallskip\noindent\emph{The point $x_{15}$ and the series \eqref{eq:N15}.} The number $x_{15}=\frac{5-\sqrt{21}}4=0.1043\ldots$ is a root of $4x^2-10x+1$. For such a root, $x^2=\frac{10x-1}4$ gives $8x^3=48x-5$ and $(1+8x^3)^2=16\,(12x-1)^2=16\,(336x-35)=112\,(48x-5)=896\,x^3$, so that $X(x_{15})=x^3/(1+8x^3)^2=\frac1{896}$, the value of the row $(6,7)$. At this point $\beta_1=\frac{86}7$ and $\beta_2=\frac27$, and in $\Q(\sqrt{21})$
\begin{gather*}
\alpha=\frac{1879}{8820}+\frac{121\sqrt{21}}{13230},\qquad\beta=\frac{121}{126}+\frac{44\sqrt{21}}{441},\qquad\kappa=\frac{2\sqrt{21}}{27},\\
q_\rho=-\frac12+\frac{125\sqrt{21}}{924},\qquad\rho=\frac{33}{28},\qquad G_6\bigl(\tfrac1{896}\bigr)=\frac{6075}{6272} .
\end{gather*}
With $\lambda=\frac{13}{90}$ the right side of \eqref{eq:AB} is the rational number $\frac{131}{735}$, and with $B=735$ and $L/N=\frac67$ the square of the right side of \eqref{eq:value} is
\[
\frac{45635997}{28}+\frac{1932612\sqrt{21}}{7}=\Bigl(\frac{121}{14}\Bigr)^2\bigl(21819+3696\sqrt{21}\bigr)=\Bigl(\frac{121\,(24\sqrt7+77\sqrt3)}{14}\Bigr)^2 ,
\]
because $(24\sqrt7+77\sqrt3)^2=4032+17787+3696\sqrt{21}$. The numbers $\rho$, $\beta$ and $\kappa$ are positive, and \eqref{eq:N15} follows. This completes the proof of Theorem~\ref{t:C}.\qed

\begin{remark}[The series \eqref{eq:N5}]\label{r:N5}
At $x_0=-\frac25$ on the line VII-34 one has $X_0=-\frac14$. The radius of convergence of $Z_{34}$ is exactly $R_{34}$ of \eqref{eq:radii}. Indeed, \textup{(M6)} gives the lower bound. If the radius were larger, lift $(0,R_{34})$ from the cusp to the elliptic point above $R_{34}$, using Section~\ref{ss:schwarz} to exclude intermediate branch values. By analytic continuation $\mathcal Z(\tau)=Z_{34}(X_{34}(\tau))$ would hold in a neighbourhood of that point. The right hand side is invariant under a nonidentity stabiliser element $\gamma$, whereas the left hand side transforms by $\chi(\gamma)(c\tau+d)^2$, with $\chi$ the character of Section~\ref{ss:schwarz}. This factor cannot be identically $1$ since $c\ne0$. The weight $n+9/10$ leaves the radius unchanged. Thus $\sum_nT_{34}(n)(n+\frac9{10})(-\frac14)^n$ diverges, with exponential growth rate $(4R_{34})^{-1}=1.64\ldots$ for the absolute terms in the sense of the root test.

The series \eqref{eq:N5} nevertheless converges, with rate at most $0.178$. The proof above uses the analytic continuation of $Z_{34}$ along $[-\frac14,0]$, which is the image of $[-\frac25,0]$ under $X=x/(x+2)$, and the row $(34,5)^-$ of Theorem~\ref{t:D}; the proof of that row never sums the classical series, but works with the modular form at the point $\tau_*=\frac12+\ii\sqrt{5/68}$.
\end{remark}

\section{Remarks}\label{s:remarks}
The remarks of this section are not used in the proofs of the theorems.

\begin{remark}[The line of type IX as a plane curve]\label{r:curve}
By \eqref{eq:betas} the summand of the line IX-6 is $\bn\,T_n(\beta_1,1)\,T_n(\beta_2,1)\,(\beta_1+\beta_2)^{-2n}$. The image of $x\mapsto(\beta_1,\beta_2)$ is the plane quintic which, in terms of $\beta_2$ and $\delta=\beta_1-\beta_2$, has the equation
\begin{multline*}
441\,\beta_2^3-(33\delta^2-540\delta+1098)\,\beta_2^2+(\delta^4-30\delta^3+264\delta^2-720\delta+1260)\,\beta_2\\
-(\delta^4-36\delta^3+396\delta^2-1008\delta-3528)=0 ;
\end{multline*}
this is verified by substitution. The affine curve has four ordinary double points with rational coordinates, each of which is the image of the two roots of a quadratic polynomial:
\[
\begin{array}{cccc}
(8,-1)&\bigl(-\tfrac23,\tfrac{10}3\bigr)&\bigl(\tfrac{86}7,\tfrac27\bigr)&\bigl(\tfrac{434}{25},\tfrac{14}{25}\bigr)\\[2pt]
x^2-4x+1&4x^2+2x+1&4x^2-10x+1&16x^2-16x+1 .
\end{array}
\]
The fourth one is the point of \eqref{eq:N14} and the third one that of \eqref{eq:N15}: in both cases two branches that are conjugate over a real quadratic field pass through a point with rational coordinates, and the branch through the smaller root is the one that is reached from $x=0$ inside the region of convergence. This is why the summands are rational while the values are sums of two square roots; the series \eqref{eq:N8} arises in the same way on the line VII-2b. At the first two double points the summands are $\bn T_n(8,1)\,T_n(-1,1)/49^{n}$ and $\bn T_n(-2,9)\,T_n(10,9)/64^{n}$; since $T_n(-b,c)=(-1)^nT_n(b,c)$, their absolute values grow like $(120/49)^n$ and $8^n$ up to powers of $n$, and there is no series. Experimentally, the line is uniformised by an eta quotient: for $x=\bigl(\eta_6\eta_{18}/(\eta_3\eta_9)\bigr)^2=q+2q^4+3q^7+\cdots$ the expansions in $q$ of $X(x)$ and of $X_6(3\tau)$ agree modulo $q^{130}$. This identification is not proved here.
\end{remark}

\begin{remark}[Periods]\label{r:K3}
For complex numbers $b_i$, $c_i\ne0$ and $m$ with $|m|>\prod_{i=1}^3(|b_i|+2\sqrt{|c_i|})$,
\begin{equation}\label{eq:period}
\begin{gathered}\sum_{n\ge0}\frac{T_n(b_1,c_1)\,T_n(b_2,c_2)\,T_n(b_3,c_3)}{m^n}=\frac1{(2\pi\ii)^3}\oint\frac{m}{m-\mathsf P(y)}\,\frac{\dd y_1\,\dd y_2\,\dd y_3}{y_1y_2y_3},\\\mathsf P(y)=\prod_{i=1}^3\Bigl(y_i+b_i+\frac{c_i}{y_i}\Bigr),\end{gathered}
\end{equation}
the integral being taken over the torus $|y_i|=\sqrt{|c_i|}$. Indeed $T_n(b,c)$ is the constant term of $(y+b+c/y)^n$, that is, $\frac1{2\pi\ii}\oint(y+b+c/y)^n\,\dd y/y$; on the torus $|\mathsf P|\le\prod_i(|b_i|+2\sqrt{|c_i|})<|m|$, and the geometric series $\sum_n(\mathsf P/m)^n$ converges uniformly. Since $\binom{2n}n=T_n(2,1)$, the three types \eqref{eq:types} are of this form. The integrand has poles along the surface $\prod_i(y_i^2+b_iy_i+c_i)=m\,y_1y_2y_3$ of tridegree $(2,2,2)$ in $(\PP^1)^3$. A smooth surface of this tridegree is a K3 surface. When all $b_i\ne0$, scaling gives the four parameters $c_i/b_i^2$ and $b_1b_2b_3/m$. The displayed model need not be smooth. In types~VII and~IX, putting the central binomial factor first gives a singularity at $(-1,0,0)$ with quadratic part $c_2c_3(y_1+1)^2+m y_2y_3$. A K3 interpretation in these cases requires consideration of a smooth resolution. The integral identity itself holds under the stated bound on $|m|$. One expects the lines to be curves on which the generic Picard number of a smooth K3 model is $19$, so that the periods become symmetric squares of periods of elliptic curves, and the points with series for $1/\pi$ to be points of Picard number $20$. For type~VII this fits the result of \cite{vHvSZ25} that the curves of genus two in their decomposition have real multiplication by $\Z[\sqrt2]$: the levels of the lines of type~VII known so far, $7$ in \cite{Zud14} and $2$, $14$, $34$ here, are the norms $a^2-2$ of $a+\sqrt2$ for $a=3,2,4,6$. Nothing of this is proved here.
\end{remark}

\begin{remark}[The rational points of the line VIII-6]\label{r:complete}
On the line VIII-6 the function \eqref{eq:growth} is $\varkappa(x)=|x|\,(|1-x|+2)\,(\sqrt{B}+6)^2/(3+x)^4$ with $B=(3-x)(9+x)$, for $-9<x<3$. It equals $1$ at $x=\frac35$ and at $x_-=-0.1612\ldots$, and numerically it is less than $1$ between these two points. The entries of \cite[Table~14]{CCY} with a rational value of $X_6$ and a value of $\lambda$ are $X_6=\frac1{50}$, $\frac1{96}$, $\frac1{320}$, $\frac1{896}$, $\frac1{10400}$ and $\frac1{39200}$, for $N=2,3,5,7,13,17$. Solving $x^2/((x+9)(5x+9))=X$ gives
\[
\begin{array}{ccccccc}
N&2&3&5&7&13&17\\
x&\frac{3\pm3\sqrt6}5&\frac97,\ -\frac9{13}&\frac35,\ -\frac37&\frac13,\ -\frac3{11}&\frac1{11},\ -\frac3{35}&\frac3{65},\ -\frac3{67}
\end{array}
\]
The rational solutions in the interval $(x_-,\frac35)$ are exactly $\frac13$, $\frac1{11}$, $\frac3{65}$, $-\frac3{35}$ and $-\frac3{67}$, the points of \eqref{eq:N9}--\eqref{eq:N13}. The substitution $x\mapsto-3x/(3+2x)$ preserves $X$; it exchanges the points of \eqref{eq:N10} and \eqref{eq:N12}, and those of \eqref{eq:N11} and \eqref{eq:N13}.
\end{remark}

\begin{remark}[Beyond a point where $\varkappa=1$]\label{r:wall}
The statements of this remark are numerical observations, except where an argument is given. On the line VIII-6 the point $x=\frac35$, which lies over the value $X_6=\frac1{320}$ of $N=5$, is a local maximum of $\varkappa$ with value $1$: for $0<x<1$ one has $\varkappa=x\,(3-x)\,(\sqrt B+6)^2/(3+x)^4$, and $\varkappa(\frac35)=1$ and $\varkappa'(\frac35)=0$ follow by substitution, with $\sqrt B=\frac{24}5$. Numerically $\varkappa<1$ on the interval $(\frac35,3)$, and for $x>3$ the formulas \eqref{eq:mu} give $\varkappa=x(x+1)/(x+3)^2<1$. Thus the series $F$ and $J$ of this line also converge at these points. The proofs above do not reach them: the segment from $0$ to such a point contains $\frac35$, where the hypothesis of Lemma~\ref{l:conv} fails and where the system \eqref{eq:system} is singular, since $5x-3$ divides $d$. Indeed the identities \eqref{eq:ABan} do not continue across this point: numerically, for $\frac35<x<3$,
\begin{equation}\label{eq:wall}
F(x)=\rho(x)\,Z_6\bigl(X(x)\bigr)\,\Bigl(\frac16+y^2\Bigr),
\end{equation}
where $y>1/\sqrt6$ is determined by $X_6(\ii y)=X(x)$; the two sides agree to more than $40$ digits at $x=1$ and at $x=2$, and the last factor is $1$ at $x=\frac35$, where $y^2=\frac56$. Among the points $x>\frac35$ the only rational one over a rational value of Remark~\ref{r:complete} is $x=\frac97$, with $X=\frac1{96}$, $N=3$ and $y^2=\frac12$. Its summand is $T_n(-2,49)\,T_n(24,294)^2/60000^n$, and a search for integer relations gives
\begin{equation}\label{eq:N16}
\sum_{n=0}^{\infty}\frac{140n+39}{(-60000)^n}\,T_n(2,49)\,T_n(24,294)^2=\frac{5750\sqrt3}{63\,\pi},
\end{equation}
which holds to more than $50$ digits. This identity is not proved here; a proof requires the continuation of Theorems~\ref{t:A} and~\ref{t:B} across the point $x=\frac35$. The series was compared with the sources of Section~\ref{ss:earlier} in the same way as the fifteen series of Theorem~\ref{t:C}, and it was not found there.

Two of the lines of type~VII have points of the same kind, and there the sum of the series is known. On the line VII-2a, for $0<x<2$, $\varkappa=x\,(2+2\sqrt2-x)^2/((1+x)(2+x)^2)$ and
\[
x\,(2+2\sqrt2-x)^2-(1+x)(2+x)^2=-(9+4\sqrt2)\,(x-x_w)^2,\qquad x_w=\frac{4\sqrt2-2}7,
\]
so that $\varkappa\le1$ with equality only at $x_w$, a zero of the factor $7x^2+4x-4$ of $d$. Beyond it lies the point $x=2$, where $b=0$. Since $T_n(0,2)$ is $0$ for odd $n$ and $\binom{2m}m2^m$ for $n=2m$, the series $F$ at this point is $\sum_m\binom{4m}{2m}\binom{2m}m^2\,2304^{-m}=Z_2(\frac1{2304})$, whereas $\rho(2)\,Z_2(X(2))=2\,Z_2(\frac1{2304})$; with a linear weight it is the classical series of Ramanujan with the base $2304=2^8\cdot3^2$. On the line VII-2b the point $x=\frac1{12}$ has the summand of \eqref{eq:N6}, that is, of the point $x=\frac29$ of the line VII-2a; hence $F=\frac{10}9\,Z_2(X_0)$ there, by Theorem~\ref{t:A} for the line VII-2a, whereas $\rho(\frac1{12})=\frac53$ on the line VII-2b. Between $0$ and $\frac1{12}$ the function $\varkappa$ of the line VII-2b touches the value $1$ at $x_w=\frac{\sqrt{17}-3}{24}$, a zero of the factor $72x^2+18x-1$ of $d$. The points $x_w$ of these two lines lie over $\tau=\ii\sqrt{7/2}$ and $\tau=\ii\sqrt{17/2}$. In the three cases the sum of the series at the point beyond $x_w$ is $\rho\,Z_\ell(X_0)$ times $\frac{N+1}{N_w+1}$, where $N_w=5,7,17$ belongs to the point with $\varkappa=1$ and $N=3,3,11$ to the point beyond it: the factors are $\frac23$, $\frac12$ and $\frac23$.
\end{remark}

\begin{remark}[What is not claimed]\label{r:scope}
The seven lines, the functions $X$, $\rho$, $\alpha$, $\beta$ and the fifteen series were found by computer experiments; the proofs do not depend on how they were found. No completeness is claimed: there may be further lines of each type, and the seven lines may carry further series whose points or values $X_0$ are irrational, as in \eqref{eq:N8}, \eqref{eq:N14} and \eqref{eq:N15}, or whose points lie beyond a point with $\varkappa=1$, as in \eqref{eq:N16}. The closed forms of $T_{14}(n)$ and $T_{34}(n)$ are not needed and are not discussed. Series with $T_n(b,c)^3$ and series with $T_{2n}$, the types~VI and~X of Sun, are not considered.
\end{remark}

\section{Code and reproducibility}\label{s:code}
The computations referred to in the proofs are carried out by two programs; a third one checks the statements of the remarks. The verification programs and their reference outputs are archived on Zenodo under \doi{10.5281/zenodo.25697879}. They require Python~3 with SymPy, mpmath, gmpy2 and python-flint. Each program stops with a message if a check fails, and ends with a line that says that all checks have passed.

\smallskip\noindent
\emph{The program} \texttt{prove\_all.py} (about two minutes). For each of the seven lines it builds the matrices of Lemma~\ref{l:vn} and Proposition~\ref{p:system} from \eqref{eq:KS}, \eqref{eq:LR} and \eqref{eq:M}, computes $d$, $P$ and the numbers of Table~\ref{tab:zero}, and verifies $d(0)\ne0$ and $P(0)^3=0$. It expands $F$ and $J$ directly from \eqref{eq:FJ} and recovers the functions $\alpha$ and $\beta$ of Theorem~\ref{t:B} by linear algebra modulo a prime; this step only finds the functions. It forms the rows $\ell_1$ and $\ell_2$ of Section~\ref{ss:rows}, computes the vectors $y_k$ of \eqref{eq:yrec} in integer arithmetic and verifies Proposition~\ref{p:resid}; as a control, each row is changed by one unit in one coefficient, and the changed rows fail at order $0$. For each of the sixteen points it verifies Proposition~\ref{p:segments}, evaluates \eqref{eq:AB} and the square of \eqref{eq:value} in exact arithmetic, in $\Q$ or in a quadratic field, and compares the results with the weight ratio and the square of the constant multiplying $1/\pi$ in Theorem~\ref{t:C}. Finally it sums each of the sixteen series directly from its definition, for $0\le n\le2500$ at $60$-digit precision, and compares the result with the closed form; the relative differences are below $10^{-59}$.

\smallskip\noindent
\emph{The program} \texttt{prove\_classical.py} (about one minute). It computes the expansions of the eta quotients of Table~\ref{tab:eta} and of $A_\ell$ with integer coefficients, verifies the vanishing of the first coefficients of the function $\Pi$ in the proof of Proposition~\ref{p:haupt}, the expansions \eqref{eq:Xq}, the congruence of Step~3 of the proof of Proposition~\ref{p:schwarz} and, as a check, the equality $\mathcal Z=\sum_nT_\ell(n)X^n$ modulo $q^{64}$. It finds the thirteen polynomials $\Phi_{\ell,N}$ by linear algebra modulo primes and verifies the congruences of the proof of Proposition~\ref{p:modeq} with integer power series. For each row of Table~\ref{tab:D} it carries out the exact computations and the interval computations of the proof of Proposition~\ref{p:values}, including Table~\ref{tab:cert}, and it compares the values $(X_0,\lambda,L)$ obtained with those used by the first program.

\smallskip\noindent
The statements proved by computation are the following: the polynomials \eqref{eq:dpol} and the numbers of Table~\ref{tab:zero} in Proposition~\ref{p:system}(c); Proposition~\ref{p:resid}; Proposition~\ref{p:segments}; in Proposition~\ref{p:haupt}, the seven coefficients of $\Pi$ and the expansions \eqref{eq:Xq}; the congruence modulo $q^{64}$ in Proposition~\ref{p:schwarz}; the thirteen congruences of Proposition~\ref{p:modeq}; the exact evaluations and the enclosures in Proposition~\ref{p:values}; and the arithmetic of Section~\ref{s:eval}. Everything else is proved in the text or is one of the facts \textup{(M1)}--\textup{(M6)}. The program \texttt{check\_remarks.py} (a few seconds) checks the statements of Remarks~\ref{r:curve}, \ref{r:complete} and~\ref{r:wall}, among them \eqref{eq:wall} and \eqref{eq:N16} numerically, and the numerical statement of Remark~\ref{r:N5}; they are not used in the proofs.

\section{Provenance statement}\label{s:provenance}
The following statement describes the origin of the results, the use of AI systems and the checks that were carried out.

\smallskip\noindent\emph{Contributions} (S.P.M. = Santiago Pineda Montoya, V.M. = Vedran Men\dj{}u\v{s}i\'c). V.M. introduced, for the line of level~$30$ in \cite{MPVIII}, the method of Sections~\ref{s:system}--\ref{s:ident} and of Lemma~\ref{l:transfer}: the differential system, the zero estimate, the two rows and the transfer of a linear weight. S.P.M. posed the questions treated here, namely to find the families behind the series of types VII, VIII and IX, to prove the series that they contain, and to prove the classical evaluations instead of quoting them; he found the seven lines and the sixteen series, applied the method to them, wrote the proof of the classical evaluations in Section~\ref{s:classical}, the programs and the text.

\smallskip\noindent\emph{Use of AI systems.} V.M. used ChatGPT (OpenAI) extensively in the development of the method of \cite{MPVIII}, for mathematical exploration, proof development, numerical verification, programming and revision. S.P.M. used Claude (Anthropic) extensively: for the computer experiments that located the seven lines and the sixteen series, for working out the proofs, for writing the programs, and for drafting the text.

\smallskip\noindent\emph{Verification.} The identities of Theorems~\ref{t:A} and~\ref{t:B} were verified in exact arithmetic up to the bounds of the zero estimate, with a negative control. The identity of Schwarzian type and the modular equations were verified beyond the bounds given by the count of zeros and poles, and the points with complex multiplication were certified with interval arithmetic. In addition, each of the sixteen series was summed directly from its definition and compared with its closed form to more than fifty digits. The three programs were run from a freshly unpacked copy of the archive. The authors are responsible for the content.

\end{document}